\documentclass[a4paper,11pt]{article}
\usepackage{jheppub}
\makeatletter\gdef\@fpheader{\relax}\makeatother
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{mdframed}
\usepackage{enumitem}
\usepackage{float}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\SQ}{\mathrm{SQ}}

\newcommand{\bx}{\bar{x}}
\newcommand{\by}{\bar{y}}

\newcommand{\Tr}{\mathrm{Tr}}

\newcommand{\cR}{\mathcal{R}}

\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\Round}{\mathrm{Round}}

\newcommand{\sfb}{\mathsf{b}}
\newcommand{\fE}{\mathfrak{E}}
\newcommand{\fX}{\mathfrak{X}}
\newcommand{\fY}{\mathfrak{Y}}
\newcommand{\Bl}{\mathrm{Bl}}
\newcommand{\JRound}{\mathrm{JRound}}

\title{The diameter of the $n\times n\times 1$ Rubik's Square:\\ the exact leading constant}
\author{Andrea Guerrieri}
\affiliation{Department of Mathematics, City St.~George's, University of London,\\ Northampton Square, EC1V 0HB, London, UK}
\emailAdd{andrea.leonardo.guerrieri@gmail.com}

\abstract{%
The Rubik's Square is the $n\times n\times1$ version of the Rubik's cube: its $2n$ moves are the half turns of one row or of one column. Let $D_\SQ(n)$ be the largest number of moves that a position needs. A counting argument of Demaine, Demaine, Eisenstat, Lubiw and Winslow gives $D_\SQ(n)\ge(\frac14\ln6-o(1))\,n^2/\ln n$. We prove that this is the truth to leading order:
\[
\lim_{n\to\infty}\frac{D_\SQ(n)\,\ln n}{n^2}=\frac14\ln6\approx0.4479\,.
\]
In units of $n^2/\log_2n$ the limit is about $0.6462$; a preprint of Mrzyglocki, Rokicki, Perroni-Scharf and Demaine states the upper constant $0.75$, and the repository that accompanies it stated $0.648$ when we read it. The proof has two ideas. \emph{Carry-over}: each row is flipped once per strip of columns, and the known effect of that flip on the rest of the row is kept instead of undone. \emph{Exactness}: the columns are treated in blocks, and the choices offered to a block are as many as the states they solve, up to a factor $\frac43$ that costs nothing in the limit of large blocks. We also bound the rate of convergence from both sides: for large $n$ the relative correction to the leading term lies between a negative multiple of $1/\ln n$ and a positive multiple of $\ln\ln n/\ln n$. At finite sizes, $D_\SQ(n)$ is at most twice the counting bound for every $n\ge15002$. Every upper bound stated as a theorem is a finite inequality with explicit constants. A companion paper treats the $n\times n\times n$ cube with the same two ideas.
}

\begin{document}
\setcounter{tocdepth}{1}
\maketitle
\flushbottom

\section{Introduction}
\label{sec:intro}

Take an $n\times n$ array of square tiles, red on top and blue underneath; the tiles of the border also show a colour on each outer side, one colour for each side of the array. A move takes one row, or one column, and turns it over by half a turn: the order of its tiles is reversed and each tile shows its other side. This is the $n\times n\times1$ Rubik's cube, known as the Rubik's Square~\cite{DER}. It has $2n$ moves, and each move is its own inverse. How many moves does the hardest position need? We write $D_\SQ(n)$ for this number and call it the diameter of the puzzle: it is the largest distance from a position to a solved one in the graph whose vertices are the positions and whose edges are the moves. The puzzle is shown in Figure~\ref{fig:square}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.42]
\fill[blue!10] (2,0) rectangle (5,10);
\fill[blue!10] (5,0) rectangle (8,10);
\fill[orange!25] (0,2) rectangle (10,3);
\fill[orange!25] (3,0) rectangle (4,10);
\draw[step=1,gray!60,very thin] (0,0) grid (10,10);
\draw[thick] (0,0) rectangle (10,10);
\foreach \x/\y/\l in {3/2/a,6/2/b,3/7/c,6/7/d} {\fill[red!70!black] (\x+0.5,\y+0.5) circle (0.40); \node[font=\scriptsize,text=white,inner sep=0pt] at (\x+0.5,\y+0.5) {$\l$};}
\draw[dashed] (5,-0.6) -- (5,10.6);
\draw[dashed] (-0.6,5) -- (10.6,5);
\node[right,font=\small] at (10.3,2.5) {row flip $R_y$};
\node[above,font=\small] at (3.5,10.5) {column flip $C_x$};
\draw[thick] (2,-0.35) -- (5,-0.35); \draw[thick] (2,-0.55) -- (2,-0.15); \draw[thick] (5,-0.55) -- (5,-0.15);
\node[below,font=\small] at (3.5,-0.5) {strip};
\end{tikzpicture}
\caption{The Rubik's Square for $n=10$. A move reverses one row or one column and turns its tiles over. The four marked cells $a$, $b$, $c$, $d$ are one cluster: a row flip exchanges the two cells of the cluster in that row, a column flip the two cells in that column, and no move takes a tile out of its cluster. The shaded strip of columns, with its mirror image, is treated by one sequence of moves, in which each of the rows $1$ to $4$ is flipped once (rows are numbered from $0$ at the bottom).}
\label{fig:square}
\end{figure}

A counting argument gives a lower bound. Four cells, the images of one cell under the two mirror symmetries of the square, form a cluster, and the moves only permute the four tiles of a cluster among its cells. A cluster has $6$ reachable states, and the roughly $n^2/4$ clusters can be arranged independently, so there are about $6^{n^2/4}$ positions. The words of $k$ moves name at most $(2n)^k$ of them. Hence
\begin{equation}
D_\SQ(n)\ \ge\ \bigl(\tfrac14\ln 6-o(1)\bigr)\,\frac{n^2}{\ln n}\,,\qquad \tfrac14\ln 6\approx0.4479\,.
\label{eq:counting}
\end{equation}
This is the counting bound of Demaine, Demaine, Eisenstat, Lubiw and Winslow~\cite{DDELW}. In terms of information: a cluster carries $\log_26$ bits and a move at most $\log_2(2n)$ bits.

Explicit upper constants are stated in the preprint of Mrzyglocki, Rokicki, Perroni-Scharf and Demaine~\cite{MRPD}, for the $n\times n\times1$ puzzle whose moves are half turns of single rows and columns, as here. Its first version, of 7 November 2026, states an algorithm that solves every position in at most $1.5\,n^2/\lg n+o(n^2/\lg n)$ moves, where $\lg=\log_2$, and its second version, of 10 December 2026, one with $0.75\,n^2/\lg n+o(n^2/\lg n)$ moves. In the same units the counting constant is $\frac14\lg6\approx0.6462$, so the constant of the second version is within a factor $1.161$ of it. A repository of formal proofs that accompanies the second version~\cite{MRPDlean} states smaller constants still; when we read it, on 13 December 2026, the smallest was $1125/1736\approx0.648$, within a factor $1.0028$ of the counting constant. By its description, a cluster has many routes to the solved state, and a covering argument finds small lists of routes that serve every block of rows; its solver in nine passes groups the columns by their choices from these lists.\footnote{Two other solvers there, whose first pass offers three or four choices, give $0.660$ and $0.656$. We have read this description and not the proofs.} This description states no limit. The preprint asks, for the cube, what the correct leading constant is. We answer the question for the Square.

\begin{mdframed}[backgroundcolor=blue!6,topline=false,bottomline=false,leftline=false,rightline=false]
\begin{center}
\textbf{Main result}
\end{center}
\[
\lim_{n\to\infty}\frac{D_\SQ(n)\,\ln n}{n^2}=\frac14\ln6\,.
\]
\end{mdframed}

This is Theorem~\ref{thm:SQL}. The comparison with the preprint concerns the leading constant only: the preprint gives a practical solver, which we do not.

\paragraph{The first idea: carry-over.}
Take a strip of $\ell$ columns and all rows. In the strip a row carries a pattern of $\ell$ cluster states, one of $6^\ell$. In a parallel sweep, as in~\cite{DDELW}, all rows with the same pattern are flipped together, the columns of the strip are flipped in a way that depends on the pattern, and then the same rows are flipped back, so that the clusters of these rows outside the strip are left as they were. A row pays two flips per strip. The sweeps treat $N=\lfloor n/2\rfloor-1$ rows and as many columns, about half the side of the square. With $6^\ell\approx N$ patterns per strip this costs $2\cdot N\cdot N/\ell\approx 2\cdot\frac14\ln 6\cdot n^2/\ln n$ flips: twice the counting bound, which corresponds to one flip per row and strip.

The second flip of a row carries no information, since it only undoes the first. With \emph{carry-over} each row is flipped exactly once per strip. Meanwhile columns of the strip and of its mirror image are flipped in a fixed order, a walk that passes through every pattern of flipped columns that a row may need and ends with every column flipped an even number of times, and each row is flipped at the moment when this pattern is the one that its clusters need. The smallest example shows what a cluster then sees. Let $a$ and $b$ be the cells of a cluster in the row $y$, and $c$ and $d$ its cells in the mirror row, with $a$ and $c$ in the column $x$, as in Figure~\ref{fig:square}. The row flip $R_y$ exchanges $a$ and $b$, which we write $(a\,b)$, and the column flip $C_x$ exchanges $a$ and $c$. The word $C_x\,R_y\,C_x$, read from left to right, acts on the four cells as
\[
(a\,c)\,(a\,b)\,(a\,c)=(b\,c)\,,
\]
that is, it exchanges $b$ and $c$: the row flip has been conjugated by the column flip that came before it, and the two column flips cancel. In general a cluster in the strip sees one of the four transpositions $(a\,b)$, $(b\,c)$, $(a\,d)$, $(c\,d)$, according to which of its two column flips have been played an odd number of times when its row is flipped, while a cluster of the same row outside the strip sees the bare row flip $(a\,b)$, a \emph{known} transposition. We do not undo it: it is carried over, and the strips that come later take it into account when they choose their own transpositions. The second version of the preprint~\cite{MRPD} has the same idea with rows and columns exchanged (its Section~3.5): each column is flipped once per stage, and what this does to the other strips is known and is taken into account. We found the idea independently: it is in the first version of the text from which this paper and its companion~\cite{cube} were made, of 10 November 2026, whose record is described in~\cite{cube}.

\paragraph{The second idea: exactness.}
We call \emph{round} one pass over all strips, in which every cluster receives one transposition out of $q$ \emph{options}. When the columns are treated one at a time, the walk of a strip of $\ell$ columns has $q^\ell$ steps, of one column flip each, and these stay few against the $N$ row flips of the strip as long as $q^\ell$ is well below $N$. So a strip can be $\ell\approx\log_qN$ columns wide, a round costs about $N^2/\ell$ flips, and a sequence of rounds with $q_1,q_2,\dots$ options costs about $\frac14\sum_r\ln q_r\cdot n^2/\ln n$. The counting constant is reached when $\sum_r\ln q_r$ is the logarithm of the number of states, that is, when the numbers $q_r$ multiply to the number of states and no sequence of options is wasted. This is what we mean by \emph{exact}: the sequences of options are in bijection with the states they solve.

One transposition out of four cannot solve six states, so every cluster is treated in two rounds, in which it receives one transposition out of four and then one out of two; we call these transpositions its \emph{letters}. That is $4\cdot2=8$ products for $6$ states, and the constant is $\frac14\ln8\approx0.5199$. In the units of the preprint this is $0.75$, the constant of its second version, which has three rounds of two options. One column at a time cannot do better: within the class of such designs $8$ is the minimum (Section~\ref{sec:E}). We therefore let the letters of a block of $\sfb$ columns be chosen jointly; the block size $\sfb$ is written in sans-serif, to keep it apart from the cell $b$. A list of $\frac43\,6^{\sfb}$ joint letters, spread over $\sfb+1$ rounds, serves the $6^{\sfb}$ joint states of a block, and the same count, with blocks in place of columns, gives the constant $\frac1{4\sfb}\ln\bigl(\frac43\,6^{\sfb}\bigr)=\frac14\ln6+\frac1{4\sfb}\ln\frac43$. This is not a bijection at any fixed $\sfb$: a factor $\frac43$ per block is wasted. But the waste per column tends to zero, and letting $\sfb$ grow slowly with $n$ gives the limit.

The following table lists what we prove. In it $N=\lfloor n/2\rfloor-1$ as above, and $e(n)$ is the relative correction to the leading term, defined by $D_\SQ(n)=\frac14\ln6\cdot(n^2/\ln n)\,(1+e(n))$.
\begin{center}\small\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{\begin{tabular}{llll}
\toprule
what we prove & statement & theorem & valid for\\\midrule
one column at a time & $\limsup D_\SQ(n)\ln n/n^2\le\frac14\ln8\approx0.5199$ & \ref{thm:SQ} & finite form~\eqref{eq:SQ}, $n\ge4$\\[2pt]
blocks of $\sfb$ columns & $\limsup D_\SQ(n)\ln n/n^2\le\frac14\ln6+\frac1{4\sfb}\ln\frac43$ & \ref{thm:SQB}, \ref{thm:SQBas} & finite form~\eqref{eq:SQB}, $n\ge4$\\[2pt]
the limit & $\lim D_\SQ(n)\ln n/n^2=\frac14\ln6$ & \ref{thm:SQL} & finite form~\eqref{eq:SQL}, $\ln N\ge25$\\[2pt]
the rate & $-\frac{0.366513}{\ln n}-\frac7n\le e(n)\le\frac{2\ln\ln n+8.81}{\ln n}$ & \ref{thm:RATEL}, \ref{thm:RATEU} & $\ln N\ge25$\\[2pt]
finite sizes & $D_\SQ(n)\le2.32\times$ the counting bound~\eqref{eq:SQLB} & \ref{thm:FIN} & $n\ge2502$\\
 & $D_\SQ(n)\le2\times$ the counting bound~\eqref{eq:SQLB} & \ref{thm:FIN} & $n\ge15002$\\
 & $D_\SQ(n)\le1.5\times$ the counting bound~\eqref{eq:SQLB} & \ref{thm:FIN} & $n\ge2\cdot4^{21}+2$\\\bottomrule
\end{tabular}}
\end{center}
The condition $\ln N\ge25$ holds for $n\ge2e^{25}+3\approx1.44\times10^{11}$.

\paragraph{What was known, and what this paper adds.}
The lower bound is the counting bound of~\cite{DDELW}; we write it out with its proof, to have it in explicit form and for the same quantity as the upper bounds. What this paper adds is the upper bound with the same leading constant, the two-sided bound on the rate, and the bounds at finite sizes. To our knowledge, no exact asymptotics for the $n\times n\times1$ puzzle and no proof that a bound for it is tight in its leading constant are in the literature.\footnote{This rests on three web searches of our own (9 and 10 November 2026) and on a library search made at our request by independent readers of a first version, which found the preprint~\cite{MRPD} and no proof of the limit, and on our reading of the second version of the preprint, on 12 December 2026, and of the page of its repository, on 12 and 13 December 2026. No search was made for the bounds at finite sizes.} The companion paper~\cite{cube} applies carry-over and exactness to the $n\times n\times n$ cube, where a row turn is a quarter turn and a cluster has $24$ stickers; the Square shows both ideas with nothing else in the way.

These are statements about the leading constant, and the convergence is slow: at $\ln N=300$ the finite bound of Theorem~\ref{thm:SQB}, evaluated as in Remark~\ref{rem:slow2} and divided by $n^2/\ln n$, is still about $0.473$, against the limit $0.4479$. At finite $n$ the statements to quote are the finite forms~\eqref{eq:SQ} and~\eqref{eq:SQB} and Theorem~\ref{thm:FIN}.

\paragraph{AI assistance.}
The proofs of this paper were found and written by AI: Claude (Anthropic), working as a \emph{lab of agents} under the author's direction. The lab keeps apart four acts that a single session tends to blur. A lead session for the problem proposes and proves, with agents that it starts. Every proof is then checked by a fresh referee, which writes its own test programs from the definitions, and by a separate auditor of hypotheses and ranges; neither wrote the proof. A curator session alone records a result as established, after reading the reviews. The rules of the lab are written down as a reusable set of instructions for Claude Code, a skill (\texttt{proof-lab}). The author chose the problem, directed the work and approved every finite input. As far as we know, no human has completed a check of all the proofs printed here. The limit also has a proof checked in the Lean proof assistant. Appendix~\ref{app:checked} says what was checked and how.

\paragraph{How the paper is organized.}
The proof has two stages. Section~\ref{sec:stage1} treats one column at a time: it sets up the model, the clusters and the cleanup of the cells that are not swept, which follow~\cite{DDELW}; proves the one identity behind carry-over; builds the word that treats a strip, in which every row is flipped once; and assembles two rounds into a schedule that solves all the other clusters. The result is Theorem~\ref{thm:SQ}, with constant $\frac14\ln8$. Section~\ref{sec:stage2} lets the letters of a block of $\sfb$ columns be chosen jointly. It gives one finite inequality for all block sizes (Theorem~\ref{thm:SQB}), the constant $\frac14\ln6+\frac1{4\sfb}\ln\frac43$ for fixed $\sfb$ (Theorem~\ref{thm:SQBas}), and the limit $\frac14\ln6$ (Theorem~\ref{thm:SQL}; the proof of its explicit form uses a bound of Section~\ref{sec:SQrate}). We keep both stages, although at block size one the second has the constant of the first: the first stage is the shortest complete example of carry-over, its finite statement is the stronger one at block size one, and the second stage reuses its identity and its parity rule. After the two stages, Section~\ref{sec:SQrate} bounds from both sides the rate at which the limit is approached, and Section~\ref{sec:finite} gives the bounds at finite sizes. Section~\ref{sec:E} shows why one column at a time cannot be exact, which is the reason for the blocks. Section~\ref{sec:remains} lists what remains open, Appendix~\ref{app:inputs} prints the tabulated inputs, and Appendix~\ref{app:checked} says how the results were checked.

\paragraph{An experiment: the proof on the puzzle.}
The Square can also be played, for $2\le n\le10$ and with the moves of Section~\ref{sec:SQmodel}, on a web page~\cite{Play}, next to the cube of the companion paper~\cite{cube}. As for the cube, the page is also an experiment in making a technical proof visible. It quotes statements of this paper and plays the corresponding moves on the $10\times10$ Square of Figure~\ref{fig:square}, so that one can read a step of the proof and watch it happen on the puzzle; for example, the word $C_x\,R_y\,C_x$ can be played one letter at a time on the cluster marked there and compared with what Corollary~\ref{cor:D} says about it.

\section{One column at a time}
\label{sec:stage1}

\subsection{Model and normal form}
\label{sec:SQmodel}

The square has $n^2$ cubies in cells $(x,y)$, $0\le x,y\le n-1$, where $x$ is the column and $y$ the row; every cubie has a top and a bottom face, and in the start position all tops are red and all bottoms blue. Write $\bx:=n-1-x$ and $\by:=n-1-y$. The $2n$ moves are the half turns of one row or one column: the row flip $R_y$ sends the cubie at $(x,y)$ to $(\bx,y)$ and turns it over, and the column flip $C_x$ sends the cubie at $(x,y)$ to $(x,\by)$ and turns it over. A word is \emph{legal at $n$} if each of its letters is one of these $2n$ flips. Each flip is its own inverse, so there is no orientation to choose. Cubies in the first and last row and column carry side stickers as well, and a position is the colouring of all visible faces. In the start position each of the six faces of the $n\times n\times1$ box, that is the top, the bottom and the four sides, has a single colour, and the six colours are distinct, as in the model of~\cite{DDELW}; so the side stickers distinguish row $0$ from row $n-1$ and column $0$ from column $n-1$, which is what Lemma~\ref{lem:SQstate}(iv) and the cleanup of the edge clusters use. Throughout this paper, words act on the right: $p\cdot(\sigma\tau)=(p\cdot\sigma)\cdot\tau$, the first letter acting first.

The solved set is Demaine et al.'s solved state (top red, bottom blue), which consists of the start position and its rotation by $180^\circ$ in the plane. For a position $p$, $d(p)$ is the least number of flips from $p$ to the solved set, with $d(p)=\infty$ if there is none, and $D_\SQ(n)$ is the maximum of $d$ over reachable positions. Here \emph{reachable} means obtained from the start position by a word; the rotated start position is reachable (flip all $n$ rows, then all $n$ columns: the cubie at $(x,y)$ goes to $(\bx,\by)$ and is turned over twice). The distance $d$ is finite on every reachable position: if $p$ is the start position followed by a word $w$, then $p$ followed by the reversed word is the start position, because each flip is its own inverse. The letter $d$ also names a cell of a cluster below; the distance always carries its argument. As before $N:=\lfloor n/2\rfloor-1$, and for odd $n$, $m:=(n-1)/2$ is the middle row and column.

\begin{lemma}[Normal form]\label{lem:SQnormal}
Let $n\ge2$. (i) Every flip is an involution, any two row flips commute, and any two column flips commute. (ii) Every word equals, as a permutation of cubies with orientations, a word $R_{S_1}C_{T_1}R_{S_2}C_{T_2}\cdots R_{S_k}C_{T_k}$, where $R_S:=\prod_{y\in S}R_y$, $C_T:=\prod_{x\in T}C_x$, the $S_i,T_i\subseteq\{0,\dots,n-1\}$ are non-empty except possibly $S_1$ and $T_k$, and the cost $\sum_i(|S_i|+|T_i|)$ is at most the length of the word. (iii) A word of minimal length between two positions has, after reordering inside its blocks, this form with cost equal to its length.
\end{lemma}

\begin{proof}
(i) A half turn applied twice is the identity, and distinct rows (including a row and its mirror) are disjoint sets of cells. (ii) Cut the word into maximal runs of one type; a row run equals $R_S$ with $S$ the set of rows occurring an odd number of times, by (i). Deleting empty blocks and merging adjacent blocks of the same type does not increase the length. (iii) In a minimal word no run contains a letter twice, since (i) would delete both.
\end{proof}

\begin{lemma}[Orientation follows displacement]\label{lem:SQorient}
Let a cubie start at $(x_0,y_0)$ with $x_0\ne m$ and $y_0\ne m$ (any $x_0,y_0$ for even $n$). After any word it sits at some $(x,y)$ and has been turned over $[x\ne x_0]+[y\ne y_0]$ times modulo $2$.
\end{lemma}

\begin{proof}
A row flip that moves this cubie changes $x$ to $\bx\ne x$ and turns it over once; a column flip changes $y$ to $\by$ and turns it over once. So the number of turnovers is the number of row flips plus the number of column flips it experiences, and $x\ne x_0$ exactly when the first number is odd, $y\ne y_0$ exactly when the second is.
\end{proof}

\subsection{Clusters and their six states}

For $0\le x,y\le N$ the \emph{cluster} $(x,y)$ consists of the four cells
\[
a=(x,y)\,,\quad b=(\bx,y)\,,\quad c=(x,\by)\,,\quad d=(\bx,\by)\,.
\]
It is \emph{inner} if $1\le x,y\le N$, an \emph{edge cluster} if exactly one of $x,y$ is $0$, and the \emph{corner cluster} if $x=y=0$. For odd $n$ there are also the cross clusters $(m,y)$ and $(x,m)$, with two cells each, and the centre $(m,m)$. Only the flips $R_y,R_{\by},C_x,C_{\bx}$ move the cubies of cluster $(x,y)$, acting on its cells as the transpositions
\[
H_1:=R_y=(a\,b)\,,\quad H_2:=R_{\by}=(c\,d)\,,\quad V_1:=C_x=(a\,c)\,,\quad V_2:=C_{\bx}=(b\,d)\,.
\]
Put $\eta(a)=\eta(d)=0$ and $\eta(b)=\eta(c)=1$. So the cluster permutation of any word, by which we mean the permutation of the four cells that it induces, is the product, from left to right, of the transpositions of its letters, and $\sigma_{x,y}(ww')=\sigma_{x,y}(w)\,\sigma_{x,y}(w')$ in the notation of Lemma~\ref{lem:SQstate}.

For odd $n$ and $0\le y\le N$ the cross cluster $(m,y)$ has the two cells $(m,y)$ and $(m,\by)$. It is moved only by $C_m$, which exchanges its two cubies and turns both over, by $R_y$, which turns the cubie at $(m,y)$ over in place, and by $R_{\by}$, which turns the cubie at $(m,\by)$ over in place. The cross clusters $(x,m)$ behave in the same way with rows and columns exchanged.

\begin{lemma}[Cluster state identity]\label{lem:SQstate}
Let $0\le x,y\le N$, and let $w\equiv R_{S_1}C_{T_1}\cdots R_{S_k}C_{T_k}$ be in normal form. Put $s_i=[y\in S_i]$, $\bar s_i=[\by\in S_i]$, $t_i=[x\in T_i]$, $\bar t_i=[\bx\in T_i]$.
\begin{enumerate}[label=(\roman*)]
\item For odd $n$ the middle row and column never touch the cluster $(x,y)$.
\item The cubie that starts at cell $p$ sits at $p\cdot\sigma$ after $w$, where
\[
\sigma=\sigma_{x,y}(w)=\prod_{i=1}^k (a\,b)^{s_i}(c\,d)^{\bar s_i}(a\,c)^{t_i}(b\,d)^{\bar t_i}\qquad(\text{product from left to right}).
\]
\item Let $T(w):=\{a,d\}\cdot\sigma$ be the pair of cells that hold the cubies starting at $a$ and $d$. After $w$ the top of cell $p$ is blue exactly when $\eta(p)+1+[p\in T(w)]$ is odd.
\item For an inner cluster the part of the position in the cluster is exactly the $2$-subset $T(w)$. For an edge or corner cluster the colouring determines $\sigma$ itself, through side colours and displacement.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) and (ii): the cells of the cluster lie in rows $y,\by$ and columns $x,\bx$, and each of the four flips acts on them as stated; flips within a block commute. (iii) A cubie starting at $q$ and sitting at $p$ in the same cluster was turned over $\eta(p)+\eta(q)$ times modulo $2$, by Lemma~\ref{lem:SQorient}. Here $\eta(q)=0$ exactly when $q\in\{a,d\}$, that is when $p\in T$. (iv) Inner cubies have no side stickers and all look alike, so the position records only the top colours, and these determine $T$ by (iii). An edge or corner cubie keeps its side sticker outward under both flips; the side colour tells which pair of cells, $\{a,b\}$ or $\{c,d\}$ (or $\{a,c\}$, $\{b,d\}$), it starts in, and the top colour then tells $\eta$ of its start cell by (iii).
\end{proof}

\begin{lemma}[Six states]\label{lem:SQsix}
Let $n\ge4$ and let $(x,y)$ be an inner cluster.
\begin{enumerate}[label=(\roman*)]
\item The reachable states are the six $2$-subsets of $\{a,b,c,d\}$. With the cells whose top is blue in brackets they are: $\{a,d\}$ (none; solved), $\{b,d\}$ ($a,b$), $\{a,c\}$ ($c,d$), $\{c,d\}$ ($a,c$), $\{a,b\}$ ($b,d$), $\{b,c\}$ ($a,b,c,d$).
\item A flip acts on states by $T\mapsto T\cdot\tau$ with $\tau$ its transposition; each of $H_1,H_2,V_1,V_2$ fixes two states and exchanges the solved state with one other state.
\item All $6^{N^2}$ combinations of states of the $N^2$ inner clusters are reachable.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) and (ii) follow from Lemma~\ref{lem:SQstate}(ii)--(iv), by listing the six $2$-subsets. (iii) The word $W$ of Lemma~\ref{lem:SQsweep} below, with one column, one row and the triple of a prescribed state, acts on one inner cluster by the permutation that solves that state and on every other cell as the identity; its inverse therefore sets that cluster from solved to the prescribed state and changes nothing else.
\end{proof}

The six states are the six edges of a tetrahedron on the vertices $a,b,c,d$, and the flips act as the symmetric group $S_4$ on these edges. This is the reason for the number $6$, and hence for the constant $\frac14\ln6$ of the counting bound below.

\subsection{The two-flip gadget and the cleanup phases}
\label{sec:SQgadgets}

Before the single-flip argument we record the older device, in which a row is flipped twice. It is used below in two places only: to show that all combinations of states are reachable, and to clean up the edge clusters. The idea of the gadget is to solve all six states with the same two row flips, and to let only the column flips depend on the state. Write $V:=\langle V_1,V_2\rangle=\{e,V_1,V_2,V_{12}\}$, with $V_{12}:=V_1V_2$.

\begin{lemma}[Universal gadget with two row flips]\label{lem:SQgadget}
Let $\tau:=H_1=(a\,b)$. For every state $T$ there are $c_0,c_1\in V$ such that, with $c_2:=c_0c_1$, the permutation $\pi_T:=c_0\,\tau\,c_1\,\tau\,c_2$ satisfies $T\cdot\pi_T=\{a,d\}$. A choice is given by the \emph{gadget table} (Table~\ref{tab:gadget}), whose words have at most $6$ flips.
\end{lemma}

\begin{proof}
$V$ is abelian of exponent two, so $c_2=c_0c_1$ gives $\pi_T=c_0\,\kappa\,c_0$ with $\kappa:=\tau c_1\tau c_1$. Computing from left to right: $\kappa=e$ for $c_1=e$; $\kappa=(a\,c\,b)$ for $c_1=(a\,c)$; $\kappa=(a\,b\,d)$ for $c_1=(b\,d)$; $\kappa=(a\,b)(c\,d)$ for $c_1=V_{12}$. The state solved by $(c_0,c_1)$ is $\{a,d\}\cdot\pi_T^{-1}=((\{a,d\}\cdot c_0)\cdot\kappa^{-1})\cdot c_0$, and evaluating this for the five non-trivial rows gives the table.
\end{proof}

Two row letters are the minimum for this kind of gadget. The rows outside the swept set see only the row letters, a word in $H_1,H_2$, which must be the identity; since $\langle H_1,H_2\rangle\cong\mathbb{Z}_2^2$, each of $H_1,H_2$ occurs an even number of times, and a non-trivial gadget needs at least two row letters. The table attains this with only $H_1$.

\begin{lemma}[One sweep]\label{lem:SQsweep}
Let $n\ge4$, let $X\subseteq[1,N]$ with $|X|\le\ell$, and let $Y\subseteq[1,N]$ be any set of rows. For each $x\in X$ let $(c_0(x),c_1(x),c_2(x))$ be a triple of Lemma~\ref{lem:SQgadget} for some state $T_x$, let $\pi_x:=c_0(x)\,\tau\,c_1(x)\,\tau\,c_2(x)$, and let $\Gamma_k:=\{x:V_1\text{ occurs in }c_k(x)\}\cup\{\bx:V_2\text{ occurs in }c_k(x)\}$. The word
\[
W:=C_{\Gamma_0}\,R_{Y}\,C_{\Gamma_1}\,R_{Y}\,C_{\Gamma_2}
\]
is legal at every $n\ge4$, acts by $\pi_x$ on the clusters $(x,y)$ of $X\times Y$, and acts as the identity on every other cell. In particular, for $y\in[1,N]$ let $p(y):=(T(x,y))_{x\in X}$ be the pattern of states of row $y$ on $X$ in the current position; for a pattern $p$ other than the all-solved one let $Y_p:=\{y\in[1,N]:p(y)=p\}$, and let $W_p$ be the word $W$ with $Y=Y_p$ and with the triples of the states $T_x=p_x$. Then $W_p$ solves every cluster in $X\times Y_p$, changes no other cell, and has length $2|Y_p|+\sum_{x\in X}\mathrm{cost}(p_x)\le2|Y_p|+4\ell$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:SQstate}(ii), the inner cluster $(x,y)$ sees $c_0(x)\tau c_1(x)\tau c_2(x)=\pi_x$ if $x\in X$, $y\in Y$ (for $W_p$ this is $\pi_{p_x}$, which solves it); $c_0c_1c_2=e$ if $x\in X$, $y\notin Y$; $\tau\tau=e$ if $x\notin X$, $y\in Y$; and nothing otherwise. Rows and columns $0$ and $n-1$ are never used, so edge clusters and the corner see either column letters with product $e$ in $V$ or one row twice. A cross cluster $(m,y)$ sees $R_y$ twice and never $C_m$, so its cubie at $(m,y)$ is turned over twice in place; a cross cluster $(x,m)$ sees $C_x,C_{\bx}$ an even number of times each and never $R_m$; the centre sees nothing.
\end{proof}

The words $W_p$ for different patterns move disjoint sets of rows and change disjoint sets of clusters, so the sweeps of one strip can be played in any order, all with the patterns read at the start of the strip.

\begin{remark}[The sweep bound]\label{rem:SQsweep}
Cut $[1,N]$ into $\lceil N/\ell\rceil$ strips of at most $\ell$ indices, and in each strip play $W_p$ for each non-solved pattern $p$ that occurs. Each row lies in at most one $Y_p$ per strip and pays $2$ flips; at most $\min(N,6^\ell-1)$ patterns occur, each paying at most $4\ell$ column flips. So all inner clusters are solved, without changing any other cell, by at most $\lceil N/\ell\rceil\bigl(2N+4\ell\min(N,6^\ell-1)\bigr)$ flips, and with $\ell\approx\log_6N$ and the cleanup below this gives $\limsup D_\SQ(n)\ln n/n^2\le\frac12\ln6$, twice the counting constant. Theorem~\ref{thm:SQ} supersedes this bound, and we do not use it.
\end{remark}

The cleanup of the clusters that are not inner runs in three phases, before the inner clusters are treated, and each phase leaves the clusters of the earlier phases unchanged.
\begin{itemize}[leftmargin=2em]
\item \emph{Special clusters} (at most $6$ flips for even $n$, $3071$ for odd $n$). These are the corner cluster and, for odd $n$, the centre $(m,m)$ and the cross clusters $(m,0)$ and $(0,m)$. Their joint state depends only on the subsequence of the six flips $R_0,R_m,R_{n-1},C_0,C_m,C_{n-1}$, so it lies in one orbit of the group these generate. That orbit has at most $24\cdot2\cdot8\cdot8=3072$ elements, and the Schreier graph on it, with involutive generators, is connected, so $3071$ flips suffice. For even $n$ only the corner is special, and any $\sigma\in S_4$ is a product of at most $6$ adjacent transpositions along the path $c$--$a$--$b$--$d$, whose edges are $C_0=(a\,c)$, $R_0=(a\,b)$ and $C_{n-1}=(b\,d)$.
\item \emph{Edge clusters} (at most $10$ flips each, $2N$ clusters). For the cluster $(x,0)$, $1\le x\le N$, with state $\sigma\in S_4$: first the gadget word for its pair $T$ with $\tau=R_0$, at most $6$ flips; then $T=\{a,d\}$, so $\sigma\in\{e,(a\,d),(b\,c),(a\,d)(b\,c)\}$, solved by nothing, $R_0C_{\bx}R_0=(a\,d)$, $R_0C_xR_0=(b\,c)$ or $R_0C_xC_{\bx}R_0=(a\,d)(b\,c)$, at most $4$ flips. Rows $0$ and $n-1$ are used an even number of times and no other row, so the other edge clusters $(x',0)$ see $(a\,b)^{\rm even}(c\,d)^{\rm even}=e$, the corner sees $R_0$ an even number of times, and $(m,0)$ sees $R_0$ an even number of times and no $C_m$. The words use $C_x$ an odd number of times and may disturb inner clusters and the clusters $(x,m)$; this is allowed, because those are solved later. The clusters $(0,y)$ are treated in the same way with $C_0$ in place of $R_0$.
\item \emph{Cross clusters} (odd $n$; at most $4$ flips each, $2N$ clusters). For any word, the sum of the two top bits of $(m,y)$ is congruent to $\#R_y+\#R_{\by}$ (column flips add $(1,1)$); the sign of $\sigma_{0,y}$ is congruent to $\#R_y+\#R_{\by}+\#C_0+\#C_{n-1}$; and the parity of the total turnovers of the two cubies of $(0,m)$ is $\#C_0+\#C_{n-1}$, which is $0$ when $(0,m)$ is solved. After the first two phases, therefore, the two top bits of $(m,y)$ are equal. If they are both $1$, the word $R_yC_mR_yC_m$ solves the cluster; it uses $R_y$ and $C_m$ twice each and so changes no other cluster. The clusters $(x,m)$ are symmetric.
\end{itemize}
Altogether the cleanup costs at most $20N+8N+3071=28N+3071$ flips.

\begin{lemma}[Cleanup]\label{lem:SQcleanup}
Let $n\ge4$. From every reachable position there is a word of at most $28N+3071$ flips, legal at $n$, after which every cell that is not in an inner cluster shows its start colouring.
\end{lemma}

\begin{proof}
This is the three phases above, in the order given. Every word in them is a word in the $2n$ flips.
\end{proof}

Two comments on this statement. First, it speaks of colourings, not of cubies: for odd $n$ the two cubies of a cross cluster $(m,y)$ or $(x,m)$ with $1\le x,y\le N$ look alike and may have been exchanged. Second, only the edge-cluster phase can disturb inner clusters; the flips of the special clusters never touch one. Nothing is assumed about the inner clusters after the cleanup. From here on the six special flips $R_0,R_m,R_{n-1},C_0,C_m,C_{n-1}$ are not used again.

\subsection{A row flip seen through the column flips}

We now flip a row only once. Consider an inner cluster $(x,y)$ and the short word $C_x\,R_y\,C_x$. On the four cells it acts as $(a\,c)(a\,b)(a\,c)=(b\,c)$: the row flip $(a\,b)$ has been conjugated by the column flip that preceded it. A cluster in another column of the same row sees only $R_y$, that is $(a\,b)$. So one row flip acts as different transpositions in different columns, depending on which column flips are ``open'' when it is played, and the column flips themselves cancel. The following identity says this in general. Throughout, permutations of the four points $a,b,c,d$ are composed from left to right, and $V=\{e,(a\,c),(b\,d),(a\,c)(b\,d)\}$ as above.

\begin{lemma}[Prefix identity]\label{lem:D}
Let $k\ge0$, let $r_1,\dots,r_k$ be arbitrary permutations of $\{a,b,c,d\}$ and $c_1,\dots,c_k\in V$. Put $\Gamma_0:=e$ and $\Gamma_i:=c_1c_2\cdots c_i$ for $1\le i\le k$. Then
\[
r_1c_1\,r_2c_2\cdots r_kc_k=\Bigl(\prod_{i=1}^k\Gamma_{i-1}\,r_i\,\Gamma_{i-1}\Bigr)\cdot\Gamma_k\qquad(\text{product from left to right}).
\]
\end{lemma}

\begin{proof}
Induction on $k$. For $k=0$ both sides are $e$. For the step, the left side for $k$ equals, by induction, $\Pi_{k-1}\cdot\Gamma_{k-1}\cdot r_kc_k$, where $\Pi_{k-1}$ is the product up to $k-1$. Since $V$ has exponent $2$, $\Gamma_{k-1}^2=e$, and $\Gamma_{k-1}r_kc_k=(\Gamma_{k-1}r_k\Gamma_{k-1})\cdot\Gamma_{k-1}c_k=(\Gamma_{k-1}r_k\Gamma_{k-1})\cdot\Gamma_k$.
\end{proof}

For $\Gamma\in V$ and a permutation $l$ write $l^\Gamma:=\Gamma\,l\,\Gamma$; for a transposition, $(p\,q)^\Gamma=(p\cdot\Gamma\ \ q\cdot\Gamma)$. Let
\[
\Tr:=\{(a\,b),(b\,c),(c\,d),(a\,d)\}\,,
\]
the four edges of the cycle $a$--$b$--$c$--$d$--$a$. The \emph{conjugation table} (Table~\ref{tab:conj}) lists $(a\,b)^\Gamma$ for the four $\Gamma\in V$: it is $(a\,b)$, $(b\,c)$, $(a\,d)$, $(c\,d)$ for $\Gamma=e$, $(a\,c)$, $(b\,d)$, $(a\,c)(b\,d)$. So $\Gamma\mapsto(a\,b)^\Gamma$ is a bijection from $V$ onto $\Tr$, and it restricts to a bijection from $\{e,(b\,d)\}$ onto $\{(a\,b),(a\,d)\}$.

\begin{corollary}[One row flip inside a closed column word]\label{cor:D}
Let $n\ge4$ and let $(x,y)$ be a cluster with $0\le x,y\le N$. Let $w=B_1c^{(1)}B_2c^{(2)}\cdots B_kc^{(k)}$ be a word in which each $B_i$ is a product of row flips and each $c^{(i)}$ is a product of column flips, any of them possibly empty. Suppose that $R_{\by}$ does not occur in $w$, that $R_y$ occurs in exactly one block $B_{i_0}$, exactly once, and that each of $C_x$, $C_{\bx}$ occurs an even number of times in $w$. Let $\Gamma\in V$ be the product of the letters $(a\,c)$ for each $C_x$ and $(b\,d)$ for each $C_{\bx}$ occurring in $c^{(1)},\dots,c^{(i_0-1)}$. Then the cluster permutation is $\sigma_{x,y}(w)=(a\,b)^\Gamma$.
\end{corollary}

\begin{proof}
The cluster permutation of a word is the product of the transpositions of its letters, and only $R_y,R_{\by},C_x,C_{\bx}$ contribute. So $\sigma_{x,y}(w)=r_1c_1\cdots r_kc_k$ with $r_i=(a\,b)$ for $i=i_0$ and $r_i=e$ otherwise, and $c_i\in V$ the product of $(a\,c)$, $(b\,d)$ over the letters $C_x$, $C_{\bx}$ in $c^{(i)}$. Lemma~\ref{lem:D} gives $\sigma=\Gamma_{i_0-1}(a\,b)\Gamma_{i_0-1}\cdot\Gamma_k$, and $\Gamma_{i_0-1}=\Gamma$, $\Gamma_k=e$.
\end{proof}

\subsection{The single-flip round}

A round must give every row of a strip its own conjugating element $\Gamma$, for all columns of the strip at once, while flipping each column an even number of times. We let the columns of the strip run through all patterns of ``open'' column flips along a closed Gray walk, in which consecutive patterns differ in one flip, and we flip each row at the moment when the pattern is the one it wants.

\begin{lemma}[Closed Gray walk]\label{lem:GW}
Let $b\ge1$. For $0\le i\le2^b-1$ put $G_i:=i\oplus\lfloor i/2\rfloor$, read as a string of $b$ bits ($\oplus$ is the bitwise exclusive or), and $G_{2^b}:=G_0=0$. Then: (i) $G_0,\dots,G_{2^b-1}$ are the $2^b$ elements of $\mathbb Z_2^b$, each exactly once; (ii) for $0\le i\le2^b-1$, $G_i$ and $G_{i+1}$ differ in exactly one bit; (iii) every bit is changed an even number of times along $G_0,G_1,\dots,G_{2^b}$.
\end{lemma}

\begin{proof}
(i) The map $i\mapsto i\oplus\lfloor i/2\rfloor$ is injective on $\{0,\dots,2^b-1\}$: bit $b-1$ of $G_i$ is bit $b-1$ of $i$, and bit $t$ of $i$ is bit $t$ of $G_i$ xor bit $t+1$ of $i$, so $i$ is recovered from $G_i$ from the top bit down. (ii) For $i\le2^b-2$ let $t$ be the number of trailing $1$-bits of $i$; then $i\oplus(i+1)=2^{t+1}-1$ and $G_i\oplus G_{i+1}=(2^{t+1}-1)\oplus(2^t-1)=2^t$, one bit. For $i=2^b-1$: $G_{2^b-1}=(2^b-1)\oplus(2^{b-1}-1)=2^{b-1}$, which differs from $G_{2^b}=0$ in one bit. (iii) The walk starts and ends at $0$.
\end{proof}

For $b=1$ the walk is $0,1,0$: the same bit is changed twice. For $b=2$ it is $00,01,11,10,00$. The walk has exactly $2^b$ steps.

\begin{definition}[Round word]\label{def:round}
Fix $n\ge4$, so that $N\ge1$, a non-empty strip $X=\{x_1<x_2<\dots<x_w\}\subseteq[1,N]$, a mode $\varsigma\in\{1,2\}$, and a map $\phi:[1,N]\to\mathbb Z_2^b$, the \emph{wanted pattern} of each row, where $b:=2w$ for $\varsigma=1$ and $b:=w$ for $\varsigma=2$. Bits are numbered from $0$, and each bit belongs to one column flip:
\begin{itemize}[leftmargin=2em]
\item $\varsigma=1$: bit $2(i-1)$ belongs to $C_{x_i}$ and bit $2(i-1)+1$ to $C_{\bx_i}$, for $1\le i\le w$;
\item $\varsigma=2$: bit $i-1$ belongs to $C_{\bx_i}$.
\end{itemize}
For a pattern $p\in\mathbb Z_2^b$ and $x=x_i\in X$ let $\Gamma_x(p)\in V$ be $(a\,c)^{\text{bit }2(i-1)\text{ of }p}\,(b\,d)^{\text{bit }2(i-1)+1\text{ of }p}$ for $\varsigma=1$, and $(b\,d)^{\text{bit }i-1\text{ of }p}$ for $\varsigma=2$. With $G_i$ as in Lemma~\ref{lem:GW} and $\cR_i:=\{y\in[1,N]:\phi(y)=G_i\}$, the round word is
\[
\Round(X,\varsigma,\phi):=R_{\cR_0}\,\vartheta_0\,R_{\cR_1}\,\vartheta_1\cdots R_{\cR_{2^b-1}}\,\vartheta_{2^b-1}\,,
\]
where $R_{\cR}$ is the product of the flips $R_y$, $y\in\cR$, in increasing $y$, and $\vartheta_i$ is the single column flip of the bit in which $G_i$ and $G_{i+1}$ differ.
\end{definition}

\begin{lemma}[Single-flip round]\label{lem:R}
Let $n\ge4$, of either parity, and let $X\subseteq[1,N]$ be non-empty, $\varsigma\in\{1,2\}$ and $\phi$ as in Definition~\ref{def:round}.
\begin{enumerate}[label=(\alph*),start=0]
\item[(0)] \emph{Legal at $n$, and length.} Every letter of $\Round(X,\varsigma,\phi)$ is one of the $2n$ flips: $R_y$ with $1\le y\le N$, or $C_x$, $C_{\bx}$ with $x\in X$ (only $C_{\bx}$ if $\varsigma=2$). The word never uses the rows $0$, $n-1$, $m$, or $\by$ with $y\le N$, nor the columns $0$, $n-1$, $m$. Every $R_y$, $1\le y\le N$, occurs exactly once, and each of $C_x$, $C_{\bx}$ occurs an even number of times. The length is exactly $N+2^b$, that is $N+4^{|X|}$ for $\varsigma=1$ and $N+2^{|X|}$ for $\varsigma=2$.
\end{enumerate}
The whole round word acts on the clusters as follows.
\begin{enumerate}[label=(\alph*)]
\item An inner cluster $(x,y)$ with $x\in X$, $1\le y\le N$, undergoes the transposition $(a\,b)^{\Gamma_x(\phi(y))}\in\Tr$; for $\varsigma=2$ it is $(a\,b)$ or $(a\,d)$.
\item An inner cluster $(x,y)$ with $x\notin X$, $1\le x,y\le N$, undergoes the transposition $(a\,b)$. On states this fixes $ab$ and $cd$ and exchanges $ad$ with $bd$ and $ac$ with $bc$.
\item An edge cluster $(0,y)$, $1\le y\le N$, undergoes the transposition $(a\,b)$ of its cells $(0,y)$ and $(n-1,y)$.
\item For odd $n$, in a cross cluster $(m,y)$, $1\le y\le N$, the cubie at $(m,y)$ is turned over in place once.
\item An edge cluster $(x,0)$, $1\le x\le N$, is unchanged, cubies and orientations.
\item For odd $n$, a cross cluster $(x,m)$, $1\le x\le N$, is unchanged.
\item The corner cluster $(0,0)$ and, for odd $n$, the centre $(m,m)$ and the clusters $(m,0)$, $(0,m)$ are not touched by any letter.
\item After any even number, in total, of round words (with any $X$, $\varsigma$, $\phi$) and of blocks $R_{[1,N]}$, in any order, the clusters of {\rm(c)} and {\rm(d)} are unchanged as well.
\end{enumerate}
\end{lemma}

\begin{proof}
(0) For $1\le x\le N$ we have $n-1-N\le\bx\le n-2$, and $n-1-N$ equals $N+1$ for even $n$ and $m+1=N+2$ for odd $n$. So $\bx$ is none of $0,\dots,N$, $m$, $n-1$. The rows used are $1,\dots,N$, which exclude $0$, $m$, $n-1$ and every $\by\ge n-1-N>N$. By Lemma~\ref{lem:GW}(i) each $y$ lies in exactly one $\cR_i$; by (iii) each bit's column is flipped an even number of times; by (ii) there are $2^b$ column flips.

(a) Corollary~\ref{cor:D} applies to $(x,y)$: $R_{\by}$ is absent, $R_y$ occurs once, in the block $\cR_{i_0}$ with $G_{i_0}=\phi(y)$, and $C_x$, $C_{\bx}$ are even. The column flips before that block are the steps $G_0\to G_1\to\dots\to G_{i_0}$, and a bit of $G_{i_0}$ is $1$ exactly when its column was flipped an odd number of times; so $\Gamma=\Gamma_x(\phi(y))$. For $\varsigma=2$, $\Gamma\in\{e,(b\,d)\}$ and the conjugation table gives $(a\,b)$ or $(a\,d)$.

(b) No letter $C_x$ or $C_{\bx}$ occurs: $x\notin X$, and by (0) neither $x$ nor $\bx$ equals $x'$ or $\bx'$ for an $x'\in X$. The cluster sees $R_y$ once.

(c) The cluster $(0,y)$ is moved only by $R_y$, $R_{\by}$, $C_0$, $C_{n-1}$, and only $R_y$ occurs, once. (d) The cluster $(m,y)$ is moved only by $C_m$, $R_y$, $R_{\by}$; only $R_y$ occurs, once, and it turns the cubie at $(m,y)$ over in place.

(e) The cluster $(x,0)$, with cells $a=(x,0)$, $b=(\bx,0)$, $c=(x,n-1)$, $d=(\bx,n-1)$, is moved only by $R_0$, $R_{n-1}$, $C_x$, $C_{\bx}$. Only $C_x$ and $C_{\bx}$ occur, as $(a\,c)$ and $(b\,d)$, which commute, each an even number of times; the product is $e$, and orientations follow from positions (Lemma~\ref{lem:SQorient}). (f) The cluster $(x,m)$ is moved only by $R_m$, $C_x$, $C_{\bx}$; $R_m$ is absent, and $C_x$, $C_{\bx}$ each occur an even number of times, so the turnovers in place cancel. (g) These clusters are moved only by $R_0,R_m,R_{n-1},C_0,C_m,C_{n-1}$, and none occurs.

(h) Each round word and each block $R_{[1,N]}$ contains $R_y$ exactly once and contains none of $R_{\by}$, $C_0$, $C_{n-1}$, $C_m$. So $(0,y)$ undergoes an even power of $(a\,b)$, which is $e$, with orientations by Lemma~\ref{lem:SQorient}, and the cubie at $(m,y)$ is turned over in place an even number of times.
\end{proof}

Let us stress the wording of (b), (c) and (d). The transposition $(a\,b)$ that a round leaves on every inner cluster outside its strip is a \emph{known} factor, not a trivial one. This is the carry-over. It is absorbed only through the schedule below. The clusters of (c) and (d) are restored only at the end, by the even total number of rounds; in between they are disturbed, which is allowed because no step reads them.

\subsection{The state table and the parity sets}
\label{sec:SQstates}

We write the six states of an inner cluster as $ad$, $bc$, $ab$, $cd$, $ac$, $bd$, so that $ad=\{a,d\}$ is the solved state, and $T\cdot\tau$ for the image of the $2$-subset $T$ under $\tau$. Relative to the cycle $a$--$b$--$c$--$d$--$a$ the states $ab,bc,cd,ad$ are its \emph{edges} and $ac,bd$ its \emph{diagonals}. One rule gives every entry below: the transposition $(p\,q)$ fixes the $2$-subset $\{p,q\}$ and its complement, and for the other two points $r,s$ it exchanges $\{p,r\}$ with $\{q,r\}$ and $\{p,s\}$ with $\{q,s\}$. So
\begin{itemize}[leftmargin=2em]
\item $(a\,b)$ fixes $ab$, $cd$ and exchanges $ad\leftrightarrow bd$, $ac\leftrightarrow bc$;
\item $(b\,c)$ fixes $bc$, $ad$ and exchanges $ab\leftrightarrow ac$, $bd\leftrightarrow cd$;
\item $(c\,d)$ fixes $cd$, $ab$ and exchanges $ac\leftrightarrow ad$, $bc\leftrightarrow bd$;
\item $(a\,d)$ fixes $ad$, $bc$ and exchanges $ab\leftrightarrow bd$, $ac\leftrightarrow cd$.
\end{itemize}
A cluster will receive, in time order, a known power $(a\,b)^{u_0}$, a first letter $t_1\in\Tr$, a known power $(a\,b)^{u_1}$, a second letter $t_2\in\{(a\,b),(a\,d)\}$, and a known power $(a\,b)^{u_2}$. Reading backwards from the solved state defines the sets of states that must be reached at each stage.

\begin{lemma}[State table and parity sets]\label{lem:Y}
\begin{enumerate}[label=(Y\arabic*)]
\item The images $T\cdot t$ of the six states $T$ under the four $t\in\Tr$ are those of the \emph{state table} (Table~\ref{tab:Y1}).
\item For an edge state $T$, $T\cdot\Tr=\{T,ac,bd\}$, three states. For a diagonal state its four images are the four edge states, all distinct. Hence for a set $\cY$ of two states, $\cY\cdot\Tr$ is all six states if and only if $\cY$ consists of one edge state and one diagonal state.
\item For $u_2\in\{0,1\}$ put $\cZ(u_2):=ad\cdot(a\,b)^{u_2}$ and $\cW(u_2):=\cZ(u_2)\cdot\{(a\,b),(a\,d)\}$, and for $u_1\in\{0,1\}$ put $\cY(u_1,u_2):=\cW(u_2)\cdot(a\,b)^{u_1}$; for integers $u_1,u_2$ these symbols mean the values at $u_1,u_2$ modulo $2$. Their values are those of the \emph{parity-set tables} (Tables~\ref{tab:Y3a} and~\ref{tab:Y3b}). In particular $\cY(u_1,u_2)\cdot\Tr$ is the set of all six states unless $u_1$ is even and $u_2$ is odd, in which case $\cY=\{ad,ab\}$ and the states $bc$ and $cd$ are missing.
\item For every $u_2$ and every $S_2\in\cW(u_2)$ there is exactly one $t_2\in\{(a\,b),(a\,d)\}$ with $S_2\cdot t_2=\cZ(u_2)$; it is given by the \emph{second-round letter table} (Table~\ref{tab:Y4}).
\end{enumerate}
\end{lemma}

\begin{proof}
(Y1): each entry by the rule above. (Y2): the rows of the state table; two edge states give at most four states (two edges and the two diagonals), two diagonals give the four edge states, and an edge with a diagonal gives four edges and two diagonals. (Y3): $\cZ$ from the column $(a\,b)$; $\cW$ from the columns $(a\,b)$ and $(a\,d)$ of the rows $ad$ and $bd$; $\cY$ from the column $(a\,b)$; $\cY\cdot\Tr$ from the last column of the state table, the first three cases by (Y2) and the fourth as $\{ad,bd,ac\}\cup\{ab,ac,bd\}$. (Y4): the columns $(a\,b)$ and $(a\,d)$ of the rows $bd$, $ad$, $ab$; the other letter gives $ab$, $bd$, $ad$, $ab$ respectively, which is not $\cZ(u_2)$.
\end{proof}

The first letter is chosen by one of two \emph{first-round letter tables} $\cL_0$ and $\cL_1$ (Table~\ref{tab:L}): for a state $S_1$, $\cL_0[S_1]$ is the first letter $t_1$, in the order $(a\,b),(b\,c),(c\,d),(a\,d)$, with $S_1\cdot t_1\in\{ad,bd\}$, and $\cL_1[S_1]$ the first with $S_1\cdot t_1\in\{bd,ab\}$. Both exist for all six states by (Y3). Each letter of $\Tr$ corresponds to a pattern of column flips by the conjugation table read backwards: $(a\,b)$ to $e$ (no bit), $(b\,c)$ to $(a\,c)$ (the bit of $C_x$), $(a\,d)$ to $(b\,d)$ (the bit of $C_{\bx}$), and $(c\,d)$ to $(a\,c)(b\,d)$ (both bits).

\subsection{The two-round schedule}

The schedule cuts the columns into strips twice. In the first round the strips have width $\ell_1$ and every cluster gets a letter out of four; in the second round the strips are twice as wide and every cluster gets a letter out of two. Between and after its two letters a cluster receives the known factor $(a\,b)$ once for every other strip, and the only thing to arrange is the parity of these numbers: the bad case of (Y3), $u_1$ even and $u_2$ odd, must never occur.

\begin{definition}[Two-round schedule]\label{def:schedule}
Let $n\ge4$ and let $\ell_1\ge1$ be an integer.
\begin{enumerate}[label=(S\arabic*)]
\item \emph{First-round strips.} $J_1:=\lceil N/\ell_1\rceil$, and for $1\le j\le J_1$, $X_j:=\{x:(j-1)\ell_1+1\le x\le\min(j\ell_1,N)\}$. So $|X_j|=\ell_1$ for $j<J_1$ and $1\le|X_{J_1}|\le\ell_1$. Write $j_1(x):=\lceil x/\ell_1\rceil$ for the index of the strip containing $x$.
\item \emph{Second-round strips.} Strips with even $j$ are merged in pairs, and so are strips with odd $j$. Class A: $\#A:=\lfloor(J_1+2)/4\rfloor$ strips $A_i$, $1\le i\le\#A$, with $A_i:=X_{4i-2}\cup X_{4i}$ if $4i\le J_1$ and $A_i:=X_{4i-2}$ if $4i>J_1$. Class B: $\#B:=\lfloor(J_1+3)/4\rfloor$ strips $B_i$, $1\le i\le\#B$, with $B_i:=X_{4i-3}\cup X_{4i-1}$ if $4i-1\le J_1$ and $B_i:=X_{4i-3}$ if $4i-1>J_1$. Put $J_2:=\#A+\#B$. Every merged strip has between $1$ and $2\ell_1$ columns, and the $A_i$, $B_i$ partition $[1,N]$, because every $j\le J_1$ is $4i-3$, $4i-2$, $4i-1$ or $4i$ for exactly one $i$.
\item \emph{Positions.} Let $\varepsilon:=J_1\bmod2$. The strip $A_i$ is placed at position $k=2i-\varepsilon$, $1\le i\le\#A$. The $B$-strips fill the remaining positions of $\{1,\dots,J_2\}$ in increasing order of $i$. Write $X^{(2)}_k$ for the strip at position $k$ and $k_2(x)$ for the position of the strip containing $x$. All $A$-positions satisfy $k\equiv J_1\pmod2$.
\item \emph{Fix bit.} $f:=(J_1+J_2)\bmod2$.
\item \emph{Counters.} For a column $x\in[1,N]$: $u_0(x):=j_1(x)-1$, $u_1(x):=(J_1-j_1(x))+(k_2(x)-1)$, $u_2(x):=(J_2-k_2(x))+f$.
\item \emph{The word.} \emph{First round:} for $j=1,\dots,J_1$ in this order, read the states $S_1(x,y)$ of all clusters $(x,y)$, $x\in X_j$, $1\le y\le N$, from the top colours of the current position (Lemma~\ref{lem:SQstate}(iii)); put $t_1(x,y):=\cL_0[S_1(x,y)]$ if $u_2(x)$ is even and $\cL_1[S_1(x,y)]$ if $u_2(x)$ is odd; let $\phi(y)\in\mathbb Z_2^{2|X_j|}$ be the pattern with $(a\,b)^{\Gamma_x(\phi(y))}=t_1(x,y)$ for every $x\in X_j$; play $\Round(X_j,1,\phi)$. \emph{Second round:} for $k=1,\dots,J_2$ in this order, read the states $S_2(x,y)$, $x\in X^{(2)}_k$, $1\le y\le N$, from the current position; let $t_2(x,y)$ be the letter of Table~\ref{tab:Y4} for $u_2(x)\bmod2$ and $S_2(x,y)$; let the bit of column $x$ in $\phi(y)\in\mathbb Z_2^{|X^{(2)}_k|}$ be $0$ if $t_2=(a\,b)$ and $1$ if $t_2=(a\,d)$; play $\Round(X^{(2)}_k,2,\phi)$, with the columns of $X^{(2)}_k$ in increasing order. \emph{Fix:} if $f=1$, play $R_1R_2\cdots R_N$.
\end{enumerate}
\end{definition}

Every choice is fixed: the strips are consecutive intervals, the merging pairs $j$ with $j+2$ inside each class from the smallest $j$ on, the positions are given by (S3), the walk is the Gray walk of Lemma~\ref{lem:GW} with the bit numbering of Definition~\ref{def:round}, rows inside a block come in increasing order, the first letter is given by the tables $\cL_0$, $\cL_1$, and the second letter is unique. That the second-round table applies, that is $S_2\in\cW(u_2)$, is part of Lemma~\ref{lem:SQcorrect}. For instance, for $J_1=5$ the first-round strips $X_1,\dots,X_5$ are merged into $A_1=X_2\cup X_4$, $B_1=X_1\cup X_3$ and $B_2=X_5$; then $J_2=3$, $\varepsilon=1$, $A_1$ sits at position $1$, $B_1$ and $B_2$ at positions $2$ and $3$, and $f=0$.

\begin{lemma}[Strip counts]\label{lem:J}
For every $J_1\ge1$: (i) $\#B\ge\#A$ and $J_2\ge2\cdot\#A$, so the positions of {\rm(S3)} exist ($1\le2i-\varepsilon\le J_2$); (ii) $J_2\le\lceil J_1/2\rceil+1$; (iii) $J_2+f\le\lceil J_1/2\rceil+1$; (iv) $\lceil J_1/2\rceil=\lceil N/(2\ell_1)\rceil$.
\end{lemma}

\begin{proof}
Write $J_1=4q+r$ with $q\ge0$ and $r\in\{0,1,2,3\}$.
\begin{center}\small
\begin{tabular}{ccccccc}
\toprule
$r$ & $\#A$ & $\#B$ & $J_2$ & $\lceil J_1/2\rceil$ & $f$ & $J_2+f$\\\midrule
$0$ & $q$ & $q$ & $2q$ & $2q$ & $0$ & $\lceil J_1/2\rceil$\\
$1$ & $q$ & $q+1$ & $2q+1$ & $2q+1$ & $0$ & $\lceil J_1/2\rceil$\\
$2$ & $q+1$ & $q+1$ & $2q+2$ & $2q+1$ & $0$ & $\lceil J_1/2\rceil+1$\\
$3$ & $q+1$ & $q+1$ & $2q+2$ & $2q+2$ & $1$ & $\lceil J_1/2\rceil+1$\\\bottomrule
\end{tabular}
\end{center}
(i)--(iii) are read off. (iv) For an integer $t$ and a real $z$: $t\ge\lceil z\rceil/2$ if and only if $2t\ge\lceil z\rceil$, if and only if $2t\ge z$, if and only if $t\ge z/2$; so $\lceil\lceil N/\ell_1\rceil/2\rceil=\lceil N/(2\ell_1)\rceil$.
\end{proof}

\begin{lemma}[Parity rule]\label{lem:U}
Let $n\ge4$ and $\ell_1\ge1$. For every column $x\in[1,N]$: (i) $u_1(x)+u_2(x)\equiv j_1(x)+1\pmod2$; (ii) if $j_1(x)$ is even then $u_2(x)$ is even; (iii) if $u_2(x)$ is odd then $u_1(x)$ is odd. So the case ``$u_1$ even, $u_2$ odd'' never occurs.
\end{lemma}

\begin{proof}
(i) $u_1+u_2=J_1-j_1+J_2-1+f\equiv(J_1+J_2+f)-j_1-1\equiv j_1+1$, because $J_1+J_2+f$ is even by (S4). (ii) If $j_1(x)$ is even, $x$ lies in an $A$-strip, placed at a position $k_2\equiv J_1\pmod2$ by (S3); so $u_2=J_2-k_2+f\equiv J_2+J_1+f\equiv0$. (iii) If $u_2$ is odd then $j_1$ is odd by (ii), so $u_1+u_2$ is even by (i), and $u_1$ is odd.
\end{proof}

No empty strip is ever added: Lemma~\ref{lem:J}(i) shows that the positions required by (S3) exist for every $J_1\ge1$. The two classes need not alternate either; the $B$-strips may sit anywhere, since their columns fall under the cases (even, even) and (odd, odd).

\begin{lemma}[Correctness of the schedule]\label{lem:SQcorrect}
Let $n\ge4$, let $\ell_1\ge1$ be an integer and let $p$ be a reachable position. Run the cleanup of Lemma~\ref{lem:SQcleanup}, and then the word of {\rm(S6)}, which we call the \emph{bulk}. Then every letter wanted in {\rm(S6)} exists, the bulk is legal at $n$, and after it every inner cluster is in state $ad$ and every cell outside the inner clusters shows the colouring it had after the cleanup. The final position is the start position, which is in the solved set.
\end{lemma}

\begin{proof}
\emph{Legality.} Lemma~\ref{lem:R}(0) for each round word; the fix uses $R_y$ with $1\le y\le N$.

\emph{Cells outside the inner clusters.} The bulk consists of $J_1+J_2$ round words and $f$ blocks $R_{[1,N]}$, and $J_1+J_2+f$ is even by (S4). By Lemma~\ref{lem:R}(e), (f), (g), each round word acts as the identity on the clusters $(x,0)$ and $(x,m)$, the corner, the centre, $(m,0)$ and $(0,m)$, and so does the fix block, which uses rows $1,\dots,N$ only. By Lemma~\ref{lem:R}(h) the whole bulk leaves every cubie of the clusters $(0,y)$ and $(m,y)$ in its cell, the same side up. These are all clusters that are not inner, since a cluster index has both entries in $\{0\}\cup[1,N]$, or $m$ for odd $n$.

\emph{Inner clusters.} Fix $(x,y)$ with $1\le x,y\le N$, and write $j_1=j_1(x)$, $k_2=k_2(x)$, $u_i=u_i(x)$. A word acts on the state by $T\mapsto T\cdot\sigma_{x,y}(\text{word})$ (Lemma~\ref{lem:SQsix}(ii)). Let $T_0$ be the state at the start of the bulk. In order of time:
\begin{enumerate}[label=(\roman*)]
\item At the start of the first-round strip $j_1$ the state is $S_1=T_0\cdot(a\,b)^{u_0}$: each of the $j_1-1=u_0$ earlier round words has $x\notin X_j$ and contributes $(a\,b)$, by Lemma~\ref{lem:R}(b). (The schedule reads $S_1$ from the position and does not need this formula.)
\item By Lemma~\ref{lem:U}(iii) the pair $(u_1,u_2)$ is not (even, odd). If $u_2$ is even, $\cY(u_1,u_2)=\{ad,bd\}$ for both parities of $u_1$, and $\cL_0$ gives $t_1\in\Tr$ with $S_1\cdot t_1\in\cY(u_1,u_2)$. If $u_2$ is odd then $u_1$ is odd, $\cY(u_1,u_2)=\{bd,ab\}$, and $\cL_1$ does. The pattern $\phi(y)$ realizes $t_1$: $\Gamma\mapsto(a\,b)^\Gamma$ is a bijection from $V$ onto $\Tr$, and by Lemma~\ref{lem:R}(a) the word $\Round(X_{j_1},1,\phi)$ acts on $(x,y)$ by $(a\,b)^{\Gamma_x(\phi(y))}=t_1$. The patterns of different columns of the strip are independent coordinates of $\phi(y)$, and different rows have their own $\phi(y)$, so all clusters of the strip get their letters at once. After the strip the state is $S_1\cdot t_1\in\cY(u_1,u_2)$.
\item Between that strip and the second-round strip $k_2$ the cluster receives $(a\,b)$ from the $J_1-j_1$ later first-round words and from the $k_2-1$ earlier second-round words (Lemma~\ref{lem:R}(b); $x$ lies in exactly one second-round strip), in total $(a\,b)^{u_1}$. So at the start of the second-round strip $k_2$ the state is $S_2=S_1\cdot t_1\cdot(a\,b)^{u_1}\in\cY(u_1,u_2)\cdot(a\,b)^{u_1}=\cW(u_2)$.
\item By (Y4) there is exactly one $t_2\in\{(a\,b),(a\,d)\}$ with $S_2\cdot t_2=\cZ(u_2)$, and the bit of column $x$ in $\phi(y)$ realizes it, since $\{e,(b\,d)\}\to\{(a\,b),(a\,d)\}$ is a bijection (Lemma~\ref{lem:R}(a), $\varsigma=2$). After the strip the state is $\cZ(u_2)=ad\cdot(a\,b)^{u_2}$.
\item Afterwards the cluster receives $(a\,b)$ from the $J_2-k_2$ later second-round words and from the fix block if $f=1$: in total $(a\,b)^{u_2}$. The final state is $ad\cdot(a\,b)^{u_2}\cdot(a\,b)^{u_2}=ad$.
\end{enumerate}
The states are read at the start of each strip, and during the word of a strip its letters are fixed, so no read depends on a state that the same word is changing.

\emph{The final position.} Each inner cluster has $T=\{a,d\}$, so all its four tops are red (Lemma~\ref{lem:SQstate}(iii)), and inner cubies have no side stickers. Every other cell shows its start colouring, by Lemma~\ref{lem:SQcleanup} and the second step. So the colouring is the start colouring.
\end{proof}

\subsection{The bound with one column at a time}
\label{sec:SQbound}

\begin{theorem}[Rubik's Square, one column at a time]\label{thm:SQ}
For all $n\ge4$ and all integers $\ell_1\ge1$, with $N=\lfloor n/2\rfloor-1$,
\begin{equation}
D_\SQ(n)\ \le\ N\Bigl\lceil\frac N{\ell_1}\Bigr\rceil+N\Bigl\lceil\frac N{2\ell_1}\Bigr\rceil+\Bigl(\Bigl\lceil\frac N{\ell_1}\Bigr\rceil+\Bigl\lceil\frac N{2\ell_1}\Bigr\rceil+1\Bigr)4^{\ell_1}+29N+3071\,.
\label{eq:SQ}
\end{equation}
Let $n\ge514$, which for both parities of $n$ is the same as $N\ge256=4^4$. Put $L_4:=\log_4N\ge4$, $\ell_1:=\lfloor L_4-2\log_4L_4\rfloor$ and $\delta(N):=2\ln\log_4N+\ln4$. Then $\ell_1\ge2$, $4^{\ell_1}\le N/L_4^2$, $\ln N-\delta(N)\ge\frac14\ln N>0$, and
\begin{equation}
D_\SQ(n)\ \le\ \frac{\ln8\;N^2}{\ln N-\delta(N)}\Bigl(1+\frac1{L_4^2}\Bigr)+\frac{3N}{L_4^2}+31N+3071\,.
\label{eq:SQas}
\end{equation}
Hence $D_\SQ(n)\le\frac{\ln8}4\,n^2/\ln n+E_\SQ(n)$ with
\[
E_\SQ(n):=\Bigl[\frac{\ln8\;N^2}{\ln N-\delta(N)}-\frac{\ln8}4\frac{n^2}{\ln n}\Bigr]+\frac{\ln8\,(\ln4)^2N^2}{(\ln N-\delta(N))(\ln N)^2}+\frac{3(\ln4)^2N}{(\ln N)^2}+31N+3071\,,
\]
and for $n\ge514$
\[
E_\SQ(n)\le\frac{\ln8\;n^2\,(0.7+\delta(N))}{\ln N\,\ln n}+\frac{\ln8\,(\ln4)^2n^2}{(\ln N)^3}+\frac{3(\ln4)^2N}{(\ln N)^2}+31N+3071=O\Bigl(\frac{n^2\ln\ln n}{\ln^2n}\Bigr)\,.
\]
Moreover, for every $n\ge2$,
\begin{equation}
D_\SQ(n)\ \ge\ \frac{N^2\ln6}{\ln(2n)}-1\,,
\label{eq:SQLB}
\end{equation}
so that
\[
\tfrac14\ln6\ \le\ \liminf_{n\to\infty}\frac{D_\SQ(n)\ln n}{n^2}\ \le\ \limsup_{n\to\infty}\frac{D_\SQ(n)\ln n}{n^2}\ \le\ \tfrac14\ln8=\tfrac34\ln2\approx0.519860\,.
\]
\end{theorem}

\begin{proof}
\emph{The finite form.} By Lemma~\ref{lem:R}(0) a round word has $N+2^b$ flips, and the fix has $N$. So the bulk has exactly
\[
N\,(J_1+J_2+f)+\sum_{j=1}^{J_1}4^{|X_j|}+\sum_{k=1}^{J_2}2^{|X^{(2)}_k|}
\]
flips, the same for every position. Since $|X_j|\le\ell_1$ and $|X^{(2)}_k|\le2\ell_1$, each term of the two sums is at most $4^{\ell_1}$. With $J_1=\lceil N/\ell_1\rceil$ and Lemma~\ref{lem:J}(ii)--(iv) the bulk has at most $N\lceil N/\ell_1\rceil+N\lceil N/(2\ell_1)\rceil+N+(\lceil N/\ell_1\rceil+\lceil N/(2\ell_1)\rceil+1)4^{\ell_1}$ flips. Adding the $28N+3071$ flips of the cleanup, Lemma~\ref{lem:SQcorrect} gives~\eqref{eq:SQ}. In it, $N\lceil N/\ell_1\rceil$ counts the row flips of the first round, $N\lceil N/(2\ell_1)\rceil+N$ bounds those of the second round and the fix, and the term with $4^{\ell_1}$ bounds all column flips of the Gray walks.

\emph{The asymptotic form.} (1) The function $L-2\log_4L$ is increasing for $L>2/\ln4\approx1.44$, since its derivative is $1-2/(L\ln4)$, and it equals $4-2=2$ at $L=4$. So $\ell_1\ge2$, $\ell_1\ge L_4-2\log_4L_4-1\ge1$, and $4^{\ell_1}\le4^{L_4-2\log_4L_4}=N/L_4^2$. (2) The function $L-2\log_4L-1-L/4$ is $0$ at $L=4$ and increasing for $L\ge4$, since its derivative is $\frac34-2/(L\ln4)\ge\frac34-0.37>0$. So $L_4-2\log_4L_4-1\ge L_4/4$, that is, after multiplying by $\ln4$, $\ln N-\delta(N)\ge\frac14\ln N$; and $1/\ell_1\le1/(L_4-2\log_4L_4-1)=\ln4/(\ln N-\delta(N))$. (3) In~\eqref{eq:SQ} use $\lceil N/\ell_1\rceil\le N/\ell_1+1$ and $\lceil N/(2\ell_1)\rceil\le N/(2\ell_1)+1$. The row terms are at most $3N^2/(2\ell_1)+2N$, and the column term is at most $(3N/(2\ell_1)+3)\,N/L_4^2=3N^2/(2\ell_1L_4^2)+3N/L_4^2$. The total is at most $\frac{3N^2}{2\ell_1}(1+1/L_4^2)+3N/L_4^2+31N+3071$, and $\frac32\ln4=\ln8$; this is~\eqref{eq:SQas}. (4) Since $N\le n/2$, $\ln8\cdot N^2\le\frac{\ln8}4n^2$; this and $1/L_4^2=(\ln4)^2/(\ln N)^2$ give the form with $E_\SQ$. For the bound on $E_\SQ$: $1/(\ln N-\delta)-1/\ln n=(\ln(n/N)+\delta)/((\ln N-\delta)\ln n)$; since $N\ge(n-3)/2$, $n/N\le2n/(n-3)\le1028/511<2.0118$ for $n\ge514$, so $\ln(n/N)<0.7$; with (2) the bracket is at most $\frac{\ln8}4n^2(0.7+\delta)\cdot4/(\ln N\ln n)$, and the second term of $E_\SQ$ is at most $\ln8\,(\ln4)^2(n^2/4)\cdot4/(\ln N)^3$. Finally $\ln N\ge\ln n-0.7\ge\frac78\ln n$, as $\ln n\ge\ln514>5.6$, and $\delta(N)\le2\ln\ln n+\ln4$, as $\log_4N\le\ln N\le\ln n$. So $E_\SQ(n)\ln n/n^2=O(\ln\ln n/\ln n)$.

\emph{The lower bound.} Every element of the solved set has every inner cluster in state $ad$, so the pattern of inner states of $s\cdot w$, for $s$ in the solved set, is a function of the word $w$ alone. The number of patterns at distance at most $k$ is therefore at most the number of words of length at most $k$, which is at most $(2n)^{k+1}$. All $6^{N^2}$ patterns are reachable (Lemma~\ref{lem:SQsix}(iii)), so $6^{N^2}\le(2n)^{D_\SQ(n)+1}$.
\end{proof}

The lower bound~\eqref{eq:SQLB} is that of~\cite{DDELW}. One can improve its denominator slightly by counting only words in normal form, but not its constant: the $2n^k$ alternating words $R_{y_1}C_{x_1}R_{y_2}\cdots$ are distinct normal forms of cost $k$, so such counts still give $\frac14\ln6$. We remark, without proof, that raising the constant would require showing that many distinct normal forms give the same position.
Canonical sequences of moves, which keep one fixed order for adjacent moves that commute and have no two consecutive moves of the same face, are defined and counted for the $3\times3\times3$ cube in~\cite[Section~5]{RKDD}; for the $n\times n\times n$ cube Salkinder~\cite{Salkinder} notes, after his counting bound, that the argument can be tuned by counting only sequences of moves that give distinct configurations.

\begin{remark}[Slow convergence]\label{rem:slow}
The number $0.52$ is not a constant valid at any finite $n$. The effective denominator in~\eqref{eq:SQas} is $\ln N-2\ln\log_4N-\ln4$, far below $\ln n$ at any physical $n$. As a numerical illustration, on which no statement depends: the right-hand side of~\eqref{eq:SQ}, minimized over $\ell_1$ and multiplied by $\ln n/n^2$ with $n=2N+2$, is $0.955$, $0.762$, $0.679$, $0.631$, $0.591$, $0.557$ for $N=10^3$, $10^5$, $10^8$, $10^{12}$, $10^{20}$, $10^{40}$ (best $\ell_1=4,7,11,18,30,63$). At finite $n$ one should use~\eqref{eq:SQ} minimized over $\ell_1$, never the constant.
\end{remark}

In sum: every row is flipped once per strip, a first-round strip of width $\ell_1\approx\log_4N$ gives each cluster one of four letters and a second-round strip of twice that width one of two, and the row flips number about $\frac32N^2/\ell_1\approx\ln8\cdot N^2/\ln N=\frac14\ln8\cdot n^2/\ln n$. In other words, the number of flips per row and per $\log_6N$ columns is $\ln8/\ln6\approx1.1606$, where counting allows no less than $1$ and the sweep of Remark~\ref{rem:SQsweep} pays $2$. The loss is that eight products of letters serve six states: in the state table, $ad\cdot\Tr$ contains $ad$ twice. Section~\ref{sec:E} shows that no choice of letters for single columns avoids this. The way out is to choose the letters of several columns jointly, and Section~\ref{sec:stage2} does it.

\section{Blocks of columns}
\label{sec:stage2}

\subsection{Types and bits}
\label{sec:SQtb}

From here on $\sfb\ge1$ is an integer, the \emph{block size}; it is written in sans-serif to keep it apart from the cell $b$. The columns $1,\dots,N$ are cut into blocks of $\sfb$ consecutive columns, and in each row the $\sfb$ clusters of a block, which have $6^{\sfb}$ joint states, receive their letters together. The plan has three steps. Each of the six states is a pair (type, bit), with three types and two bits. In a first series of $\sfb-1$ rounds, with three joint options each, the columns of a block are brought to a common type, whatever their bits. Then one round with $2^{\sfb+1}$ joint options sets every bit and moves the common type, and a last round with $2$ options finishes. That is $3^{\sfb-1}\cdot2^{\sfb+1}\cdot2=\frac43\,6^{\sfb}$ joint options for $6^{\sfb}$ joint states. We begin with the coordinates.

\begin{lemma}[Type and bit]\label{lem:TB}
Call \emph{type} of a state the number $1$ for $ad$, $bc$; $2$ for $bd$, $ac$; $3$ for $cd$, $ab$; and \emph{bit} of a state the number $\beta=1$ if the $2$-subset contains $d$ and $\beta=0$ otherwise.
\begin{enumerate}[label=(\roman*)]
\item The map state $\mapsto$ (type, $\beta$) is a bijection onto $\{1,2,3\}\times\{0,1\}$ (Table~\ref{tab:TB1}).
\item The letters of $\Tr$ act as in Table~\ref{tab:TB2}: $(a\,b)$ and $(c\,d)$ exchange the types $1$ and $2$ and fix type $3$; $(b\,c)$ and $(a\,d)$ exchange the types $2$ and $3$ and fix type $1$. The letters $(a\,b)$ and $(b\,c)$ never change the bit; $(c\,d)$ flips it exactly when the type is $1$ or $2$; $(a\,d)$ flips it exactly when the type is $2$ or $3$.
\item A state of type $1$ or $2$ is sent to $\beta=1$ by exactly one of $(a\,b)$, $(c\,d)$, namely $(a\,b)$ if $\beta=1$ and $(c\,d)$ if $\beta=0$, and its type is exchanged $1\leftrightarrow2$. A state of type $2$ or $3$ is sent to $\beta=1$ by exactly one of $(b\,c)$, $(a\,d)$, namely $(b\,c)$ if $\beta=1$ and $(a\,d)$ if $\beta=0$, and its type is exchanged $2\leftrightarrow3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A type is a state together with its complement, and exactly one of the two contains $d$. (ii) Complementation commutes with every permutation, so each letter permutes the three complementary pairs. A transposition $(p\,q)$ fixes the pair formed by $\{p,q\}$ and its complement and exchanges the other two pairs, since it sends $\{p,r\}$ to $\{q,r\}$. The fixed pair of $(a\,b)$ and of $(c\,d)$ is $\{ab,cd\}$, type $3$; that of $(b\,c)$ and of $(a\,d)$ is $\{bc,ad\}$, type $1$. The letters $(a\,b)$ and $(b\,c)$ do not move $d$. The letter $(c\,d)$ changes the bit exactly when the state contains exactly one of $c,d$, that is when it is not $cd$ or $ab$; and $(a\,d)$ exactly when the state contains exactly one of $a,d$, that is when it is not $ad$ or $bc$. As a second route, all $24$ entries can be read off the state table (Table~\ref{tab:Y1}). (iii) follows from (ii).
\end{proof}

We write $\mathsf h:=(1\,2)$ and $\mathsf k:=(2\,3)$ for the two permutations of types, and call $(a\,b)$, $(c\,d)$ the \emph{$\mathsf h$-letters} and $(b\,c)$, $(a\,d)$ the \emph{$\mathsf k$-letters}. So the kind of a letter decides what happens to the type, and within a kind the choice of letter decides what happens to the bit. For instance $bc$ has type $1$ and bit $0$; the $\mathsf h$-letter $(c\,d)$ sends it to $bd$, of type $2$ and bit $1$.

\subsection{The equaliser}

Two columns with types $z$ and $z'$ can be given a common type by one joint letter out of three.

\begin{lemma}[Equaliser]\label{lem:EQ}
For every pair of types $(z,z')$ exactly one of the three options $\mathsf h\mathsf h$, $\mathsf h\mathsf k$, $\mathsf k\mathsf h$ (the first symbol applied to $z$, the second to $z'$) gives $z\cdot s_1=z'\cdot s_2$. It is $\mathsf h\mathsf h$ (digit $0$) if $z'=z$, $\mathsf h\mathsf k$ (digit $1$) if $z'\equiv z-1\pmod3$, and $\mathsf k\mathsf h$ (digit $2$) if $z'\equiv z+1\pmod 3$; the nine cases are in Table~\ref{tab:EQ}.
\end{lemma}

\begin{proof}
Since $s_2$ is an involution, $z\cdot s_1=z'\cdot s_2$ is the same as $z'=z\cdot s_1s_2$. For $\mathsf h\mathsf h$, $s_1s_2=e$. The product $\mathsf h\mathsf k$ maps $1\to2\to3$, $2\to1\to1$, $3\to3\to2$, and $\mathsf k\mathsf h$ maps $1\to1\to2$, $2\to3\to3$, $3\to2\to1$. The set $\{e,\mathsf h\mathsf k,\mathsf k\mathsf h\}$ is the group of the three cyclic permutations of $\{1,2,3\}$, which acts regularly: for each $(z,z')$ exactly one of the three maps $z$ to $z'$. Each row of Table~\ref{tab:EQ} is also checked directly from $\mathsf h=(1\,2)$, $\mathsf k=(2\,3)$.
\end{proof}

\begin{lemma}[Letters of one kind keep a common type]\label{lem:IN}
Let a set of clusters in one row have a common type. If every one of them receives a letter of the same kind (all $\mathsf h$-letters, or all $\mathsf k$-letters), they again have a common type. In particular $u$ factors $(a\,b)$ on every column of a block, for any integer $u\ge0$, preserve the property ``the columns $x_1,\dots,x_c$ of the block have a common type'', and change no bit.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:TB}(ii) the type changes by $\mathsf h$ or by $\mathsf k$, a permutation that depends only on the kind of the letter, and $(a\,b)$ leaves the bit unchanged.
\end{proof}

\subsection{The joint round}

The round word of Definition~\ref{def:round} lets the columns of a strip run through \emph{all} patterns of open column flips. For blocks we need a round whose columns run through a prescribed list of joint patterns, one list entry per block, and nothing else. The walk through the entries of the strip is a counter in base $q$, the size of the list: like an odometer, and closed up at the end. No Gray code is needed, because a step of the counter may change several flips at once.

\begin{lemma}[Cyclic odometer]\label{lem:OD}
Let $q\ge2$, $v\ge1$ and $Q:=q^v$. For $0\le t\le Q-1$ and $0\le r\le v-1$ put $\delta_r(t):=\lfloor t/q^r\rfloor\bmod q$, and $\delta_r(Q):=\delta_r(0)=0$. Then:
\begin{enumerate}[label=(\roman*)]
\item $t\mapsto(\delta_0(t),\dots,\delta_{v-1}(t))$ is a bijection from $\{0,\dots,Q-1\}$ onto $\{0,\dots,q-1\}^v$;
\item for $0\le t\le Q-1$, $\delta_r(t+1)\ne\delta_r(t)$ if and only if $q^r$ divides $t+1$, and then $\delta_r(t+1)\equiv\delta_r(t)+1\pmod q$;
\item for each $r$ and each value $a\in\{0,\dots,q-1\}$, the number of $t\in\{0,\dots,Q-1\}$ at which the digit $r$ changes to the new value $a$ is exactly $q^{v-1-r}$. So the digit $r$ changes $q^{v-r}$ times, and the total number of digit changes is $q(q^v-1)/(q-1)\le2(q^v-1)$; for $q\ge4$ it is at most $\frac43q^v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) These are the digits of $t$ in base $q$. (ii) For $t+1\le Q-1$: if $q^r\nmid t+1$ then $\lfloor(t+1)/q^r\rfloor=\lfloor t/q^r\rfloor$; if $q^r\mid t+1$ then $\lfloor(t+1)/q^r\rfloor=\lfloor t/q^r\rfloor+1$. For $t=Q-1$ every digit goes from $q-1$ to $0$, and $q^r\mid Q$. (iii) The $t$ in question are those with $t+1=s\,q^r$, $1\le s\le q^{v-r}$, and the new digit is $s\bmod q$; each residue occurs $q^{v-r-1}$ times. Finally $q/(q-1)\le2$, and $\le\frac43$ for $q\ge4$.
\end{proof}

\begin{definition}[Joint round word]\label{def:jround}
Fix $n\ge4$, so that $N\ge1$, and $\sfb\ge1$. The \emph{blocks} are $\Bl_i:=\{x:(i-1)\sfb+1\le x\le\min(i\sfb,N)\}$ for $1\le i\le N_\sfb:=\lceil N/\sfb\rceil$; all have $\sfb$ columns except possibly the last, which has between $1$ and $\sfb$. A joint round is given by:
\begin{itemize}[leftmargin=2em]
\item a \emph{strip}: $v\ge1$ distinct blocks $\Bl_{i_0},\dots,\Bl_{i_{v-1}}$ with $i_0<\dots<i_{v-1}$, not necessarily consecutive, with union $X\subseteq[1,N]$;
\item a \emph{letter list} $\mathfrak A$ of radix $q\ge2$: for every block size $\sfb'\in\{1,\dots,\sfb\}$ and every digit $a\in\{0,\dots,q-1\}$ a tuple $\mathfrak A(a)\in\Tr^{\sfb'}$, one letter per column of the block, with $\mathfrak A(0)=((a\,b),\dots,(a\,b))$; the same tuple may occur for several digits;
\item \emph{wanted digits} $\phi:[1,N]\to\{0,\dots,q-1\}^v$, one digit per row and per block of the strip.
\end{itemize}
A letter stands for an element of $V$, and so for column flips, by the conjugation table read backwards: $(a\,b)$ for $e$, no flip; $(b\,c)$ for $(a\,c)$, the flip $C_x$; $(a\,d)$ for $(b\,d)$, the flip $C_{\bx}$; $(c\,d)$ for $(a\,c)(b\,d)$, both flips. With $Q=q^v$ and $\delta_r$ as in Lemma~\ref{lem:OD}, for $0\le t\le Q$ let $p_t:X\to V$ be the pattern in which the block $\Bl_{i_r}$ carries the tuple $\mathfrak A(\delta_r(t))$; so $p_Q=p_0$ is trivial. Let $\cR_t:=\{y\in[1,N]:\phi(y)=(\delta_0(t),\dots,\delta_{v-1}(t))\}$, and let $\vartheta_t$ be the product, over $x\in X$ in increasing order and with $C_x$ before $C_{\bx}$, of the flips $C_x$ for which the $(a\,c)$-components of $p_t(x)$ and $p_{t+1}(x)$ differ and of the flips $C_{\bx}$ for which the $(b\,d)$-components differ. The joint round word is
\[
\JRound(\text{strip},\mathfrak A,\phi):=R_{\cR_0}\,\vartheta_0\,R_{\cR_1}\,\vartheta_1\cdots R_{\cR_{Q-1}}\,\vartheta_{Q-1}\,,
\]
with $R_{\cR}$ the product of the flips $R_y$, $y\in\cR$, in increasing $y$. The \emph{cycle cost} $\varkappa(\mathfrak A,\sfb')$ is the number of flips, on a block of size $\sfb'$, summed over the $q$ transitions from $\mathfrak A(a)$ to $\mathfrak A(a+1\bmod q)$: the cost of one full turn of a digit.
\end{definition}

\begin{lemma}[Joint round]\label{lem:JR}
Let $n\ge4$, of either parity, $\sfb\ge1$, and let a strip, a letter list $\mathfrak A$ and wanted digits $\phi$ be as in Definition~\ref{def:jround}.
\begin{enumerate}[label=(\alph*),start=0]
\item[(0)] \emph{Legal at $n$, and length.} Every letter of the word is $R_y$ with $1\le y\le N$, or $C_x$, $C_{\bx}$ with $x\in X$. The rows $0$, $m$, $n-1$ and $\by$ with $y\le N$, and the columns $0$, $m$, $n-1$, never occur. Every $R_y$, $1\le y\le N$, occurs exactly once, and each $C_x$ and each $C_{\bx}$ occurs an even number of times. The length is exactly $N+\sum_{r=0}^{v-1}q^{v-1-r}\,\varkappa(\mathfrak A,|\Bl_{i_r}|)$.
\end{enumerate}
\begin{enumerate}[label=(\alph*)]
\item An inner cluster $(x,y)$ with $x\in X$, $1\le y\le N$, undergoes the letter that the tuple $\mathfrak A(\phi(y)_r)$ gives to column $x$, where $r$ is the index of the block of $x$ in the strip.
\item An inner cluster $(x,y)$ with $x\notin X$ undergoes $(a\,b)$.
\item[(c)--(h)] The clusters that are not inner behave exactly as in Lemma~\ref{lem:R}{\rm(c)--(h)}, with ``joint round words'' in place of ``round words'' in {\rm(h)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(0) As in Lemma~\ref{lem:R}(0), $\bx$ is none of $0,\dots,N$, $m$, $n-1$ for $1\le x\le N$, and is not an $x'\in[1,N]$. By Lemma~\ref{lem:OD}(i) each $y$ lies in exactly one $\cR_t$. The flip $C_x$ occurs once for each $t$ at which the $(a\,c)$-component of the pattern at $x$ changes; this component returns to its start value because $p_Q=p_0$, so the number of changes is even; likewise for $C_{\bx}$. For the length: there are $N$ row flips; every column flip belongs to a change of one digit $r$, on the block $\Bl_{i_r}$, and by Lemma~\ref{lem:OD}(iii) each of the $q$ cyclic transitions of the digit $r$ happens $q^{v-1-r}$ times.

(a) Corollary~\ref{cor:D} applies: $R_{\by}$ is absent, $R_y$ occurs once, in the block $R_{\cR_t}$ with the digits of $t$ equal to $\phi(y)$, and $C_x$, $C_{\bx}$ occur an even number of times. The element $\Gamma$ of the corollary is the product of the column letters of $\vartheta_0,\dots,\vartheta_{t-1}$ on $x$ and $\bx$. Its $(a\,c)$-component is the parity of the number of flips $C_x$ so far, which is the $(a\,c)$-component of $p_t(x)$ because $p_0$ is trivial; the same holds for the $(b\,d)$-component. So $\Gamma=p_t(x)$, and the cluster receives $(a\,b)^{p_t(x)}$, which by the conjugation table is the letter of $\mathfrak A(\delta_r(t))$ at $x$. Note that this uses only the pattern at the moment of $R_y$, not that the patterns $p_t$ are distinct.

(b) No $C_x$ or $C_{\bx}$ occurs, and the cluster sees $R_y$ once. (c)--(h): the proofs of Lemma~\ref{lem:R}(c)--(h) use only the facts stated in (0), which are the same here.
\end{proof}

\subsection{The three letter lists}

The block design uses three kinds of letter lists. They do not depend on the position. For a block with columns $x_1<\dots<x_{\sfb'}$, $1\le\sfb'\le\sfb$:
\begin{itemize}[leftmargin=2em]
\item \emph{Equaliser lists} $\fE_k$, $1\le k\le\sfb-1$, of radix $3$. Digit $0$ ($\mathsf h\mathsf h$): $(a\,b)$ on every column. Digit $1$ ($\mathsf h\mathsf k$): $(b\,c)$ on $x_{k+1}$ if $k+1\le\sfb'$, and $(a\,b)$ on all other columns. Digit $2$ ($\mathsf k\mathsf h$): $(b\,c)$ on $x_1,\dots,x_{\min(k,\sfb')}$, and $(a\,b)$ on all other columns.
\item \emph{The list} $\fX$, of radix $2^{\sfb+1}$. Write a digit as $\mathsf s\,2^{\sfb}+\sum_{i=1}^{\sfb}\mu_i2^{i-1}$ with $\mathsf s,\mu_i\in\{0,1\}$. The column $x_i$, $i\le\sfb'$, receives $(a\,b)$ if $(\mathsf s,\mu_i)=(0,0)$; $(c\,d)$ if $(0,1)$; $(b\,c)$ if $(1,0)$; $(a\,d)$ if $(1,1)$. The bits $\mu_i$ with $i>\sfb'$ are ignored. So $\mathsf s=0$ means an $\mathsf h$-letter on every column and $\mathsf s=1$ a $\mathsf k$-letter on every column, and $\mu_i=1$ selects the letter of that kind that can flip the bit.
\item \emph{The list} $\fY$, of radix $2$. Digit $0$: $(a\,b)$ on every column. Digit $1$: $(b\,c)$ on every column.
\end{itemize}
Digit $0$ is the all-$(a\,b)$ tuple in all three lists, as Definition~\ref{def:jround} requires. For $\sfb=1$ there is no equaliser list, and $\fX$ is the list $(a\,b),(c\,d),(b\,c),(a\,d)$, that is $\Tr$. The sizes are $3$ for each of the $\sfb-1$ equaliser lists, $2^{\sfb+1}$ and $2$, with product $3^{\sfb-1}\cdot2^{\sfb+1}\cdot2=\frac43\,6^{\sfb}$: this is $8$, $48$, $288$, $1728$ for $\sfb=1,2,3,4$.

\begin{lemma}[Cycle costs]\label{lem:KAP}
For a block of size $\sfb'$: $\varkappa(\fE_k,\sfb')=2k+2$ if $\sfb'\ge k+1$ and $2\sfb'$ if $\sfb'\le k$, so $\varkappa(\fE_k,\sfb')\le2k+2$ always; $\varkappa(\fY,\sfb')=2\sfb'$; and $\varkappa(\fX,\sfb')=2^{\sfb+3}(1-2^{-\sfb'})-2\sfb'\le2\sfb'\cdot2^{\sfb+1}$.
\end{lemma}

\begin{proof}
$\fE_k$ with $\sfb'\ge k+1$: from digit $0$ to $1$ one flip $C_{x_{k+1}}$; from $1$ to $2$, $k+1$ flips; from $2$ to $0$, $k$ flips. With $\sfb'\le k$ digit $1$ is the trivial tuple, and the transitions $1\to2$ and $2\to0$ cost $\sfb'$ each. $\fY$: $\sfb'$ flips each way. $\fX$: for one column the patterns of $(\mathsf s,\mu)=(0,0),(0,1),(1,0),(1,1)$ are, as (bit of $C_x$, bit of $C_{\bx}$), $00$, $11$, $10$, $01$; two of them differ in two bits if $\mathsf s$ is equal and $\mu$ differs, and in one bit if $\mathsf s$ differs. Going once around the digits $0,1,\dots,2^{\sfb+1}-1,0$ is the cyclic binary counter on the bits $\mu_1,\dots,\mu_{\sfb},\mathsf s$ (Lemma~\ref{lem:OD} with $q=2$, $v=\sfb+1$). The bit $\mathsf s$ changes at exactly $2$ steps, and there every $\mu_i$ changes too, by Lemma~\ref{lem:OD}(ii), at cost $1$ per column, $2\sfb'$ in all. The bit $\mu_i$ changes at $2^{\sfb+2-i}$ steps, of which $2^{\sfb+2-i}-2$ have $\mathsf s$ unchanged and cost $2$ each. The total is $2\sfb'+\sum_{i=1}^{\sfb'}2(2^{\sfb+2-i}-2)=2^{\sfb+3}(1-2^{-\sfb'})-2\sfb'$. For the crude bound: any digit change costs at most $2$ flips per column, and there are $2^{\sfb+1}$ steps.
\end{proof}

\subsection{The block schedule}

The schedule follows the pattern of Definition~\ref{def:schedule}. The round with the list $\fX$ plays the part of the first round there and the round with $\fY$ that of the second; the equaliser rounds come before both. As before, between and after its own letters a block receives the known factor $(a\,b)$ on every column, once for every other strip, and the only thing to arrange is a parity.

\begin{definition}[Block schedule]\label{def:bschedule}
Let $n\ge4$ and let $\sfb\ge1$, $v_E\ge1$, $v_X\ge1$ be integers. The input is a reachable position in which every cell that is not in an inner cluster shows its start colouring.
\begin{enumerate}[label=(B\arabic*)]
\item \emph{Blocks.} $N_\sfb=\lceil N/\sfb\rceil$ blocks $\Bl_i$ as in Definition~\ref{def:jround}.
\item \emph{Equaliser strips.} $J_E:=\lceil N_\sfb/v_E\rceil$; the equaliser strip $j$ consists of the blocks $\Bl_i$ with $(j-1)v_E+1\le i\le\min(jv_E,N_\sfb)$, $1\le j\le J_E$.
\item \emph{$\fX$-strips.} $J_X:=\lceil N_\sfb/v_X\rceil$; the $\fX$-strip $j$ consists of the blocks with $(j-1)v_X+1\le i\le\min(jv_X,N_\sfb)$, $1\le j\le J_X$. Write $j(\Bl)$ for the index of the $\fX$-strip containing the block $\Bl$.
\item \emph{$\fY$-strips.} The $\fX$-strips of equal parity of $j$ are merged, $\sfb+1$ at a time, from the smallest $j$. Class A (even $j$): $\#A:=\lceil\lfloor J_X/2\rfloor/(\sfb+1)\rceil$ strips, $A_i$ being the union of the $\fX$-strips $2\varrho$ with $(i-1)(\sfb+1)<\varrho\le\min(i(\sfb+1),\lfloor J_X/2\rfloor)$. Class B (odd $j$): $\#B:=\lceil\lceil J_X/2\rceil/(\sfb+1)\rceil$ strips, $B_i$ being the union of the $\fX$-strips $2\varrho-1$ with $(i-1)(\sfb+1)<\varrho\le\min(i(\sfb+1),\lceil J_X/2\rceil)$. Put $J_Y:=\#A+\#B$ and $\varepsilon:=J_X\bmod2$. The strip $A_i$ is placed at position $k=2i-\varepsilon$, $1\le i\le\#A$; the $B$-strips fill the remaining positions of $\{1,\dots,J_Y\}$ in increasing order of $i$. Write $k(\Bl)$ for the position of the $\fY$-strip containing $\Bl$.
\item \emph{Extra row blocks.} $\mathsf p:=((\sfb-1)J_E)\bmod2$ and $f:=(J_X+J_Y)\bmod2$.
\item \emph{Counters.} For a block $\Bl$ with $j=j(\Bl)$ and $k=k(\Bl)$: $u_1:=(J_X-j)+(k-1)$ and $u_2:=(J_Y-k)+f$. The block is of \emph{class I} if $u_2$ is even and of \emph{class II} if $u_2$ is odd.
\item \emph{The word (the bulk).} States are read from the top colours of the current position, at the start of the word of a strip.
\begin{enumerate}[label=\arabic*.]
\item \emph{Equaliser.} For $k=1,\dots,\sfb-1$ in this order, and for $j=1,\dots,J_E$ in this order: for every row $y\in[1,N]$ and every block of the equaliser strip $j$, of size $\sfb'$: if $\sfb'\ge k+1$, let $z$ be the type of $(x_1,y)$ and $z'$ the type of $(x_{k+1},y)$, and take the digit of Lemma~\ref{lem:EQ} for $(z,z')$; if $\sfb'\le k$ take the digit $0$. Play the joint round word of this strip with the list $\fE_k$ and these digits.
\item If $\mathsf p=1$, play $R_1R_2\cdots R_N$.
\item \emph{Round $\fX$.} For $j=1,\dots,J_X$: for every row $y$ and every block of the $\fX$-strip $j$, let $z$ be the type of $(x_1,y)$ and $\beta_i$ the bit of $(x_i,y)$, $1\le i\le\sfb'$. Put $\mathsf s:=0$ if the block is of class I and $z\in\{1,2\}$, or of class II and $z=1$; and $\mathsf s:=1$ otherwise. Put $\mu_i:=1-\beta_i$ for $i\le\sfb'$ and $\mu_i:=0$ for $i>\sfb'$. Play the joint round word of this strip with the list $\fX$ and these digits.
\item \emph{Round $\fY$.} For $k=1,\dots,J_Y$: for every row $y$ and every block of the $\fY$-strip at position $k$ (its blocks in increasing order), let $T$ be the state of $(x_1,y)$. If $u_2$ is even, take the digit $0$ if $T=bd$ and the digit $1$ if $T=ad$. If $u_2$ is odd, take the digit $0$ if $T=ad$ and the digit $1$ if $T=cd$. For any other $T$ take the digit $0$ (Lemma~\ref{lem:Bcorrect} shows that this never happens). Play the joint round word of this strip with the list $\fY$ and these digits.
\item If $f=1$, play $R_1R_2\cdots R_N$.
\end{enumerate}
\end{enumerate}
\end{definition}

Every choice is fixed: consecutive blocks and strips; merging from the smallest $j$; the positions of (B4); the cyclic odometer, in which the digit $r$ belongs to the $r$-th block of the strip in increasing column order; the rows inside a block of row flips in increasing order; the type read at the first column $x_1$ of a block; the letters given by Lemma~\ref{lem:EQ} and by the rules of steps 3 and 4. The widths $v_E$ and $v_X$ are unrelated. If $N<\sfb$ there is one block, of size $N$. For $\sfb=1$ there is no equaliser, $\mathsf p=0$, and (B3)--(B6) are (S1)--(S5) of Definition~\ref{def:schedule} with $\ell_1=v_X$, $J_1=J_X$ and $J_2=J_Y$; what differs from the first stage is the second letter, $(b\,c)$ here against $(a\,d)$ there, the walk, and, in class~II, the first letter in the three rows $bd$, $ac$ and $ab$ of its table. The threshold of the asymptotic form differs as well: $n\ge2097154$ in Theorem~\ref{thm:SQBas} with $\sfb=1$, against $n\ge514$ for~\eqref{eq:SQas} in Theorem~\ref{thm:SQ}.

\begin{lemma}[Strip counts for blocks]\label{lem:Jp}
For all $J_X\ge1$ and $\sfb\ge1$: (i) $\#B\ge\#A$ and $J_Y\ge2\cdot\#A$, so the positions $2i-\varepsilon$, $1\le i\le\#A$, are distinct and lie in $\{1,\dots,J_Y\}$, and exactly $\#B$ positions remain; (ii) the $A_i$ and $B_i$ partition the set of $\fX$-strips, hence the blocks, hence $[1,N]$, and every $\fY$-strip is a union of at most $\sfb+1$ $\fX$-strips, so of at most $(\sfb+1)v_X$ whole blocks; (iii) $J_Y\le J_Y^\circ:=\lceil J_X/(\sfb+1)\rceil+1$.
\end{lemma}

\begin{proof}
(i) $\lfloor J_X/2\rfloor\le\lceil J_X/2\rceil$ and $u\mapsto\lceil u/(\sfb+1)\rceil$ is monotone, so $\#A\le\#B$ and $J_Y\ge2\cdot\#A$; and $1\le2i-\varepsilon\le2\cdot\#A\le J_Y$. (ii) Every even $j\le J_X$ is $2\varrho$ with $1\le\varrho\le\lfloor J_X/2\rfloor$ and every odd one is $2\varrho-1$ with $1\le\varrho\le\lceil J_X/2\rceil$; each $\varrho$ lies in exactly one group. (iii) $\lceil u\rceil+\lceil u'\rceil\le\lceil u+u'\rceil+1$ for reals $u,u'$, with $u+u'=J_X/(\sfb+1)$.
\end{proof}

\begin{lemma}[Parity rule for blocks]\label{lem:Up}
Let $n\ge4$ and $\sfb,v_E,v_X\ge1$. For every block $\Bl$: (i) $u_1+u_2\equiv j(\Bl)+1\pmod2$; (ii) if $j(\Bl)$ is even then $u_2$ is even; (iii) if $u_2$ is odd then $u_1$ is odd, so the case ``$u_1$ even, $u_2$ odd'' never occurs; (iv) all blocks of one $\fY$-strip have the same $u_2$.
\end{lemma}

\begin{proof}
(i) $u_1+u_2=(J_X+J_Y+f)-j-1$, and $J_X+J_Y+f$ is even by (B5). (ii) If $j$ is even, $\Bl$ lies in an $A$-strip, at a position $k\equiv-\varepsilon\equiv J_X\pmod2$; so $u_2=J_Y-k+f\equiv J_Y+J_X+f\equiv0$. (iii) If $u_2$ is odd then $j$ is odd by (ii), so $u_1+u_2$ is even by (i), and $u_1$ is odd. (iv) $u_2$ depends on $k$ only.
\end{proof}

The extra row block of step 2 comes before every $\fX$-word, so it enters neither $u_1$ nor $u_2$, and the equaliser strips play no role in the parity rule.

\subsection{Correctness of the block schedule}

We first follow one block in one row through the rounds $\fX$ and $\fY$, assuming that its columns have a common type; then we show that the equaliser provides the common type; then we assemble.

\begin{lemma}[Round $\fX$]\label{lem:X}
Let $\sfb\ge1$, and consider one block of any size $\sfb'\ge1$ in one row, whose columns have a common type $z$ and arbitrary bits. Apply the tuple of $\fX$ chosen in step 3 of {\rm(B7)}. Then every column of the block is in the same state afterwards: $bd$ if the block is of class I and $z\in\{1,3\}$, $ad$ if it is of class I and $z=2$; $bd$ if it is of class II and $z\in\{1,3\}$, $cd$ if it is of class II and $z=2$. The letter and the result for each of the six states and both classes are in Table~\ref{tab:X}.
\end{lemma}

\begin{proof}
In class I, $\mathsf s=0$ for $z\in\{1,2\}$ and $\mathsf s=1$ for $z=3$; in class II, $\mathsf s=0$ for $z=1$ and $\mathsf s=1$ for $z\in\{2,3\}$. In every case the kind of the letter moves the type $z$ ($\mathsf h$ moves $1$ and $2$; $\mathsf k$ moves $2$ and $3$). So by Lemma~\ref{lem:TB}(iii) the letter with $\mu_i=1-\beta_i$ sends the column $i$ to the bit $1$ and to the type $z\cdot\mathsf h$ or $z\cdot\mathsf k$: class I gives $1\to2$, $2\to1$, $3\to2$, and class II gives $1\to2$, $2\to3$, $3\to2$. The states with bit $1$ of the types $1,2,3$ are $ad,bd,cd$. As a second route, the twelve entries of Table~\ref{tab:X} are read off the state table: $ad\cdot(a\,b)=bd$, $bc\cdot(c\,d)=bd$, $bd\cdot(a\,b)=ad$, $ac\cdot(c\,d)=ad$, $cd\cdot(b\,c)=bd$, $ab\cdot(a\,d)=bd$, $bd\cdot(b\,c)=cd$, $ac\cdot(a\,d)=cd$; the other four repeat.
\end{proof}

\begin{lemma}[Round $\fY$]\label{lem:Yb}
Let $\sfb\ge1$ and let $u_1,u_2\ge0$ be integers that are not (even, odd). Let every column of a block, in one row, be in the state that Lemma~\ref{lem:X} gives for the class of $u_2$. Apply $(a\,b)^{u_1}$ on every column; then the tuple of $\fY$ chosen in step 4 of {\rm(B7)}; then $(a\,b)^{u_2}$ on every column. Then the digit rule of step 4 finds one of its two listed states, the same on every column, and the final state is $ad$ on every column. The six cases are in Table~\ref{tab:Yb}.
\end{lemma}

\begin{proof}
From the state table: $bd\cdot(a\,b)=ad$, $ad\cdot(a\,b)=bd$, $cd\cdot(a\,b)=cd$, $ad\cdot(b\,c)=ad$, $cd\cdot(b\,c)=bd$. Class I ($u_2$ even): after $(a\,b)^{u_1}$ the state is $bd$ or $ad$; the digit $0$, letter $(a\,b)$, sends $bd$ to $ad$, and the digit $1$, letter $(b\,c)$, keeps $ad$; then $(a\,b)^{u_2}$ with $u_2$ even changes nothing. Class II ($u_2$ odd, hence $u_1$ odd): the state $bd$ becomes $ad$ under $(a\,b)^{u_1}$ and $cd$ stays $cd$; the digit $0$ sends $ad$ to $bd$ by $(a\,b)$, and the digit $1$ sends $cd$ to $bd$ by $(b\,c)$; then $(a\,b)^{u_2}$ with $u_2$ odd sends $bd$ to $ad$. In terms of Lemma~\ref{lem:TB}: $(a\,b)$ is $\mathsf h$ without a change of bit and $(b\,c)$ is $\mathsf k$ without a change of bit. All columns agree, so reading the digit at $x_1$ is enough.
\end{proof}

The excluded case is really excluded: if $u_1$ is even and $u_2$ is odd, a block that contains a column in the state $bc$ or $ab$ (the states of bit $0$ of the types $1$ and $3$) at its $\fX$-word cannot be solved by any tuple of $\fX$ followed by any tuple of $\fY$. For the state $bc$, for instance: reading backwards from $ad$, before $(a\,b)^{u_2}$ the column must be in $bd$, before the $\fY$-letter in $bd\cdot(a\,b)=ad$ or $bd\cdot(b\,c)=cd$, and the same before $(a\,b)^{u_1}$; but $bc\cdot(a\,b)=ac$, $bc\cdot(b\,c)=bc$, $bc\cdot(c\,d)=bd$ and $bc\cdot(a\,d)=bc$, none of which is $ad$ or $cd$; and likewise $ab\cdot\Tr=\{ab,ac,bd\}$. So the parity rule of Lemma~\ref{lem:Up}(iii) is necessary for this design. This remark is not used below.

\begin{lemma}[The equaliser works]\label{lem:EQIND}
Let $n\ge4$ and $\sfb,v_E,v_X\ge1$. For $1\le c\le\sfb$ let $\mathrm{Inv}(c)$ be the statement: for every row $y\in[1,N]$ and every block, of size $\sfb'$, the clusters $(x_i,y)$ with $1\le i\le\min(c,\sfb')$ have a common type. Then for every $k\in\{0,1,\dots,\sfb-1\}$, $\mathrm{Inv}(k+1)$ holds at the end of the equaliser round with the list $\fE_k$ (for $k=0$: at the start of the bulk), and at every later moment of the bulk up to the start of the block's own $\fX$-word. In particular, at the start of its $\fX$-word every block has a common type in every row.
\end{lemma}

\begin{proof}
$\mathrm{Inv}(1)$ says nothing and holds always. For the step from $k-1$ to $k$, $1\le k\le\sfb-1$, assume $\mathrm{Inv}(k)$ at the start of the round with the list $\fE_k$. Fix a block $\Bl$, of size $\sfb'$, in the equaliser strip $j_0$, and a row $y$.

(1) The words of the equaliser strips $j<j_0$ of this round contain no column of $\Bl$, because strips are unions of whole blocks. By Lemma~\ref{lem:JR}(b) every column of $\Bl$ receives $(a\,b)$ from each of them, and by Lemma~\ref{lem:IN} $\mathrm{Inv}(k)$ is kept for $\Bl$, whatever the number $j_0-1$ of these words.

(2) In the word of the strip $j_0$, by Lemma~\ref{lem:JR}(a) the column $x_i$ receives the letter that the tuple of $\fE_k$ for the chosen digit gives it. If $\sfb'\le k$ the digit is $0$: every column receives $(a\,b)$, and the $\min(k+1,\sfb')=\sfb'=\min(k,\sfb')$ columns keep a common type. If $\sfb'\ge k+1$: the columns $x_1,\dots,x_k$ have a common type $z$ by $\mathrm{Inv}(k)$, and $x_{k+1}$ has a type $z'$. The digit of Lemma~\ref{lem:EQ} gives $x_1,\dots,x_k$ the first symbol $s_1$, as $(a\,b)$ or $(b\,c)$, which act on types as $\mathsf h$ and $\mathsf k$, and gives $x_{k+1}$ the second symbol $s_2$, and $z\cdot s_1=z'\cdot s_2$. So $x_1,\dots,x_{k+1}$ have a common type. The columns after $x_{k+1}$ receive $(a\,b)$, and nothing is claimed about them. The digits are read at the start of the word, and the word acts on $(x_i,y)$ by a letter that depends only on $\phi(y)$, so no read depends on a state that the same word is changing.

(3) Afterwards, up to the block's own $\fX$-word, $\Bl$ receives: $(a\,b)$ on every column from every word of another strip (later equaliser strips of this round, the other strips of later equaliser rounds, and the $\fX$-words of other $\fX$-strips; Lemma~\ref{lem:JR}(b)); $(a\,b)$ on every column from the extra row block of step 2; and, in its own later equaliser words, with lists $\fE_{k'}$, $k'>k$, the same letter on all of $x_1,\dots,x_{k+1}$, since these columns lie among $x_1,\dots,x_{k'}$, which receive the first symbol, or all receive $(a\,b)$ for the digits $0$ and $1$. By Lemma~\ref{lem:IN}, $\mathrm{Inv}(k+1)$ is kept.

For a block of size $\sfb'<\sfb$ the same argument gives a common type on all its $\sfb'$ columns after the round with $\fE_{\sfb'-1}$. Nothing in (1)--(3) depends on how many factors $(a\,b)$ arrive.
\end{proof}

\begin{lemma}[Correctness of the block schedule]\label{lem:Bcorrect}
Let $n\ge4$, let $\sfb,v_E,v_X\ge1$ be integers and let $p$ be a reachable position. Run the cleanup of Lemma~\ref{lem:SQcleanup}, and then the bulk of {\rm(B7)}. The bulk is legal at $n$; after it every inner cluster is in the state $ad$, and every cell outside the inner clusters shows the colouring it had after the cleanup. The final position is the start position, which is in the solved set.
\end{lemma}

\begin{proof}
\emph{Legality.} Lemma~\ref{lem:JR}(0) for each joint round word; steps 2 and 5 use $R_y$ with $1\le y\le N$.

\emph{Cells outside the inner clusters.} The bulk consists of $(\sfb-1)J_E+J_X+J_Y$ joint round words and $\mathsf p+f$ blocks $R_1\cdots R_N$, and the total number is even by (B5). By Lemma~\ref{lem:JR}, parts (e), (f), (g), every word and every such block acts as the identity on the clusters $(x,0)$ and $(x,m)$, on the corner, the centre, $(m,0)$ and $(0,m)$; by part (h) the whole bulk is the identity on the clusters $(0,y)$ and $(m,y)$.

\emph{Inner clusters.} Fix an inner cluster $(x,y)$, in the block $\Bl$, with $j=j(\Bl)$ and $k=k(\Bl)$. By Lemma~\ref{lem:EQIND}, $\Bl$ has a common type in the row $y$ at the start of the $\fX$-word $j$. By Lemma~\ref{lem:Up}(iii), $(u_1,u_2)$ is not (even, odd). The $\fX$-word $j$ gives the block the tuple chosen in step 3 (Lemma~\ref{lem:JR}(a)), and Lemma~\ref{lem:X} describes the result. Then $\Bl$ receives $(a\,b)$ on every column from the $J_X-j$ later $\fX$-words and from the $k-1$ earlier $\fY$-words (Lemma~\ref{lem:JR}(b); $\Bl$ lies in exactly one $\fX$-strip and one $\fY$-strip, Lemma~\ref{lem:Jp}(ii)): in total $(a\,b)^{u_1}$. The $\fY$-word $k$ gives the tuple chosen in step 4. Then come $(a\,b)$ from the $J_Y-k$ later $\fY$-words and from the block of step 5 if $f=1$: in total $(a\,b)^{u_2}$. By Lemma~\ref{lem:Yb} the final state is $ad$. A word acts on a state by $T\mapsto T\cdot\sigma$ (Lemma~\ref{lem:SQsix}(ii)).

\emph{The final position.} As in Lemma~\ref{lem:SQcorrect}: every inner cluster has $T=\{a,d\}$, so all its four tops are red, inner cubies have no side stickers, and every other cell shows its start colouring.
\end{proof}

\subsection{One finite inequality for all block sizes}

\begin{theorem}[Rubik's Square with blocks, finite form]\label{thm:SQB}
For all $n\ge4$ and all integers $\sfb\ge1$, $v_E\ge1$, $v_X\ge1$, with $N=\lfloor n/2\rfloor-1$, $N_\sfb=\lceil N/\sfb\rceil$, $J_E=\lceil N_\sfb/v_E\rceil$, $J_X=\lceil N_\sfb/v_X\rceil$ and $J_Y^\circ=\lceil J_X/(\sfb+1)\rceil+1$,
\begin{equation}
D_\SQ(n)\ \le\ N\bigl[(\sfb-1)J_E+J_X+J_Y^\circ\bigr]+\frac{(\sfb-1)(\sfb+2)}2\,J_E\,3^{v_E}+\sfb\,(3J_X+2J_Y^\circ)\,2^{(\sfb+1)v_X}+30N+3071\,.
\label{eq:SQB}
\end{equation}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:Bcorrect}, $d(p)$ is at most the length of the cleanup, at most $28N+3071$, plus the length of the bulk. By Lemma~\ref{lem:JR}(0) the bulk has exactly $N\,[(\sfb-1)J_E+J_X+J_Y+\mathsf p+f]$ row flips, the same for every position, plus the column flips of its words. \emph{Rows.} $\mathsf p\le1$, $f\le1$ and $J_Y\le J_Y^\circ$ (Lemma~\ref{lem:Jp}(iii)), which gives $N[(\sfb-1)J_E+J_X+J_Y^\circ]+2N$. \emph{Columns.} A word on a strip of $v$ blocks with a list of radix $q$ has $\sum_rq^{v-1-r}\varkappa\le\varkappa_{\max}(q^v-1)/(q-1)$ column flips. For $\fE_k$: at most $(2k+2)(3^v-1)/2=(k+1)(3^v-1)$ with $v\le v_E$ (Lemma~\ref{lem:KAP}); summing over $k=1,\dots,\sfb-1$ gives at most $\frac12(\sfb-1)(\sfb+2)\,3^{v_E}$ per equaliser strip. For $\fX$, with $q=2^{\sfb+1}\ge4$ and $v\le v_X$: at most $2\sfb\,2^{\sfb+1}(q^v-1)/(q-1)\le\frac83\sfb\,q^v\le3\sfb\,2^{(\sfb+1)v_X}$. For $\fY$: at most $2\sfb\,(2^v-1)\le2\sfb\,2^{(\sfb+1)v_X}$, since a $\fY$-strip has $v\le(\sfb+1)v_X$ blocks (Lemma~\ref{lem:Jp}(ii)). Adding up gives~\eqref{eq:SQB}.
\end{proof}

The terms of~\eqref{eq:SQB} can be read as follows. $N(\sfb-1)J_E$ counts the row flips of the $\sfb-1$ equaliser rounds, and $NJ_X$, $NJ_Y^\circ$ those of the rounds $\fX$ and $\fY$. Of the $30N$, $2N$ are the two extra row blocks and $28N$, with the $3071$, the cleanup. The term with $3^{v_E}$ bounds all column flips of the equaliser, and the term with $2^{(\sfb+1)v_X}$ those of the rounds $\fX$ and $\fY$. For $\sfb=1$ the terms with $\sfb-1$ vanish and $v_E$ is irrelevant; the main terms are then $N\lceil N/v_X\rceil+N\lceil N/(2v_X)\rceil$ up to the rounding in $J_Y^\circ$, as in~\eqref{eq:SQ}, but the lower-order terms are weaker ($31N$ against $29N$, and a larger column factor), which is why Theorem~\ref{thm:SQ} is kept.

\subsection{A fixed block size}

Write $\Lambda:=\ln N$, and for $\sfb\ge1$
\[
\Delta_\sfb:=\Lambda-2\ln\Lambda-(\sfb+1)\ln2\,,\qquad K_\sfb:=\frac{\ln6}4+\frac{\ln(4/3)}{4\sfb}\,.
\]
The constants are $K_1=0.519860$, $K_2=0.483900$, $K_3=0.471913$, $K_4=0.465920$, $K_8=0.456930$, against $\frac14\ln6=0.447940$.

\begin{lemma}[Threshold for blocks]\label{lem:TH}
For $\sfb\ge1$ and $N\ge16^{\sfb+4}$: $\Delta_\sfb\ge\Lambda/2>0$.
\end{lemma}

\begin{proof}
The function $\Lambda/2-2\ln\Lambda$ is increasing for $\Lambda\ge4$. At $\Lambda_0=4(\sfb+4)\ln2\ge13.8$ the claim $\Lambda_0/2-2\ln\Lambda_0\ge(\sfb+1)\ln2$ is equivalent to $(\sfb+7)\ln2\ge2\ln(4\ln2\,(\sfb+4))$, that is to $2^{\sfb+7}\ge(4\ln2)^2(\sfb+4)^2$. Now $(4\ln2)^2<7.69$; for $\sfb=1$ this reads $256\ge192.3$; and from $\sfb$ to $\sfb+1$ the left side doubles while the right side grows by the factor $((\sfb+5)/(\sfb+4))^2\le1.44$.
\end{proof}

\begin{theorem}[Rubik's Square with blocks, fixed block size]\label{thm:SQBas}
Let $\sfb\ge1$ and $n\ge2\cdot16^{\sfb+4}+2$, which for both parities of $n$ is the same as $N\ge16^{\sfb+4}$. Put $v_E:=\lfloor(\Lambda-2\ln\Lambda)/\ln3\rfloor$ and $v_X:=\lfloor(\Lambda-2\ln\Lambda)/((\sfb+1)\ln2)\rfloor$. Then $v_E,v_X\ge1$ and
\begin{equation}
D_\SQ(n)\ \le\ \frac{4K_\sfb\,N^2}{\Delta_\sfb}+\frac{3.4\,(\sfb+1)\,N^2}{\Delta_\sfb\,\Lambda^2}+\frac{(\sfb^2+13\sfb)\,N}{\Lambda^2}+(2\sfb+33)\,N+3071\,.
\label{eq:SQBas}
\end{equation}
Hence $D_\SQ(n)\le K_\sfb\,n^2/\ln n+E_\sfb(n)$ with
\[
E_\sfb(n):=\frac{2K_\sfb\,n^2\,(0.7+2\ln\Lambda+(\sfb+1)\ln2)}{\Lambda\,\ln n}+\frac{6.8\,(\sfb+1)\,N^2}{\Lambda^3}+\frac{(\sfb^2+13\sfb)\,N}{\Lambda^2}+(2\sfb+33)\,N+3071\,,
\]
which for fixed $\sfb$ is $O(n^2\ln\ln n/\ln^2n)$, and therefore
\[
\limsup_{n\to\infty}\frac{D_\SQ(n)\ln n}{n^2}\ \le\ K_\sfb=\frac{\ln6}4+\frac{\ln(4/3)}{4\sfb}\,.
\]
\end{theorem}

\begin{proof}
Put $\Delta:=\Lambda-2\ln\Lambda=\Delta_\sfb+(\sfb+1)\ln2$. By Lemma~\ref{lem:TH}, $\Delta_\sfb>0$, so $\Delta>(\sfb+1)\ln2>\ln3$ and $v_X,v_E\ge1$. Also $3^{v_E}\le e^{\Delta}=N/\Lambda^2$ and $2^{(\sfb+1)v_X}\le N/\Lambda^2$. Further $v_X\ge\Delta/((\sfb+1)\ln2)-1=\Delta_\sfb/((\sfb+1)\ln2)$ and $v_E\ge(\Delta-\ln3)/\ln3\ge\Delta_\sfb/\ln3$; so $1/v_X\le(\sfb+1)\ln2/\Delta_\sfb$ and $1/v_E\le\ln3/\Delta_\sfb$, and both are at most $1$.

\emph{Rows.} $N_\sfb\le N/\sfb+1$, $J_E\le N/(\sfb v_E)+2$, $J_X\le N/(\sfb v_X)+2$ and $J_Y^\circ\le J_X/(\sfb+1)+2$. So
\begin{align*}
(\sfb-1)J_E+J_X+J_Y^\circ&\le\frac N\sfb\Bigl[\frac{\sfb-1}{v_E}+\frac{\sfb+2}{(\sfb+1)v_X}\Bigr]+2(\sfb-1)+\frac{2(\sfb+2)}{\sfb+1}+2\\
&\le\frac{N}{\sfb\,\Delta_\sfb}\bigl[(\sfb-1)\ln3+(\sfb+2)\ln2\bigr]+2\sfb+3\,,
\end{align*}
and $(\sfb-1)\ln3+(\sfb+2)\ln2=\sfb\ln6+\ln\frac43=4\sfb K_\sfb$. The row flips are at most $4K_\sfb N^2/\Delta_\sfb+(2\sfb+3)N$.

\emph{Columns.} $\frac12(\sfb-1)(\sfb+2)J_E3^{v_E}\le\frac12(\sfb-1)(\sfb+2)\bigl(\frac{N\ln3}{\sfb\Delta_\sfb}+2\bigr)\frac N{\Lambda^2}\le\frac{\sfb+1}2\ln3\,\frac{N^2}{\Delta_\sfb\Lambda^2}+(\sfb-1)(\sfb+2)\frac N{\Lambda^2}$, since $(\sfb-1)(\sfb+2)\le\sfb(\sfb+1)$. And $\sfb(3J_X+2J_Y^\circ)\le\sfb(4J_X+4)\le4(\sfb+1)\ln2\,N/\Delta_\sfb+12\sfb$, to be multiplied by $2^{(\sfb+1)v_X}\le N/\Lambda^2$. The sum of the two column terms is at most $(\sfb+1)(\frac12\ln3+4\ln2)N^2/(\Delta_\sfb\Lambda^2)+(\sfb^2+13\sfb)N/\Lambda^2$, and $\frac12\ln3+4\ln2<3.33$. With the $30N+3071$ of~\eqref{eq:SQB} this is~\eqref{eq:SQBas}.

\emph{The form with $n$.} $N\le n/2$, so $4K_\sfb N^2/\Delta_\sfb\le K_\sfb n^2/\Delta_\sfb$, and
\[
\frac1{\Delta_\sfb}-\frac1{\ln n}=\frac{\ln(n/N)+2\ln\Lambda+(\sfb+1)\ln2}{\Delta_\sfb\,\ln n}\,,
\]
with $n\le2N+3$, hence $\ln(n/N)<0.7$ since $N\ge16^5$, and $\Delta_\sfb\ge\Lambda/2$ by Lemma~\ref{lem:TH}. This gives the first term of $E_\sfb$; the second uses $\Delta_\sfb\ge\Lambda/2$ again. For fixed $\sfb$, $\Lambda\ge\ln n-0.7$, so $E_\sfb(n)\ln n/n^2=O(\ln\ln n/\ln n)\to0$.
\end{proof}

\subsection{The limit}
\label{sec:SQlimit}

Theorem~\ref{thm:SQBas} already gives the limit. Indeed $\limsup_nD_\SQ(n)\ln n/n^2$ is one number, it is at most $K_\sfb$ for each fixed $\sfb$, and so it is at most $\inf_\sfb K_\sfb=\frac14\ln6$; that $K_\sfb$ is reached only beyond a threshold that grows with $\sfb$ does not matter for a limsup. To have a rate we let $\sfb$ grow with $n$ and use the single inequality~\eqref{eq:SQB}, which is uniform in $\sfb$.

\begin{theorem}[The limit for the Rubik's Square]\label{thm:SQL}
Let $n$ be such that $\Lambda=\ln N\ge25$, where $N=\lfloor n/2\rfloor-1$; this holds if $n\ge2e^{25}+3$. Then
\begin{equation}
\frac{D_\SQ(n)\,\ln n}{n^2}\ \le\ \frac{\ln6}4+\frac{2.3}{\sqrt{\ln N}}\,.
\label{eq:SQL}
\end{equation}
Together with the counting bound~\eqref{eq:SQLB}, which is that of~\cite{DDELW},
\[
\frac{N^2}{n^2}\,\ln6\,\frac{\ln n}{\ln(2n)}-\frac{\ln n}{n^2}\ \le\ \frac{D_\SQ(n)\,\ln n}{n^2}\ \le\ \frac{\ln6}4+\frac{2.3}{\sqrt{\ln N}}\qquad(\ln N\ge25)\,,
\]
and therefore
\[
\lim_{n\to\infty}\frac{D_\SQ(n)\,\ln n}{n^2}=\frac{\ln6}4\approx0.447940\,.
\]
\end{theorem}

\begin{proof}
The upper side follows from the bound (R2) of Theorem~\ref{thm:RATEU}, which stands after this theorem, in Section~\ref{sec:SQrate}, and has the same hypothesis; neither the proof of Theorem~\ref{thm:RATEU} nor any statement that this proof uses, down to Theorem~\ref{thm:SQB} and the lemmas before it, uses the present theorem.

If $n\ge2e^{25}+3$ then $N\ge(n-3)/2\ge e^{25}$, so $\Lambda\ge25$. Put $\nu:=\ln n$; since $N\le n/2-1<n$, we have $\nu>\Lambda\ge25$. By (R2), with $\ln\ln n=\ln\nu$,
\[
\frac{D_\SQ(n)\,\ln n}{n^2}\ \le\ \frac{\ln6}4+\frac{\ln6}4\cdot\frac{2\ln\nu+8.81}{\sqrt\nu}\cdot\frac1{\sqrt\nu}\,.
\]
By (M2) in Step~3 of the proof of Theorem~\ref{thm:RATEU}, with $y=\nu$, $x=25$ and $a=8.81$, and taking square roots of positive numbers, $(2\ln\nu+8.81)/\sqrt\nu\le(2\ln25+8.81)/5$, and by the bound on $\ln25$ stated before Theorem~\ref{thm:RATEU} this is at most $(6.437752+8.81)/5\le3.05$. Also $1/\sqrt\nu\le1/\sqrt\Lambda$, and $\frac14\ln6\le0.44794\le0.448$. As $0.448\cdot3.05=1.3664\le2.3$, this gives~\eqref{eq:SQL}.

The lower side is~\eqref{eq:SQLB} multiplied by $\ln n/n^2$; $N\ge(n-3)/2$ gives $N^2/n^2\to\frac14$, and $\ln n/\ln(2n)\to1$, $\ln n/n^2\to0$.
\end{proof}

Both sides speak of the same quantity. The upper side reaches the start position, a member of the solved set, by flips of rows and columns, from every reachable position; the lower side counts the patterns of inner states at distance at most $k$ from the same solved set under the same $2n$ flips, with the same $N$. The upper side is what this paper adds.

How do the error terms depend on the block size? The loss $\ln(4/3)/(4\sfb)$ falls with $\sfb$. The rounding loss of the strip widths grows with it: the list $\fX$ has $2^{\sfb+1}$ letters, and a strip of one block needs $2^{\sfb+1}\le N/\Lambda^2$, which is the term $(\sfb+1)\ln2$ in $\Delta_\sfb$. The number of rounds, $\sfb+1$, enters the linear term $(2\sfb+33)N$ and, through the equaliser, the column terms. All of these are $o(N^2/\Lambda)$ as soon as $\sfb\to\infty$ with $\sfb=o(\Lambda)$; the choice $\sfb=\lfloor\sqrt\Lambda\rfloor$ is one such choice, and it balances the two leading errors up to a constant. The proof of Theorem~\ref{thm:SQL} takes instead the parameters of Theorem~\ref{thm:RATEU}, with $\sfb$ of order $\Lambda$ and each $\fX$-strip a single block; the paragraph after the proof of Theorem~\ref{thm:RATEU} compares the two choices.

\begin{remark}[Slow convergence, again]\label{rem:slow2}
The threshold $\ln N\ge25$ means $N\ge e^{25}\approx7.2\cdot10^{10}$, and the rate $2.3/\sqrt{\ln N}$ is slow. As a numerical illustration, on which no statement depends: the right-hand side of~\eqref{eq:SQB} with $\sfb=\lfloor\sqrt{\ln N}\rfloor$ and $v_E$, $v_X$ as in Theorem~\ref{thm:SQBas}, multiplied by $\ln n/n^2$, is $0.698$, $0.652$, $0.577$, $0.526$, $0.483$, $0.473$ at $\ln N=25$, $30$, $50$, $100$, $200$, $300$. The threshold and the constant $2.3$ are conveniences of the hand estimate and are not sharp. At any finite $n$ one should quote~\eqref{eq:SQB}, or~\eqref{eq:SQ}, minimized over its parameters, never a constant.
\end{remark}

In this illustration $\ln N=25$ is taken exactly, so that the block size $\lfloor\sqrt{\ln N}\rfloor$ is $5$; $N$ is then not an integer, and for the integer nearest to $e^{25}$ the same evaluation with block size $4$ gives about $0.689$.

In sum: the six states of a cluster are a type and a bit; $\sfb-1$ rounds with three joint options bring the columns of a block to a common type; one round with $2^{\sfb+1}$ options and one with $2$ finish; every row is flipped once per strip in each round; and the price is $\frac14\bigl[(\sfb-1)\ln3+(\sfb+2)\ln2\bigr]/\sfb=K_\sfb$ per column. The joint list has $\frac43\,6^{\sfb}$ entries for $6^{\sfb}$ joint states, so the design is not exact at any fixed block size, and we do not know an exact one; only the limit is exact. Section~\ref{sec:E} explains why blocks were needed at all.

\section{The rate of convergence}
\label{sec:SQrate}

The displays of this section that are quoted later carry the letter tags (R1) to (R6). The section measures how fast $D_\SQ(n)\ln n/n^2$ approaches $\frac14\ln6$. For $n\ge4$ define the \emph{relative correction} $e(n)$ by
\[
D_\SQ(n)\ =\ \frac{\ln6}4\,\frac{n^2}{\ln n}\,\bigl(1+e(n)\bigr)\,.
\]
In this notation Theorem~\ref{thm:SQL} says that $e(n)\le(4/\ln6)\cdot2.3/\sqrt{\ln N}\le5.1347/\sqrt{\ln N}$ when $\ln N\ge25$, and the counting bound~\eqref{eq:SQLB} says that $e(n)\ge-(\ln2+o(1))/\ln n$. There are four statements. Theorem~\ref{thm:RATEU} takes other parameters in the finite inequality~\eqref{eq:SQB}, one block per strip and a block size of order $\log_2N$, and obtains $e(n)\le(2\ln\ln n+8.81)/\ln n$. Proposition~\ref{prop:OPT} shows that no choice of the parameters in~\eqref{eq:SQB} gives a coefficient of $\ln\ln N$ below $2$. Proposition~\ref{prop:GAMMA} shows that the same schedule, counted with the exact cycle cost of the list $\fX$, gives the coefficient $(2\ln3+\ln2)/\ln6<1.613148$ in place of $2$; this is a statement about a limsup only. Theorem~\ref{thm:RATEL} counts the words in normal form and obtains $e(n)\ge-0.366513/\ln n-7/n$ for $n\ge100$. The true order of $e(n)$ stays open; we come back to this at the end of the section.

Theorem~\ref{thm:RATEU} uses Theorem~\ref{thm:SQB} with block sizes of order $\log_2N$, far above the block sizes at which the block schedule was run in tests. Theorem~\ref{thm:SQB} is stated and proved for all integers $\sfb,v_E,v_X\ge1$; what its status at large block sizes rests on is said in Appendix~\ref{app:checked}.

\emph{Notation and constants.} As before $N=\lfloor n/2\rfloor-1$ and $\Lambda=\ln N$. We write $\Lambda_2:=\ln\Lambda=\ln\ln N$ and, as in the proof of Theorem~\ref{thm:SQBas}, $\Delta:=\Lambda-2\Lambda_2$, so that $e^{\Delta}=N/\Lambda^2$. When the argument matters we write $\Delta(\Lambda)$. The hand estimates use
\begin{gather*}
0.693147\le\ln2\le0.693148\,,\qquad1.098612\le\ln3\le1.098613\,,\\
1.791759\le\ln6\le1.791760\,,\qquad3.218875\le\ln25\le3.218876\,.
\end{gather*}
Besides these, single values of $\ln$ and $\exp$ at decimal arguments are used where they are quoted; each is rounded in the direction that the inequality needs. Where six digits are not enough (in the proofs of Proposition~\ref{prop:GAMMA} and of Theorem~\ref{thm:RATEL}), bounds for $\ln2$, $\ln3$ and $\ln6$ with seven or eight digits are stated at the place of use.

\begin{theorem}[Rate of convergence for the Rubik's Square, upper side]\label{thm:RATEU}
Let $n$ be such that $\Lambda=\ln N\ge25$, where $N=\lfloor n/2\rfloor-1$. Let $\mathsf B$ be the largest integer with $2^{\mathsf B}\Lambda^2\le N$, and put
\[
\sfb:=\mathsf B-1\,,\qquad v_E:=\Bigl\lfloor\frac{\Lambda-2\ln\Lambda}{\ln3}\Bigr\rfloor\,,\qquad v_X:=1\,.
\]
Then $\sfb\ge1$ and $v_E\ge1$, and the inequality~\eqref{eq:SQB} of Theorem~\ref{thm:SQB} with these parameters gives
\begin{equation*}
D_\SQ(n)\ \le\ \frac{N^2\ln6}{\ln N}\Bigl[1+\frac{2\ln\ln N+7.32}{\ln N}\Bigr]\,.\tag{R1}
\end{equation*}
Consequently
\begin{equation*}
\frac{D_\SQ(n)\,\ln n}{n^2}\ \le\ \frac{\ln6}4\Bigl[1+\frac{2\ln\ln n+8.81}{\ln n}\Bigr]\,,\qquad\text{that is,}\qquad e(n)\ \le\ \frac{2\ln\ln n+8.81}{\ln n}\,.\tag{R2}
\end{equation*}
The hypothesis $\ln N\ge25$ is that of Theorem~\ref{thm:SQL}. It holds if $n\ge2e^{25}+3$, and in particular for every $n\ge144\,020\,000\,003$.
\end{theorem}

\begin{proof}
Let $\Phi(N;\sfb,v_E,v_X)$ denote the right-hand side of~\eqref{eq:SQB}. Steps 1 to 5 bound $\Phi$ at the parameters of the theorem; Theorem~\ref{thm:SQB} then gives the same bound for $D_\SQ(n)$.

\emph{Step 1: the parameters.} For $y\ge x\ge2$ we have $\Delta(y)-\Delta(x)=(y-x)-2\ln(y/x)\ge(y-x)(1-2/x)\ge0$, because $\ln t\le t-1$; so $\Delta$ is non-decreasing on $\Lambda\ge2$. Hence, for $\Lambda\ge25$, $\Delta\ge\Delta(25)=25-2\ln25\ge25-6.437752=18.562248>2\ln2>\ln3$. Since $e^\Delta=N/\Lambda^2$, the definition of $\mathsf B$ says that $\mathsf B$ is the largest integer with $\mathsf B\ln2\le\Delta$, that is $\mathsf B=\lfloor\Delta/\ln2\rfloor\ge2$; so $\sfb\ge1$, and $v_E=\lfloor\Delta/\ln3\rfloor\ge1$. From the definitions and from $\lfloor u\rfloor>u-1$:
\begin{gather*}
\text{(p1)}\ \ 2^{\sfb+1}=2^{\mathsf B}\le N/\Lambda^2\,,\qquad\text{(p2)}\ \ 3^{v_E}\le N/\Lambda^2\,,\qquad\text{(p3)}\ \ \mathsf B\ln2>\Delta-\ln2\,,\\
\text{(p4)}\ \ \sfb\ln2>\Delta-2\ln2>0\,,\qquad\text{(p5)}\ \ v_E\ln3>\Delta-\ln3>0\,,\qquad\text{(p6)}\ \ \mathsf B\le\Delta/\ln2\,.
\end{gather*}

\emph{Step 2: a finite inequality.} We claim
\begin{equation*}
\Phi(N;\sfb,v_E,1)\ \le\ N^2\Bigl[\frac1{v_E}+\frac1{\mathsf B}+\frac2{\sfb\mathsf B}+\frac{\mathsf B}{2v_E\Lambda^2}+\frac{3+2/\mathsf B}{\Lambda^2}\Bigr]+N\Bigl[2\sfb+32+\frac{\sfb\mathsf B+9\sfb}{\Lambda^2}\Bigr]+3071\,.\tag{R3}
\end{equation*}
With $v_X=1$ we have $J_X=N_\sfb=\lceil N/\sfb\rceil\le N/\sfb+1$; $J_E=\lceil N_\sfb/v_E\rceil\le N_\sfb/v_E+1\le N/(\sfb v_E)+2$, as $v_E\ge1$; and $J_Y^\circ=\lceil J_X/\mathsf B\rceil+1\le J_X/\mathsf B+2\le N/(\sfb\mathsf B)+3$. \emph{Rows.}
\[
(\sfb-1)J_E+J_X+J_Y^\circ\ \le\ N\Bigl[\frac{\sfb-1}{\sfb v_E}+\frac1\sfb+\frac1{\sfb\mathsf B}\Bigr]+2(\sfb-1)+1+3\ \le\ N\Bigl[\frac1{v_E}+\frac1{\mathsf B}+\frac2{\sfb\mathsf B}\Bigr]+2\sfb+2\,,
\]
because $1/\sfb+1/(\sfb\mathsf B)=(\sfb+2)/(\sfb\mathsf B)=1/\mathsf B+2/(\sfb\mathsf B)$ and $(\sfb-1)/\sfb\le1$. \emph{Equaliser columns.} $(\sfb-1)(\sfb+2)=\sfb\mathsf B-2\le\sfb\mathsf B$, so by (p2)
\[
\frac{(\sfb-1)(\sfb+2)}2\,J_E\,3^{v_E}\ \le\ \frac{\sfb\mathsf B}2\Bigl(\frac N{\sfb v_E}+2\Bigr)\frac N{\Lambda^2}\ =\ \frac{\mathsf B\,N^2}{2v_E\Lambda^2}+\frac{\sfb\mathsf B\,N}{\Lambda^2}\,.
\]
\emph{Columns of $\fX$ and $\fY$.} By (p1),
\[
\sfb\,(3J_X+2J_Y^\circ)\,2^{\mathsf B}\ \le\ \Bigl(3N+3\sfb+\frac{2N}{\mathsf B}+6\sfb\Bigr)\frac N{\Lambda^2}\ =\ \Bigl(3+\frac2{\mathsf B}\Bigr)\frac{N^2}{\Lambda^2}+\frac{9\sfb\,N}{\Lambda^2}\,.
\]
Adding the three estimates, with the row estimate multiplied by $N$, and the $30N+3071$ of~\eqref{eq:SQB}, gives (R3).

\emph{Step 3: four facts on monotonicity.} They are elementary and need no calculus.
\begin{itemize}[leftmargin=2em]
\item[(M1)] For $y\ge x\ge e$: $\ln y/y\le\ln x/x$. Indeed $x\ln y=x\ln x+x\ln(y/x)\le x\ln x+(y-x)\le x\ln x+(y-x)\ln x=y\ln x$.
\item[(M2)] For $y\ge x\ge8$ and $a\ge0$: $(2\ln y+a)^2/y\le(2\ln x+a)^2/x$. Indeed, put $y=xt^2$ with $t\ge1$; the claim is $2\ln x+a+4\ln t\le t\,(2\ln x+a)$, that is $4\ln t\le(t-1)(2\ln x+a)$, which holds because $\ln t\le t-1$ and $2\ln8>4.158>4$.
\item[(M3)] For $0\le a\le2\ln2$, the function $\Lambda/(\Delta-a)=1/\bigl(1-(2\Lambda_2+a)/\Lambda\bigr)$ is positive and non-increasing on $\Lambda\ge25$. Indeed $\Delta-a>0$ by Step~1, so $(2\Lambda_2+a)/\Lambda$ lies in $(0,1)$, and it is non-increasing by (M1).
\item[(M4)] For $0\le a\le2\ln2$ and $c>0$, the function $c/(\Delta-a)$ is positive and non-increasing on $\Lambda\ge25$, because $\Delta$ is non-decreasing (Step~1).
\end{itemize}

\emph{Step 4: the form in $\Lambda$.} For $\Lambda\ge25$ define
\begin{align*}
E_1&:=\frac{\ln^23+\ln^22}{\ln6}\,,&
R_1(\Lambda)&:=\frac1{\ln6}\Bigl[\frac{\ln3\,(2\Lambda_2+\ln3)^2}{\Delta-\ln3}+\frac{\ln2\,(2\Lambda_2+\ln2)^2}{\Delta-\ln2}\Bigr]\,,\\
E_2(\Lambda)&:=\frac{2\ln^22}{\ln6}\cdot\frac{\Lambda^2}{(\Delta-\ln2)(\Delta-2\ln2)}\,,&
E_3(\Lambda)&:=\frac{\ln3}{2\ln2\,\ln6}\cdot\frac{\Delta}{\Delta-\ln3}\,,\\
E_4(\Lambda)&:=\frac3{\ln6}+\frac{2\ln2}{\ln6}\cdot\frac1{\Delta-\ln2}\,,&
E_5(\Lambda)&:=\frac{\Lambda^2(2.9\Lambda+36)\,e^{-\Lambda}}{\ln6}+\frac{3071\,\Lambda^2e^{-2\Lambda}}{\ln6}\,,
\end{align*}
and $E(\Lambda):=E_1+R_1(\Lambda)+E_2(\Lambda)+E_3(\Lambda)+E_4(\Lambda)+E_5(\Lambda)$. We claim that
\begin{equation*}
\Phi(N;\sfb,v_E,1)\ \le\ \frac{N^2\ln6}{\Lambda}\Bigl[1+\frac{2\Lambda_2+E(\Lambda)}{\Lambda}\Bigr]\tag{R4}
\end{equation*}
and that $E$ is non-increasing on $\Lambda\ge25$. For (R4), multiply (R3) by $\Lambda/(N^2\ln6)$ and bound it term by term.

(t1) By (p5) and (p3), $1/v_E+1/\mathsf B<\ln3/(\Delta-\ln3)+\ln2/(\Delta-\ln2)$. Let $a$ be $\ln2$ or $\ln3$. Since $\Lambda=(\Delta-a)+(2\Lambda_2+a)$, we have $\Lambda/(\Delta-a)=1+(2\Lambda_2+a)/(\Delta-a)$, and $(2\Lambda_2+a)/(\Delta-a)=\frac{2\Lambda_2+a}\Lambda\cdot\frac\Lambda{\Delta-a}=\frac{2\Lambda_2+a}\Lambda+\frac{(2\Lambda_2+a)^2}{\Lambda(\Delta-a)}$. Hence
\[
\frac{a\,\Lambda}{\Delta-a}\ =\ a+\frac{a\,(2\Lambda_2+a)}\Lambda+\frac{a\,(2\Lambda_2+a)^2}{\Lambda\,(\Delta-a)}\,.
\]
Summing over $a=\ln3$ and $a=\ln2$, with $\ln3+\ln2=\ln6$, and dividing by $\ln6$:
\[
\frac{\Lambda}{\ln6}\Bigl(\frac1{v_E}+\frac1{\mathsf B}\Bigr)\ <\ 1+\frac{2\Lambda_2+E_1}\Lambda+\frac{R_1(\Lambda)}\Lambda\,.
\]

(t2) By (p3) and (p4), $\sfb\mathsf B>(\Delta-\ln2)(\Delta-2\ln2)/\ln^22$, so $\frac\Lambda{\ln6}\cdot\frac2{\sfb\mathsf B}<E_2(\Lambda)/\Lambda$.

(t3) By (p6) and (p5), $\mathsf B/v_E<(\Delta/\ln2)\cdot\ln3/(\Delta-\ln3)$, so $\frac\Lambda{\ln6}\cdot\frac{\mathsf B}{2v_E\Lambda^2}<E_3(\Lambda)/\Lambda$.

(t4) By (p3), $\frac\Lambda{\ln6}\cdot\frac{3+2/\mathsf B}{\Lambda^2}<E_4(\Lambda)/\Lambda$.

(t5) $\sfb<\mathsf B\le\Delta/\ln2<\Lambda/\ln2<1.45\,\Lambda$, since $1/0.693147<1.4427$. So $2\sfb+32+(\sfb\mathsf B+9\sfb)/\Lambda^2<2.9\Lambda+32+1.45^2+13.05/\Lambda\le2.9\Lambda+32+2.1025+0.522<2.9\Lambda+36$. With $N=e^\Lambda$,
\[
\frac\Lambda{N^2\ln6}\Bigl[N\Bigl(2\sfb+32+\frac{\sfb\mathsf B+9\sfb}{\Lambda^2}\Bigr)+3071\Bigr]\ <\ \frac{E_5(\Lambda)}\Lambda\,.
\]
Adding (t1) to (t5) gives (R4).

\emph{$E$ is non-increasing.} $E_1$ is a constant. Each of the two summands of $R_1$ is, up to a positive constant, the product of $(2\Lambda_2+a)^2/\Lambda$ and $\Lambda/(\Delta-a)$, with $a=\ln3$ or $\ln2$; both factors are positive and non-increasing, by (M2) with $x=\Lambda$ and by (M3), where $\ln3\le2\ln2$. $E_2$ is a constant times the product of $\Lambda/(\Delta-\ln2)$ and $\Lambda/(\Delta-2\ln2)$, see (M3). $\Delta/(\Delta-\ln3)=1+\ln3/(\Delta-\ln3)$ and $E_4$ are covered by (M4). For $E_5$: if $y\ge x\ge3$ then $y^3e^{-y}\le x^3e^{-x}$, because $y^3/x^3=e^{3\ln(y/x)}\le e^{3(y-x)/x}\le e^{y-x}$; in the same way $y^2e^{-y}\le x^2e^{-x}$ and $y^2e^{-2y}\le x^2e^{-2x}$.

\emph{Step 5: the number $E(25)\le7.32$.} At $\Lambda=25$: $\Lambda_2=\ln25\le3.218876$, $2\Lambda_2\le6.437752$, $\Delta\ge18.562248$, $\Delta-\ln3\ge17.463635$, $\Delta-\ln2\ge17.869100$ and $\Delta-2\ln2\ge17.175952$. Every number below is rounded in the direction that makes the bound larger.
\begin{itemize}[leftmargin=2em]
\item $E_1\le(1.098613^2+0.693148^2)/1.791759\le1.687405/1.791759\le0.941760$. A second route: $E_1=\ln6-2\ln2\,\ln3/\ln6$, since $\ln^23+\ln^22=\ln^26-2\ln2\ln3$.
\item $R_1(25)$: $(2\Lambda_2+\ln3)^2\le7.536365^2\le56.796798$; divided by $17.463635$ this is at most $3.252290$, and times $\ln3$ at most $3.573009$. $(2\Lambda_2+\ln2)^2\le7.130900^2\le50.849735$; divided by $17.869100$ at most $2.845680$, and times $\ln2$ at most $1.972478$. The sum is at most $5.545487$, and divided by $\ln6\ge1.791759$ it is at most $3.094997$. So $R_1(25)\le3.0950$.
\item $E_2(25)$: $(\Delta-\ln2)(\Delta-2\ln2)\ge17.8691\cdot17.175952\ge306.9188$; $625/306.9188\le2.036371$; and $2\ln^22/\ln6\le0.536294$. So $E_2(25)\le1.0921$.
\item $E_3(25)$: $\ln3/(2\ln2\,\ln6)\le0.442293$ and $\Delta/(\Delta-\ln3)\le1+1.098613/17.463635\le1.062909$. So $E_3(25)\le0.4702$.
\item $E_4(25)$: $3/\ln6\le1.674333$ and $(2\ln2/\ln6)/(\Delta-\ln2)\le0.773707/17.8691\le0.043299$. So $E_4(25)\le1.7177$.
\item $E_5(25)$: $e^{25}>7.2\cdot10^{10}$, because $25/\ln10=10.857362\ldots$ and $10^{0.857362}>7.2$. So the first term is at most $625\cdot108.5/(7.2\cdot10^{10}\cdot1.79)<5.3\cdot10^{-7}$ and the second is below $10^{-15}$: $E_5(25)\le10^{-6}$.
\end{itemize}
The sum is at most $0.941760+3.0950+1.0921+0.4702+1.7177+0.000001=7.316761\le7.32$. As a second route, the bracket of (R3) may be evaluated directly after (p1) to (p6), without splitting it into the five pieces; this gives $E(25)=7.31658\ldots$, a numerical evaluation on which nothing depends, in agreement with the bound $7.316761$. The parameter rule and these constants are collected in Table~\ref{tab:RATE}. Since $E$ is non-increasing, $E(\Lambda)\le7.32$ for all $\Lambda\ge25$, and (R4) with Theorem~\ref{thm:SQB} gives (R1).

\emph{Step 6: from $N$ to $n$.} Put $\nu:=\ln n$ and $\theta:=\nu-\Lambda=\ln(n/N)$. Since $n\le2N+3$, $\theta\le\ln2+\ln(1+3/(2N))\le0.693148+1.5/N<0.6932$, because $N\ge e^{25}>7.2\cdot10^{10}$; and $\theta>0$. Since $N\le n/2$, $N^2\ln6\le\frac{\ln6}4n^2$. So by (R4) and Theorem~\ref{thm:SQB},
\[
1+e(n)\ =\ \frac{D_\SQ(n)\,\nu}{\frac{\ln6}4\,n^2}\ \le\ \frac\nu\Lambda\Bigl(1+\frac{2\Lambda_2+E(\Lambda)}\Lambda\Bigr)\ =\ \Bigl(1+\frac\theta\Lambda\Bigr)\Bigl(1+\frac{2\Lambda_2+E(\Lambda)}\Lambda\Bigr)\,.
\]
Subtracting $1$ and multiplying by $\nu=\Lambda(1+\theta/\Lambda)$:
\begin{align*}
\nu\,e(n)\ &\le\ \theta\Bigl(1+\frac\theta\Lambda\Bigr)+\Bigl(1+\frac\theta\Lambda\Bigr)^2\bigl(2\Lambda_2+E(\Lambda)\bigr)\\
&=\ 2\Lambda_2+\Bigl\{\theta\Bigl(1+\frac\theta\Lambda\Bigr)+E(\Lambda)\Bigl(1+\frac\theta\Lambda\Bigr)^2+\frac{\Lambda_2}\Lambda\Bigl(4\theta+\frac{2\theta^2}\Lambda\Bigr)\Bigr\}\,.
\end{align*}
For fixed $\theta>0$ the brace is non-increasing in $\Lambda$, by Step~4 and (M1), and for fixed $\Lambda$ it is increasing in $\theta$. So for $\Lambda\ge25$ it is at most its value with $\Lambda=25$, $\theta=0.6932$ and $7.32$ in place of $E(25)$. Now $0.6932/25=0.027728$ and $1.027728^2\le1.056225$; $7.32\cdot1.056225\le7.731567$; $0.6932\cdot1.027728\le0.712422$; $4\cdot0.6932=2.7728$, $2\cdot0.6932^2/25\le0.038444$, $\ln25/25\le0.128756$, and $2.811244\cdot0.128756\le0.361965$. The brace is at most $7.731567+0.712422+0.361965=8.805954\le8.81$. A second route also gives a value below $8.81$: $(1+\theta/\Lambda)(1+(2\Lambda_2+7.32)/\Lambda)-1\le1.027728\cdot1.550311-1\le0.593299$ at these values, times $\nu=25.6932$ is at most $15.243750$, minus $2\Lambda_2\ge6.437750$ is at most $8.806000$. Finally $2\Lambda_2=2\ln\ln N\le2\ln\ln n$. This is (R2).

\emph{Step 7: the threshold.} If $n\ge2e^{25}+3$ then $N\ge(n-3)/2\ge e^{25}$. By hand, $e^{25}<7.201\cdot10^{10}$, because $\ln(7.201\cdot10^{10})=\ln7.201+10\ln10\ge1.974219+23.025850>25$; so $\ln N\ge25$ for every $n\ge144\,020\,000\,003$.
\end{proof}

\emph{A numerical remark, outside the proof.} A numerical evaluation gives $e^{25}=72\,004\,899\,337.38\ldots$; with this value, $\ln N\ge25$ means $N\ge72\,004\,899\,338$, that is $\lfloor n/2\rfloor\ge72\,004\,899\,339$, that is $n\ge144\,009\,798\,678$. This number rests on a numerical value of $e^{25}$ and not on a hand derivation: the theorem does not state it, no inequality depends on it, and it is used nowhere else in this paper.

\emph{How this relates to Theorem~\ref{thm:SQL}.} Theorem~\ref{thm:SQL} states the rate $2.3/\sqrt{\ln N}$. For $\ln N\ge25$ the bound (R2) is the smaller one. At $\ln N=25$, where $\ln n$ is about $25.6932$, the right-hand side of~\eqref{eq:SQL} is $\frac14\ln6+2.3/5\approx0.907940$, and that of (R2) is about $0.447940\cdot(1+15.302453/25.6932)\approx0.714726$. Both numbers are values of the closed forms, each of which is an upper bound for the right-hand side of~\eqref{eq:SQB} at the parameters of Theorem~\ref{thm:RATEU}; the value $0.698$ of Remark~\ref{rem:slow2} is a value of~\eqref{eq:SQB} itself and is not to be set against them. In general, the proof of Theorem~\ref{thm:SQL} shows that the excess of (R2) over $\frac14\ln6$ is at most $1.3664/\sqrt\Lambda<2.3/\sqrt\Lambda$. The order $1/\sqrt\Lambda$ of the rate in~\eqref{eq:SQL} is the order of the loss $\ln(4/3)/(4\sfb)$ of the block design when $\sfb=\lfloor\sqrt\Lambda\rfloor$, the choice discussed after the proof of Theorem~\ref{thm:SQL}; that block size also grows with $n$. Here, and therefore in the proof of Theorem~\ref{thm:SQL}, $\sfb$ is of order $\Lambda$, so that this loss is of order $1/\Lambda$, and each $\fX$-strip is a single block. The price is that the lists must fit one block: $2^{\sfb+1}\le N/\Lambda^2$ and $3^{v_E}\le N/\Lambda^2$, which costs $2\ln\Lambda$ in each of the two denominators. With $v_X=1$ a $\fY$-strip is a union of at most $\sfb+1$ blocks that are not consecutive (every second block); Definition~\ref{def:jround} allows this, and nothing else changes in the schedule.

\begin{proposition}[The coefficient $2$ is the best that~\eqref{eq:SQB} gives]\label{prop:OPT}
Let $\Phi(N;\sfb,v_E,v_X)$ denote the right-hand side of~\eqref{eq:SQB}. For every $n$ with $\Lambda=\ln N\ge25$ and all integers $\sfb,v_E,v_X\ge1$,
\[
\Phi(N;\sfb,v_E,v_X)\ \ge\ \frac{N^2\ln6}{\Lambda}\Bigl[1+\frac{2\ln\Lambda-1.3}{\Lambda}\Bigr]\,.
\]
Consequently, for $\ln N\ge25$,
\[
\min_{\sfb,v_E,v_X\ge1}\Phi(N;\sfb,v_E,v_X)\ =\ \frac{N^2\ln6}{\Lambda}\Bigl[1+\frac{2\ln\Lambda+k(N)}{\Lambda}\Bigr]\qquad\text{with}\qquad-1.3\le k(N)\le7.32\,.
\]
So no choice of the parameters in the inequality~\eqref{eq:SQB} gives a coefficient of $\ln\ln N$ below $2$.
\end{proposition}

This is a statement about the inequality~\eqref{eq:SQB} as it is printed, not about the block schedule and not about $D_\SQ(n)$; Proposition~\ref{prop:GAMMA} shows that the schedule itself does better.

\begin{proof}
\emph{A one-variable inequality.} For $s>0$ and $P>0$ put $\psi(s,P):=(1+s\,e^P/N)/P$ and $M:=\Lambda-\ln s$, so that $s\,e^P/N=e^{P-M}$. We claim: (i) if $M\ge1$ then $\psi(s,P)\ge1/(M-\ln M)$; (ii) if $M<1$ then $\psi(s,P)\ge1$. For (ii): $\psi\ge e^{P-M}/P\ge e^{P-1}/P\ge1$. For (i): put $P_0:=M-\ln M$, which is at least $1$ because $\ln M\le M-1$. If $P\le P_0$ then $\psi\ge1/P\ge1/P_0$. If $P=P_0+u$ with $u>0$ then $e^{P-M}=e^u/M$, and $\psi\ge1/P_0$ is equivalent to $P_0(1+e^u/M)\ge P_0+u$, that is to $P_0e^u/M\ge u$. This holds because $e^u\ge e\,u$ and $P_0\,e/M\ge1$; the latter says $\ln M\le M(1-1/e)$, and indeed $\ln M=1+\ln(M/e)\le M/e\le M(1-1/e)$.

\emph{Step 0.} $J_E\ge N/(\sfb v_E)$, $J_X\ge N/(\sfb v_X)$ and $J_Y^\circ\ge J_X/(\sfb+1)$, since $\lceil u\rceil\ge u$. Put
\[
P_X:=(\sfb+1)\,v_X\ln2\,,\qquad P_E:=v_E\ln3\,,\qquad s_E:=\frac{\sfb+2}2\,,\qquad s_X:=\frac{3\sfb(\sfb+1)}{\sfb+2}\,.
\]

\emph{Step 1.} All terms of $\Phi$ are non-negative; we keep five of them. First,
\[
N(\sfb-1)J_E+\frac{(\sfb-1)(\sfb+2)}2J_E3^{v_E}\ \ge\ (\sfb-1)\frac N{\sfb v_E}\Bigl(N+\frac{\sfb+2}2e^{P_E}\Bigr)\ =\ N^2\ln3\,\Bigl(1-\frac1\sfb\Bigr)\psi(s_E,P_E)\,,
\]
because $1/v_E=\ln3/P_E$. Second,
\[
NJ_X+NJ_Y^\circ+3\sfb J_X2^{(\sfb+1)v_X}\ \ge\ J_X\Bigl[N\,\frac{\sfb+2}{\sfb+1}+3\sfb\,e^{P_X}\Bigr]\ \ge\ N^2\ln2\,\Bigl(1+\frac2\sfb\Bigr)\psi(s_X,P_X)\,,
\]
because $1/((\sfb+1)v_X)=\ln2/P_X$. So
\[
\frac{\Phi}{N^2}\ \ge\ \ln3\,\Bigl(1-\frac1\sfb\Bigr)\psi(s_E,P_E)+\ln2\,\Bigl(1+\frac2\sfb\Bigr)\psi(s_X,P_X)\,,
\]
and the two weights add up to $\ln3\,(1-1/\sfb)+\ln2\,(1+2/\sfb)=\ln6+\ln(4/3)/\sfb$.

\emph{Step 2: the case $\sfb\le\Lambda$.} Let $s$ be $s_E$ or $s_X$. Then $1\le s\le3(\sfb+1)\le3\Lambda+3\le3.12\,\Lambda$, so $M=\Lambda-\ln s\ge\Lambda-\ln(3.12\Lambda)\ge25-4.356709>1$, the function $\Lambda-\ln(3.12\Lambda)$ being increasing. By (i), with $y:=\ln s+\ln M$, which lies in $(0,\Lambda)$: $\psi\ge1/(\Lambda-y)\ge\frac1\Lambda(1+y/\Lambda)$. Here $\ln M=\ln\Lambda+\ln(1-\ln s/\Lambda)\ge\ln\Lambda+\ln\bigl(1-(\ln\Lambda+\ln3.12)/\Lambda\bigr)\ge\ln\Lambda+\ln(1-0.174269)\ge\ln\Lambda-0.2$, because $(\ln\Lambda+\ln3.12)/\Lambda$ is non-increasing by (M1) and equals $\ln78/25\le4.356709/25\le0.174269$ at $\Lambda=25$, and $\ln0.825731\ge-0.191487$. Hence
\[
\frac{\Lambda\,\Phi}{N^2}\ \ge\ \Bigl(\ln6+\frac{\ln(4/3)}\sfb\Bigr)\Bigl(1+\frac{\ln\Lambda-0.2}\Lambda\Bigr)+\frac1\Lambda\Bigl[\ln3\,\Bigl(1-\frac1\sfb\Bigr)\ln s_E+\ln2\,\Bigl(1+\frac2\sfb\Bigr)\ln s_X\Bigr]\,.
\]
In the bracket, $(1-1/\sfb)\ln\frac{\sfb+2}2\ge(1-1/\sfb)\ln\frac\sfb2=\ln\sfb-\ln2-\frac{\ln(\sfb/2)}\sfb\ge\ln\sfb-0.693148-0.183940$, because $\ln(\sfb/2)/\sfb=\frac12\ln u/u\le1/(2e)\le0.183940$ with $u=\sfb/2$ (for $\sfb=1$ both sides of the first inequality are $0$, and for $\sfb\ge2$ we have $\ln(\sfb/2)\ge0$); and $\ln s_X\ge\ln(2\sfb)=\ln\sfb+\ln2>0$, because $3(\sfb+1)/(\sfb+2)\ge2$, while $1+2/\sfb\ge1$. So the bracket is at least $\ln3\,(\ln\sfb-0.877088)+\ln2\,(\ln\sfb+\ln2)\ge\ln6\,\ln\sfb-1.098613\cdot0.877088+0.693147^2\ge\ln6\,\ln\sfb-0.963581+0.480452=\ln6\,\ln\sfb-0.483129$. Next, for every real $\sfb>0$, with $A:=\ln(4/3)$, $C:=\ln6/\Lambda$ and $t:=A/(C\sfb)$,
\[
\frac A\sfb+C\ln\sfb\ =\ C\,\bigl(t-\ln t+\ln(A/C)\bigr)\ \ge\ C\,\bigl(1+\ln(A/C)\bigr)\ \ge\ \frac{\ln6}\Lambda\,\bigl(\ln\Lambda+1-1.829107\bigr)\,,
\]
since $t-\ln t\ge1$ and $\ln(A/\ln6)\ge-1.829107$. For the last number: $\ln(4/3)=2\ln2-\ln3$ is at least $0.287681$, the quotient $0.287681/1.791760$ is at least $0.160557$, and $\ln0.160557$ is at least $-1.829107$. We drop the non-negative product of $\ln(4/3)/\sfb$ and $(\ln\Lambda-0.2)/\Lambda$, and use that $0.483129/1.791759$ is at most $0.269640$. This gives
\[
\frac{\Lambda\,\Phi}{N^2\ln6}\ \ge\ 1+\frac{(\ln\Lambda-0.2)+(\ln\Lambda+1-1.829107)-0.269640}\Lambda\ =\ 1+\frac{2\ln\Lambda-1.298747}\Lambda\,.
\]

\emph{Step $2'$: the case $\sfb>\Lambda$.} Now $s_X\ge2\sfb>2\Lambda$ and $s_E>\Lambda/2$. The function $u-\ln u$ is non-decreasing on $u\ge1$. For $s=s_X$ put $M':=\Lambda-\ln(2\Lambda)$, so that $M<M'$. By (i) and (ii), $\psi(s_X,P_X)\ge1$ or $\psi(s_X,P_X)\ge1/(M-\ln M)\ge1/(M'-\ln M')$, and
\[
M'-\ln M'=\Lambda-2\ln\Lambda-\ln2-\ln\Bigl(1-\frac{\ln(2\Lambda)}\Lambda\Bigr)\ \le\ \Lambda-2\ln\Lambda-0.693147+0.170174\,,
\]
since $\ln(2\Lambda)/\Lambda\le\ln50/25\le0.156481$ and $-\ln0.843519\le0.170174$. For $s=s_E$ put $M'':=\Lambda-\ln(\Lambda/2)$; in the same way $\psi(s_E,P_E)\ge1$ or $\psi(s_E,P_E)\ge1/(M''-\ln M'')$, and
\[
M''-\ln M''\ \le\ \Lambda-2\ln\Lambda+0.693148+0.106506\,,
\]
since $\ln(\Lambda/2)/\Lambda\le\ln12.5/25\le0.101030$ and $-\ln0.898970\le0.106506$. Both right-hand sides are at most $\Lambda-2\ln\Lambda+0.8$, and $1/(\Lambda-2\ln\Lambda+0.8)\ge\frac1\Lambda\bigl(1+(2\ln\Lambda-0.8)/\Lambda\bigr)$; the number $1$ is also at least $\frac1\Lambda\bigl(1+(2\ln\Lambda-0.8)/\Lambda\bigr)$. Hence, by Step~1,
\[
\frac{\Lambda\,\Phi}{N^2}\ \ge\ \Bigl(\ln6+\frac{\ln(4/3)}\sfb\Bigr)\Bigl(1+\frac{2\ln\Lambda-0.8}\Lambda\Bigr)\ \ge\ \ln6\,\Bigl(1+\frac{2\ln\Lambda-1.3}\Lambda\Bigr)\,.
\]

\emph{The consequence.} The lower bound $k(N)\ge-1.3$ is what was just proved. The upper bound $k(N)\le7.32$ is (R4) with $E(\Lambda)\le7.32$ from the proof of Theorem~\ref{thm:RATEU}, which bounds $\Phi(N;\sfb,v_E,1)$ itself at the parameters given there.
\end{proof}

What forces the $2$ in~\eqref{eq:SQB} can be read off the proof. The term $3\sfb J_X2^{(\sfb+1)v_X}$ carries the factor $\sfb$, and the equaliser term carries the factor $(\sfb+2)/2$. In the proof the term $\ln(4/3)/\sfb$ forces $\sfb$ to be large: it is $O(\ln\Lambda/\Lambda)$ only if $\sfb$ is at least of order $\Lambda/\ln\Lambda$. Each of the two column terms then loses $\ln\sfb+\ln\Lambda$, about $2\ln\Lambda$, in its denominator. The factor $\sfb$ of the first term is not forced by the schedule: it comes from the crude bound $\varkappa(\fX,\sfb')\le2\sfb'\cdot2^{\sfb+1}$ of Lemma~\ref{lem:KAP}, where the exact cycle cost is below $4\cdot2^{\sfb+1}$. The next proposition uses the exact cost.

\begin{proposition}[The exact cycle cost of the list $\fX$; a limsup only]\label{prop:GAMMA}
Put
\[
\gamma:=\frac{2\ln3+\ln2}{\ln6}=1+\frac{\ln3}{\ln6}=1.6131471\ldots<1.613148\,.
\]
Then
\[
\limsup_{n\to\infty}\bigl[e(n)\,\ln n-\gamma\,\ln\ln n\bigr]\ \le\ 4.934610\,.
\]
This is a statement about the limsup only: no constant valid from an explicit $n$ on is claimed.
\end{proposition}

\begin{proof}
\emph{A finite inequality with one block per strip.} For all $n\ge4$ and all integers $\sfb\ge1$, $v_E\ge1$, with $v_X=1$ and the notation of Theorem~\ref{thm:SQB},
\begin{equation*}
D_\SQ(n)\ \le\ N\bigl[(\sfb-1)J_E+J_X+J_Y^\circ\bigr]+\frac{(\sfb-1)(\sfb+2)}2\,J_E\,3^{v_E}+\bigl(4J_X+2\sfb J_Y^\circ\bigr)\,2^{\sfb+1}+30N+3071\,.\tag{R5}
\end{equation*}
The proof is word for word the proof of Theorem~\ref{thm:SQB}, except for the words with the list $\fX$. With $v_X=1$ such a word is played on a strip of one block, of some size $\sfb'\le\sfb$, so by Lemma~\ref{lem:JR}(0) it has exactly $\varkappa(\fX,\sfb')$ column flips, and by Lemma~\ref{lem:KAP} $\varkappa(\fX,\sfb')=2^{\sfb+3}(1-2^{-\sfb'})-2\sfb'<2^{\sfb+3}=4\cdot2^{\sfb+1}$. The proof of Theorem~\ref{thm:SQB} used $3\sfb\cdot2^{\sfb+1}$ at this place.

\emph{Parameters.} Let $\Lambda\ge8$. Let $\mathsf B'$ be the largest integer with $2^{\mathsf B'}\Lambda\le N$, that is $\mathsf B'=\lfloor\Delta'/\ln2\rfloor$ with $\Delta':=\Lambda-\ln\Lambda$, and put $\sfb:=\mathsf B'-1$ and $v_E:=\lfloor\Delta/\ln3\rfloor$, with $\Delta=\Lambda-2\ln\Lambda$ as before. The functions $\Delta'$ and $\Delta$ are non-decreasing on $\Lambda\ge2$ (Step~1 of the proof of Theorem~\ref{thm:RATEU}, and the same argument), $\Delta'(8)\ge8-2.079442>2\ln2$ and $\Delta(8)\ge8-4.158884>\ln3$. So $\mathsf B'\ge2$, $\sfb\ge1$, $v_E\ge1$, and
\begin{gather*}
2^{\mathsf B'}\le\frac N\Lambda\,,\qquad3^{v_E}\le\frac N{\Lambda^2}\,,\qquad\mathsf B'\ln2>\Delta'-\ln2\,,\qquad\mathsf B'\le\frac{\Delta'}{\ln2}\,,\\
\sfb\ln2>\Delta'-2\ln2>0\,,\qquad v_E\ln3>\Delta-\ln3>0\,.
\end{gather*}
As in Step~2 of the proof of Theorem~\ref{thm:RATEU}, (R5) gives
\begin{equation*}
D_\SQ(n)\ \le\ N^2\Bigl[\frac1{v_E}+\frac1{\mathsf B'}+\frac2{\sfb\mathsf B'}+\frac{\mathsf B'}{2v_E\Lambda^2}+\frac1\Lambda\Bigl(\frac4\sfb+\frac2{\mathsf B'}\Bigr)\Bigr]+N\Bigl[2\sfb+32+\frac{\sfb\mathsf B'}{\Lambda^2}+\frac{4+6\sfb}\Lambda\Bigr]+3071\,.\tag{R6}
\end{equation*}
Indeed the rows and the equaliser columns are bounded as there, with $\mathsf B'$ in place of $\mathsf B$, and $(4J_X+2\sfb J_Y^\circ)\,2^{\mathsf B'}\le\bigl(4N/\sfb+4+2N/\mathsf B'+6\sfb\bigr)N/\Lambda$.

\emph{The limsup.} Multiply (R6) by $\Lambda/(N^2\ln6)$ and let $\Lambda\to\infty$; $o(1)$ stands for a quantity that tends to $0$. As in (t1), $\ln3\cdot\Lambda/(\Delta-\ln3)=\ln3+\ln3\,(2\ln\Lambda+\ln3)/\Lambda+o(1/\Lambda)$, and in the same way, since $\Lambda=(\Delta'-\ln2)+(\ln\Lambda+\ln2)$, $\ln2\cdot\Lambda/(\Delta'-\ln2)=\ln2+\ln2\,(\ln\Lambda+\ln2)/\Lambda+o(1/\Lambda)$. So
\[
\frac\Lambda{\ln6}\Bigl(\frac1{v_E}+\frac1{\mathsf B'}\Bigr)\ \le\ 1+\frac{\gamma\ln\Lambda+E_1+o(1)}\Lambda\,,
\]
with $E_1=(\ln^23+\ln^22)/\ln6$ as before. The other terms of the first bracket of (R6), multiplied by $\Lambda/\ln6$, are at most $\frac1\Lambda\bigl[2\ln^22/\ln6+o(1)\bigr]$, $\frac1\Lambda\bigl[\ln3/(2\ln2\,\ln6)+o(1)\bigr]$ and $\frac1\Lambda\bigl[6\ln2/\ln6+o(1)\bigr]$, because $\sfb\ln2$, $\mathsf B'\ln2$ and $v_E\ln3$ are $\Lambda(1+o(1))$. The terms of (R6) with $N$ and the constant, multiplied by $\Lambda/(N^2\ln6)$, are $O(\Lambda^2e^{-\Lambda})$. Hence
\[
D_\SQ(n)\ \le\ \frac{N^2\ln6}\Lambda\Bigl[1+\frac{\gamma\ln\Lambda+E'_\infty+o(1)}\Lambda\Bigr]\,,\qquad E'_\infty:=E_1+\frac{2\ln^22}{\ln6}+\frac{\ln3}{2\ln2\,\ln6}+\frac{6\ln2}{\ln6}\,.
\]
The passage from $N$ to $n$ is that of Step~6 of the proof of Theorem~\ref{thm:RATEU}, with $\gamma\Lambda_2+E'_\infty+o(1)$ in place of $2\Lambda_2+E(\Lambda)$: it gives $e(n)\ln n\le\theta(1+\theta/\Lambda)+(1+\theta/\Lambda)^2(\gamma\Lambda_2+E'_\infty+o(1))$, and $\theta=\ln(n/N)\to\ln2$, $\Lambda_2/\Lambda\to0$, $\Lambda_2\le\ln\ln n$. So the limsup is at most $E'_\infty+\ln2$.

\emph{The numbers.} $\gamma=1+\ln3/\ln6\le1+1.098613/1.791759<1.613148$, because $1.791759\cdot0.613148>1.098613$. For the constant the six-digit bounds are not enough, and we use one more digit: $0.6931471\le\ln2\le0.6931472$, $\ln3\le1.0986123$ and $\ln6\ge1.7917594$. Then
\begin{align*}
E_1&\le\frac{1.0986123^2+0.6931472^2}{1.7917594}\le\frac{1.6874021}{1.7917594}\le0.941758\,,\\
\frac{2\ln^22}{\ln6}&\le\frac{0.9609061}{1.7917594}\le0.536292\,,\qquad\frac{\ln3}{2\ln2\,\ln6}\le\frac{1.0986123}{2.4839056}\le0.442293\,,\\
\frac{6\ln2}{\ln6}&\le\frac{4.1588832}{1.7917594}\le2.321118\,;
\end{align*}
also $6\ln2/\ln6=6\,(1-\ln3/\ln6)$. So $E'_\infty\le0.941758+0.536292+0.442293+2.321118=4.241461\le4.241462$, and $E'_\infty+\ln2\le4.241462+0.693148=4.934610$.
\end{proof}

The inequality (R5) is not stronger than~\eqref{eq:SQB} for every block size: at $\sfb=1$ its factor $4$ is larger than the factor $3\sfb=3$ of~\eqref{eq:SQB}. In the proof of Proposition~\ref{prop:GAMMA} the remaining $2\ln\Lambda$ comes from the equaliser. The list $\fX$ now needs only $2^{\sfb+1}\le N/\Lambda$, which costs one $\ln\Lambda$ on the share $\ln2/\ln6$ of the leading term. For the equaliser the proof still takes $3^{v_E}\le N/\Lambda^2$, because its cycle cost $\varkappa(\fE_k,\sfb')=2k+2$ is exact (Lemma~\ref{lem:KAP}) and grows with $k$; this costs $2\ln\Lambda$ on the share $\ln3/\ln6$. The sum is $\gamma=(2\ln3+\ln2)/\ln6$. We have not proved a lower bound of the kind of Proposition~\ref{prop:OPT} for the inequality (R5).

We now turn to the lower side. After Theorem~\ref{thm:SQ} we remarked that one can improve the denominator of the counting bound~\eqref{eq:SQLB} slightly by counting only words in normal form, but not its constant. The next theorem carries out that remark: it counts the normal forms of Lemma~\ref{lem:SQnormal}(ii) exactly, and the result is that $\ln(2n)$ is replaced by $\ln(n/\ln2)$, up to lower-order terms.
The idea of counting only normal forms is not ours; see the references given after Theorem~\ref{thm:SQ}. Here the count is carried out with explicit constants; as said there, it changes the term of relative order $1/\ln n$ and not the leading constant.

\begin{theorem}[Rate of convergence for the Rubik's Square, lower side]\label{thm:RATEL}
For every $n\ge100$,
\[
e(n)\ \ge\ -\frac{\alpha}{\ln n}-\frac7n\,,\qquad\alpha:=\ln\frac1{\ln2}\,,\qquad0.366512\le\alpha\le0.366513\,.
\]
In particular $e(n)\ge-0.366513/\ln n-7/n$ for $n\ge100$.
\end{theorem}

\begin{proof}
\emph{Step 1: expressions and their number.} Let $n\ge1$. An \emph{expression} is a sequence $(A_1,\dots,A_j)$, $j\ge0$, of non-empty subsets of $\{0,\dots,n-1\}$ together with, if $j\ge1$, a type, row or column, for $A_1$; the types alternate, so that the expression stands for the word $R_{A_1}C_{A_2}R_{A_3}\cdots$ or $C_{A_1}R_{A_2}C_{A_3}\cdots$. Its \emph{cost} is $|A_1|+\dots+|A_j|$. These are exactly the words of Lemma~\ref{lem:SQnormal}(ii), in which $S_1$ or $T_k$ may be empty. Let $f_i$ be the number of expressions of cost $i$, and $F(k):=f_0+f_1+\dots+f_k$. Put $G(z):=(1+z)^n-1=\sum_{s=1}^n\binom nsz^s$. Then $f_0=1$ and, as formal power series,
\[
\sum_{i\ge0}f_iz^i\ =\ 1+2\sum_{j\ge1}G(z)^j\ =\ \frac{1+G(z)}{1-G(z)}\,.
\]
Indeed, for fixed $j\ge1$ and a fixed type of $A_1$, the number of sequences $(A_1,\dots,A_j)$ with sizes $s_1,\dots,s_j$ is $\prod_t\binom n{s_t}$, and the sum of these products over $s_1+\dots+s_j=i$, $s_t\ge1$, is the coefficient of $z^i$ in $G^j$; there are two types; and $G$ has no constant term, so the sum over $j$ is a formal power series and equals $1+2G/(1-G)$. As a check, $f_1=2n$, the number of flips.

\emph{Step 2: $F(k)\le13\,k\,(n/\ln2)^k$ for $n\ge1$ and $k\ge2$.} (a) Let $0<r\le1$ with $G(r)<1$. All terms are non-negative, so $\sum_if_ir^i=(1+G(r))/(1-G(r))$, and $f_i\le f_ir^{i-k}$ for $i\le k$; hence $F(k)\le r^{-k}(1+G(r))/(1-G(r))$. (b) Take $r:=(2-1/k)^{1/n}-1$. Then $0<r\le1$, $G(r)=1-1/k$ and $(1+G(r))/(1-G(r))=2k-1$. (c) $r\ge\ln(2-1/k)/n$, because $e^u-1\ge u$; and $\ln(2-1/k)=\ln2+\ln(1-1/(2k))\ge\ln2-1/(2k-1)$, because $\ln(1-u)\ge-u/(1-u)$. With $w:=1/((2k-1)\ln2)\le1/(3\cdot0.693147)\le0.480900<1$ this reads $1/r\le(n/\ln2)/(1-w)$. (d) $(1-w)^{-k}\le\exp(kw/(1-w))=\exp\bigl(k/((2k-1)\ln2-1)\bigr)=\exp\bigl(1/(2\ln2-(1+\ln2)/k)\bigr)$, which is non-increasing in $k$. At $k=2$ the denominator is at least $1.386294-0.846574=0.539720$, the exponent at most $1.852813$, and $e^{1.852813}\le6.378$ (one route: $e^2\cdot e^{-0.147187}\le7.389057\cdot0.863134$; another: $e^{1.8}\cdot e^{0.052813}\le6.049648\cdot1.054233$). (e) So $F(k)\le(2k-1)\cdot6.378\cdot(n/\ln2)^k\le13\,k\,(n/\ln2)^k$.

\emph{Step 3: patterns and expressions.} Let $n\ge4$, $D:=D_\SQ(n)$ and $D':=\max(D,2)$. Take any of the $6^{N^2}$ patterns of states of the inner clusters. It is the pattern of a reachable position $p$ (Lemma~\ref{lem:SQsix}(iii)). Since $d(p)\le D$, there are a word $w$ of length at most $D$ and an element $s$ of the solved set with $p\cdot w=s$; so $p=s\cdot w^{-1}$, where $w^{-1}$ is the reversed word, of the same length, because flips are involutions. By Lemma~\ref{lem:SQnormal}(ii), $w^{-1}$ equals, as a permutation of cubies with orientations, an expression $w'$ of cost at most $D$. Now the pattern of inner states of $s\cdot w'$ depends only on that permutation: both elements of the solved set have every inner cluster in the state $ad$, as in the proof of Theorem~\ref{thm:SQ}; the clusters are mapped to themselves by every flip; and the state of the inner cluster $(x,y)$ after $w'$ is $\{a,d\}\cdot\sigma_{x,y}(w')$, by Lemma~\ref{lem:SQstate}(ii)--(iv), which is a function of the permutation. So the number of patterns is at most the number of expressions of cost at most $D$, which is $F(D)\le F(D')$. With Step~2 for $k=D'\ge2$:
\[
6^{N^2}\ \le\ F(D')\ \le\ 13\,D'\,\Bigl(\frac n{\ln2}\Bigr)^{D'}\,,\qquad\text{that is,}\qquad N^2\ln6\ \le\ D'\,a+\ln(13D')\,,
\]
where $a:=\ln(n/\ln2)=\ln n+\alpha$.

\emph{Step 4: solving for $D'$.} Put
\[
D^*(n):=\frac{N^2\ln6-\ln\bigl(13N^2\ln6/a\bigr)}{a}\,.
\]
We claim $D'\ge D^*(n)$. The logarithm in the numerator is non-negative: $n\le2N+3\le5N$ gives $a\le\ln(7.22N)\le7.22N/e<13N^2\ln6$. So $D^*\le N^2\ln6/a$. If $D^*\le2$ there is nothing to prove. Let $D^*>2$ and suppose $D'<D^*$. The function $g(t):=ta+\ln(13t)$ is increasing on $t>0$, so by Step~3, $N^2\ln6\le g(D')<g(D^*)=N^2\ln6-\ln(13N^2\ln6/a)+\ln(13D^*)\le N^2\ln6$, a contradiction.

\emph{Step 5: $n\ge100$.} Write $c:=\frac14\ln6$ and $\omega:=\ln(13N^2\ln6/a)/(N^2\ln6)\ge0$. Then
\[
\frac{D^*(n)\,\ln n}{c\,n^2}\ =\ \frac{4N^2}{n^2}\cdot\frac{\ln n}{a}\cdot(1-\omega)\,.
\]
First, $N\ge(n-3)/2$ gives $4N^2/n^2\ge(1-3/n)^2\ge1-6/n$. Second, $\ln n/a=1-\alpha/(\ln n+\alpha)\ge1-\alpha/\ln n$. Third, $\omega\le1/n$: since $a\ge\ln100>1$ and $N\le n/2$, $13N^2\ln6/a\le13\cdot1.791760\,n^2/4<6n^2$, so $\omega\le4\ln(6n^2)/((n-3)^2\ln6)$; by (M1), $\ln n\le n/21$ for $n\ge100$, because $\ln100\le4.605171\le100/21$; so $4n\ln(6n^2)\le4n\,(1.791760+2n/21)\le7.16704\,n+0.380953\,n^2$, while $(n-3)^2\ln6\ge(0.97n)^2\cdot1.791759\ge1.685866\,n^2$, and $7.16704\,n\le1.304913\,n^2$. For $u,v,w\in[0,1]$ one has $(1-u)(1-v)(1-w)\ge1-u-v-w$. So
\[
\frac{D^*(n)\,\ln n}{c\,n^2}\ \ge\ 1-\frac{\alpha}{\ln n}-\frac7n\,.
\]
The right-hand side is at least $1-0.079588-0.07>0.85$, and $c\,n^2/\ln n\ge0.447939\cdot10^4/4.605171>972$ for $n\ge100$, because $n^2/\ln n$ is increasing for $n\ge2$. So $D^*(n)>826>2$. By Step~4, $D'\ge D^*>2$, hence $D'=D$, and $1+e(n)=D\ln n/(c\,n^2)\ge D^*\ln n/(c\,n^2)\ge1-\alpha/\ln n-7/n$.

\emph{The number $\alpha$.} Here the six-digit bounds are not enough, and we use $0.69314718\le\ln2\le0.69314719$. Then $\alpha=-\ln\ln2\le-\ln0.69314718\le0.366513$, because $e^{-0.366513}\le0.69314713$; and $\alpha\ge-\ln0.69314719\ge0.366512$, because $e^{-0.366512}\ge0.69314781$. As a check of the first number by the exponential series: $e^{-0.366513}=1-0.366513+0.067166-0.008206+0.000752-0.000055+0.000003=0.693147$ to six places.
\end{proof}

In the notation of this section the counting bound~\eqref{eq:SQLB} is $e(n)\ge-(\ln2+o(1))/\ln n$, with $\ln2\approx0.693147$; Theorem~\ref{thm:RATEL} has $\alpha\approx0.366513$ in this place. The leading constant is not changed, as the remark after Theorem~\ref{thm:SQ} says.

\emph{What is not known.} Theorems~\ref{thm:RATEU} and~\ref{thm:RATEL} together say that, for $\ln N\ge25$,
\[
-\frac{0.366513}{\ln n}-\frac7n\ \le\ e(n)\ \le\ \frac{2\ln\ln n+8.81}{\ln n}\,.
\]
The two sides have opposite signs and different orders, $1/\ln n$ below and $\ln\ln n/\ln n$ above.
So we do not know the sign of $D_\SQ(n)-\frac14\ln6\cdot n^2/\ln n$ for large $n$, and the true order of $e(n)$ is open. We state no conjecture.

\section{The Rubik's Square at finite sizes}
\label{sec:finite}

The three bounds of Theorem~\ref{thm:FIN} are consequences of two inequalities of Theorem~\ref{thm:SQ}, the finite upper bound~\eqref{eq:SQ} and the lower bound~\eqref{eq:SQLB}, made explicit at finite sizes.

\begin{theorem}[The Rubik's Square at finite sizes]\label{thm:FIN}
Let $D_\SQ(n)$ be the diameter of the $n\times n\times1$ Rubik's Square, in which a move is a half turn of one row or one column, let $N=\lfloor n/2\rfloor-1$, and let
\[
\mathrm{LB}(n)\ :=\ \frac{N^2\ln6}{\ln(2n)}-1
\]
be the lower bound~\eqref{eq:SQLB} of Theorem~\ref{thm:SQ}. Then
\begin{align*}
D_\SQ(n)&\ \le\ 2\,\mathrm{LB}(n)&&\text{for every }n\ge15\,002\,,\tag{FS-1}\\
D_\SQ(n)&\ \le\ 2.32\,\mathrm{LB}(n)&&\text{for every }n\ge2\,502\,,\tag{FS-2}\\
D_\SQ(n)&\ \le\ 1.5\,\mathrm{LB}(n)&&\text{for every }n\ge8\,796\,093\,022\,210=2\cdot4^{21}+2\,.\tag{FS-3}
\end{align*}
\end{theorem}

For both parities of $n$, the three ranges are $N\ge7500$, $N\ge1250$ and $N\ge4^{21}$.

\begin{proof}
\emph{Step 1: one inequality for each $N$.} Let $n\ge4$ with $N\ge1$, and let $\ell\ge1$ be an integer. By~\eqref{eq:SQ} with $\ell_1=\ell$ and $\lceil x\rceil\le x+1$,
\[
D_\SQ(n)\ \le\ N\Bigl(\frac N\ell+1\Bigr)+N\Bigl(\frac N{2\ell}+1\Bigr)+\Bigl(\frac N\ell+\frac N{2\ell}+3\Bigr)4^\ell+29N+3071\ =\ N^2F_\ell(N)\,,
\]
where
\[
F_\ell(N)\ :=\ \frac3{2\ell}+\frac{A_\ell}N+\frac{B_\ell}{N^2}\,,\qquad A_\ell\ :=\ 31+\frac{3\cdot4^\ell}{2\ell}\,,\qquad B_\ell\ :=\ 3\cdot4^\ell+3071\,.
\]
Since $\lfloor n/2\rfloor=N+1$, we have $n\le2N+3$, so $\ln(2n)\le\ln(4N+6)$. Let $\rho>0$. If
\begin{equation*}
F_\ell(N)+\frac\rho{N^2}\ \le\ \frac{\rho\ln6}{\ln(4N+6)}\tag{C$_\rho$}
\end{equation*}
holds for some integer $\ell\ge1$, then, multiplying by $N^2$,
\[
D_\SQ(n)\ \le\ N^2F_\ell(N)\ \le\ \frac{\rho N^2\ln6}{\ln(4N+6)}-\rho\ \le\ \frac{\rho N^2\ln6}{\ln(2n)}-\rho\ =\ \rho\,\mathrm{LB}(n)\,.
\]

\emph{Step 2: rows.} For fixed $\ell$ and $\rho$, both sides of~(C$_\rho$) decrease as $N$ grows: the left side is $3/(2\ell)+A_\ell/N+(B_\ell+\rho)/N^2$ with $A_\ell>0$ and $B_\ell+\rho>0$. So if integers $a\le b$ satisfy
\[
F_\ell(a)+\frac\rho{a^2}\ \le\ \frac{\rho\ln6}{\ln(4b+6)}\,,
\]
then~(C$_\rho$) holds for every integer $N$ with $a\le N\le b$: its left side is at most $F_\ell(a)+\rho/a^2$ and its right side is at least $\rho\ln6/\ln(4b+6)$. Tables~\ref{tab:FIN1} and~\ref{tab:FIN2}, in Section~\ref{sec:finitetab}, list such rows, for $\rho=2$ and for $\rho=2.32$. Each row gives $a$, $b$, $\ell$, a number that is at least $F_\ell(a)+\rho/a^2$ (this left side rounded up to seven decimals) and a number that is at most $\rho\ln6/\ln(4b+6)$ (this right side rounded down to seven decimals), and in each row the left number is at most the right one. Each row needs one logarithm, $\ln(4b+6)$, besides $\ln6$, which is the same for every row, and otherwise only arithmetic with fractions. For example, row~$1$ of Table~\ref{tab:FIN1} has $\ell=5$, $A_5=338.2$ and $B_5=6143$, and $3/10+338.2/7500+6145/7500^2=0.30000000+0.04509333\ldots+0.00010924\ldots=0.34520257\ldots$, while $2\ln6/\ln32\,006=3.58351893\ldots/10.37367\ldots=0.34544341\ldots$. The rows of Table~\ref{tab:FIN1} are consecutive in $N$ and cover $7500\le N\le950\,000$; those of Table~\ref{tab:FIN2} cover $1250\le N\le16\,000$. The constants that occur are $A_4=127$, $B_4=3839$, $A_5=338.2$, $B_5=6143$, $A_6=1055$, $B_6=15\,359$, $A_7=24\,793/7$ and $B_7=52\,223$.

\emph{Step 3: \mbox{(FS-1)}.} By Table~\ref{tab:FIN1},~(C$_2$) holds for $7500\le N\le950\,000$. Let now $N\ge4^9=262\,144$, and let $\ell\ge8$ be the integer with $4^{\ell+1}\le N<4^{\ell+2}$. Then $4^\ell\le N/4$, so $3\cdot4^\ell/(2\ell N)\le3/(8\ell)$ and $3\cdot4^\ell/N^2\le3/(4N)$, and $3073/N^2\le0.012/N$ because $N\ge262\,144$. Hence
\[
F_\ell(N)+\frac2{N^2}\ \le\ \frac{15}{8\ell}+\frac{31.762}N\ \le\ \frac1\ell\Bigl(\frac{15}8+\varepsilon_\ell\Bigr)\,,\qquad\varepsilon_\ell\ :=\ \frac{31.77\,\ell}{4^{\ell+1}}\,.
\]
Also $4N+6\le4^{\ell+3}+2$, so $\ln(4N+6)\le(\ell+3)\ln4+2/4^{\ell+3}\le(\ell+3)\ln4+10^{-6}$. So~(C$_2$) follows from
\[
\Bigl(\frac{15}8+\varepsilon_\ell\Bigr)\bigl((\ell+3)\ln4+10^{-6}\bigr)\ \le\ 2\ln6\cdot\ell\,.
\]
Here $\varepsilon_\ell$ decreases in $\ell$, since $\varepsilon_{\ell+1}/\varepsilon_\ell=(\ell+1)/(4\ell)<1$, and $\varepsilon_8=254.16/262\,144<0.00097$. We use $\ln2\le0.6931472$ and $\ln6\ge1.7917594$, the bounds used in Section~\ref{sec:SQrate}, so that $\ln4\le1.386295$, $2\ln6\ge3.583518$ and $1.5\ln6\ge2.6876385$. The left side is then at most $1.87597\,(1.386295\,\ell+4.158886)\le2.600648\,\ell+7.801946$, and $2.600648\,\ell+7.801946\le3.583518\,\ell$ holds for $\ell\ge7.801946/0.982870$, a number below $7.938$. So~(C$_2$) holds for every $N\ge4^9$, and with Table~\ref{tab:FIN1} for every $N\ge7500$. By Step~1 this is~\mbox{(FS-1)}.

\emph{Step 4: \mbox{(FS-2)}.} For $N\ge7500$, \mbox{(FS-1)} gives $D_\SQ(n)\le2\,\mathrm{LB}(n)\le2.32\,\mathrm{LB}(n)$, because $\mathrm{LB}(n)>0$ there.
Indeed $N^2\ln6>4N+6>\ln(4N+6)\ge\ln(2n)$ for $N\ge4$.
For $1250\le N\le16\,000$, Table~\ref{tab:FIN2} gives~(C$_{2.32}$), and Step~1 gives $D_\SQ(n)\le2.32\,\mathrm{LB}(n)$. Together this covers every $N\ge1250$, which is~\mbox{(FS-2)}.

\emph{Step 5: \mbox{(FS-3)}.} Let $N\ge4^{21}$, and let $\ell\ge19$ be the integer with $4^{\ell+2}\le N<4^{\ell+3}$. Then $4^\ell\le N/16$, so $3\cdot4^\ell/(2\ell N)\le3/(32\ell)$ and $3\cdot4^\ell/N^2\le3/(16N)$, and $3072.5/N^2\le0.0025/N$ because $N\ge4^{21}$. Hence
\[
F_\ell(N)+\frac{1.5}{N^2}\ \le\ \frac{51}{32\ell}+\frac{31.19}N\ \le\ \frac1\ell\Bigl(\frac{51}{32}+\frac{31.19\,\ell}{4^{\ell+2}}\Bigr)\,.
\]
Also $4N+6\le4^{\ell+4}+2$, so $\ln(4N+6)\le(\ell+4)\ln4+10^{-6}$, and~(C$_{1.5}$) follows from
\[
\Bigl(\frac{51}{32}+\frac{31.19\,\ell}{4^{\ell+2}}\Bigr)\bigl((\ell+4)\ln4+10^{-6}\bigr)\ \le\ 1.5\ln6\cdot\ell\,.
\]
The term $31.19\,\ell/4^{\ell+2}$ decreases in $\ell$ and is below $2\cdot10^{-10}$ for $\ell\ge19$, so the left side is at most $(1.59375+2\cdot10^{-10})(1.386295\,\ell+5.545181)\le2.209408\,\ell+8.837634$, and $2.209408\,\ell+8.837634\le2.6876385\,\ell$ holds for $\ell\ge8.837634/0.4782305$, a number below $18.48$. So~(C$_{1.5}$) holds for every $N\ge4^{21}$, and by Step~1 this is~\mbox{(FS-3)}.
\end{proof}

\section{Why one column at a time cannot be exact}
\label{sec:E}

Can a schedule that gives each cluster its own letters, as the two-round schedule of Theorem~\ref{thm:SQ} does, work with six products of letters for the six states, and so reach the counting constant without blocks? Within the class of designs defined below, no. We stress at once what this section is: a statement of optimality within a class of designs. It is not a lower bound on $D_\SQ(n)$, and no theorem of this paper uses it. Its role is to explain why Sections~\ref{sec:SQtb}--\ref{sec:SQlimit} code several columns jointly.

\begin{definition}[Per-coordinate single-flip design]\label{def:design}
A \emph{design}, for one cluster, is a sequence of $k\ge0$ \emph{informative rounds} with letter sets $\cL^{(1)},\dots,\cL^{(k)}$ and fixed \emph{insertions} $h_0,h_1,\dots,h_k$, permutations of $\{a,b,c,d\}$, where each $\cL^{(r)}$ is a set of $q_r\ge2$ transpositions and
\begin{center}
(class condition)\quad each $\cL^{(r)}$ is contained in a conjugate $g\,\Tr\,g^{-1}$ of $\Tr$.
\end{center}
The cluster permutation is $h_0\,l_1\,h_1\,l_2\,h_2\cdots l_k\,h_k$ with one letter $l_r\in\cL^{(r)}$ per round, chosen as a function of the start state of the cluster; the sets $\cL^{(r)}$ and the insertions do not depend on the state, nor on the row. The design is \emph{valid} if for each of the six states $T$ there is a choice of letters with $T\cdot h_0l_1h_1\cdots l_kh_k=ad$.
\end{definition}

The class condition describes rounds made of one flip per row, read through a prefix of flips of the other kind. If round $r$ is one flip of one row, $R_y$ or $R_{\by}$, read through a prefix that consists of column flips only, Lemma~\ref{lem:D} and the conjugation table give letters in $\Tr$. If it is one flip of one column read through a prefix of row flips only, the same identity with rows and columns exchanged gives letters in $\Tr':=\{(a\,c),(b\,c),(b\,d),(a\,d)\}=(b\,c)\,\Tr\,(b\,c)$, the edges of the cycle $a$--$c$--$b$--$d$--$a$ (Table~\ref{tab:conj}, caption). Known factors that are the same for all rows, between the informative flips, are modelled as insertions; this is a modelling choice, not a theorem. The schedule of Theorem~\ref{thm:SQ} is the design with $k=2$, $\cL^{(1)}=\Tr$, $\cL^{(2)}=\{(a\,b),(a\,d)\}$ and $h_i=(a\,b)^{u_i}$.

\begin{lemma}[Normal form of a design]\label{lem:E0}
Put $g_r:=h_0h_1\cdots h_r$, $M_r:=g_{r-1}\,\cL^{(r)}\,g_{r-1}^{-1}$ and $z:=ad\cdot g_k^{-1}$. Then $h_0l_1h_1\cdots l_kh_k=m_1m_2\cdots m_k\cdot g_k$ with $m_r=g_{r-1}l_rg_{r-1}^{-1}\in M_r$. So the design is valid if and only if every state $T$ is of the form $z\cdot m_km_{k-1}\cdots m_1$ with $m_r\in M_r$, and each $M_r$ is again contained in a conjugate of $\Tr$, with $|M_r|=q_r$. In particular validity needs $\prod_rq_r\ge6$, and if $\prod_rq_r=6$ the map $(m_1,\dots,m_k)\mapsto z\cdot m_k\cdots m_1$ is a bijection onto the six states.
\end{lemma}

\begin{proof}
Induction on $k$, as for Lemma~\ref{lem:D}: $g_{r-1}l_r=m_rg_{r-1}$. The letters are involutions, so $T\cdot m_1\cdots m_kg_k=ad$ is the same as $T=z\cdot m_k\cdots m_1$.
\end{proof}

\begin{lemma}[Path shape]\label{lem:E1}
The conjugates of $\Tr$ are the edge sets of the three four-cycles on $\{a,b,c,d\}$: $a$--$b$--$c$--$d$--$a$, $a$--$c$--$b$--$d$--$a$ and $a$--$b$--$d$--$c$--$a$. A $3$-subset of the edge set of a four-cycle $p$--$q$--$r$--$s$--$p$ is the edge set of a path on all four points. It is never a star $\{(p\,q),(p\,r),(p\,s)\}$ and never a triangle. Call the states $pq,qr,rs,sp$ the edges and $pr,qs$ the diagonals of this four-cycle. An edge state is fixed by two letters of the four-cycle, itself and the opposite edge, and sent to the two different diagonals by the other two, its \emph{non-fixers}. A diagonal $\delta$ is sent to the four edges, one by each letter, and if $\delta\cdot t=T$ for an edge $T$ then $T\cdot t=\delta$, so $t$ is a non-fixer of $T$.
\end{lemma}

\begin{proof}
Conjugation maps four-cycles to four-cycles, and there are three of them on four points. Deleting one edge of a four-cycle leaves a path; a four-cycle has degree $2$ at each vertex, so it contains no star, and it contains no triangle. The statements on states are the rule of Section~\ref{sec:SQstates}, which holds for any naming of the four points.
\end{proof}

\begin{proposition}[Eight is optimal among single-flip designs]\label{prop:E}
No valid design in the class of Definition~\ref{def:design} has $\prod_rq_r\in\{6,7\}$. Hence the minimum of $\prod_rq_r$ over valid designs in the class is $8$, attained by the design of Theorem~\ref{thm:SQ} with $4\cdot2$.
\end{proposition}

\begin{proof}
Each $q_r$ is $2$, $3$ or $4$. A product equal to $7$ is impossible. A product equal to $6$ is $2\cdot3$ in one of two time orders, since one round has $q\le4$ and three rounds give at least $8$. We use Lemma~\ref{lem:E0}.

\emph{Case I: two letters first, three last} ($M_1=\{l,l'\}$, $|M_2|=3$). Put $\cY:=z\cdot M_2$. A bijection needs $|\cY|=3$ and $\cY\cdot l$, $\cY\cdot l'$ disjoint with union all six states, so $\cY\cdot l'$ is the complement of $\cY\cdot l$; applying $l'$, $\cY$ is the complement of $\cY\cdot ll'$. So $\pi:=ll'$ satisfies $\cY\cdot\pi\cap\cY=\emptyset$. Since $l\ne l'$ are transpositions, $\pi$ is a three-cycle or a double transposition. If $\pi=(p\,q\,r)$, its orbits on states are $\{pq,qr,pr\}$ and $\{ps,qs,rs\}$, each cycled; two states of $\cY$ in one orbit would be images of one another under $\pi$ or $\pi^2=\pi^{-1}$, which contradicts $\cY\cdot\pi\cap\cY=\emptyset$; so $|\cY|\le2$. If $\pi=(p\,q)(r\,s)$, it fixes $pq$ and $rs$, which are thus excluded from $\cY$, and exchanges $pr\leftrightarrow qs$ and $ps\leftrightarrow qr$, of which $\cY$ contains at most one each; so $|\cY|\le2$. Both contradict $|\cY|=3$. This case does not use the class condition.

\emph{Case II: three letters first, two last} ($|M_1|=3$, $M_2=\{l,l'\}$). Put $\cY:=z\cdot M_2=\{y_1,y_2\}$. A bijection needs $y_1\ne y_2$ and $y_1\cdot M_1$, $y_2\cdot M_1$ to be disjoint sets of three states. By Lemma~\ref{lem:E1}, $M_1$ is a path inside a four-cycle, missing one of its letters, $t^*$. For an edge state $T$ of this four-cycle, $|T\cdot M_1|=3$ forces $M_1$ to contain both non-fixers of $T$, and then $T\cdot M_1$ consists of $T$ and both diagonals. For a diagonal $\delta$, $\delta\cdot M_1$ consists of three edges. If $y_1,y_2$ are both edges, both image sets contain both diagonals. If both are diagonals, six images lie among four edges. If $y_1=T$ is an edge and $y_2=\delta$ a diagonal, disjointness needs $T\notin\delta\cdot M_1$, so the letter $t$ with $\delta\cdot t=T$ is the missing letter $t^*$; but $t$ is a non-fixer of $T$, and $M_1$ must contain both non-fixers of $T$. In every case the two image sets meet.
\end{proof}

The class condition is essential. With a star as the set of three letters there is an exact design with $2\cdot3$ options: $z=ac$, $M_2=\{(b\,c),(a\,d)\}$, $M_1=\{(a\,b),(a\,c),(a\,d)\}$. Indeed $ac\cdot(b\,c)=ab$ and $ac\cdot(a\,d)=cd$; then $ab\cdot(a\,b)=ab$, $ab\cdot(a\,c)=bc$, $ab\cdot(a\,d)=bd$, and $cd\cdot(a\,b)=cd$, $cd\cdot(a\,c)=ad$, $cd\cdot(a\,d)=ac$: all six states. Such sets never arise in the class, by Lemma~\ref{lem:E1}. They do arise outside it. A round with one informative flip $R_y$ per row and one known block $R_{\by}$ for all rows, placed inside the column walk, gives rows flipped at three different moments of the walk the cluster permutations $(a\,b)\cdot(b\,c)$, $(a\,d)\cdot(b\,c)$ and $(a\,c)\cdot(b\,c)$, that is the star $\{(a\,b),(a\,d),(a\,c)\}$ with the insertion $(b\,c)$. This round pays two row flips per row, so in the accounting of Theorem~\ref{thm:SQ} it costs $(2\ln3+\ln2)/4\approx0.72>\frac14\ln8$ and does not improve on the theorem.

So within the class the minimum is $8$; a design with $2\cdot2\cdot2$ options would have the same product. The link between the product and the constant, namely cost $\sum_r\ln q_r/4$ for one row flip per strip and strips of width $\log_{q_r}N$ in round $r$, is the accounting of Theorem~\ref{thm:SQ} and not a theorem about all schedules; so ``one column at a time cannot go below $\frac14\ln8$'' is a remark that holds within the class and within that accounting.

The block design of Sections~\ref{sec:SQtb}--\ref{sec:SQlimit} leaves the class in one way: joint coding across the columns of a block. The letter of a column in an equaliser round depends on the states of two clusters of its block, those of the columns $x_1$ and $x_{k+1}$ (the column itself can be one of them), and in the round $\fX$ on the common type of the block; it is not a function of the cluster's own state. And what is counted is different: the joint lists are not products of lists for single columns. There is no contradiction with Proposition~\ref{prop:E}. Projected to one column $x_i$ of a block, the design uses the letter sets $\{(a\,b),(b\,c)\}$ in the equaliser rounds $k\ge\max(i-1,1)$, the single letter $(a\,b)$, an insertion, in the other equaliser rounds, $\Tr$ in the round $\fX$ and $\{(a\,b),(b\,c)\}$ in the round $\fY$, all inside $\Tr$. The product of the sizes is at least $2\cdot4\cdot2=16>8$ for $\sfb\ge2$, and $8$ for $\sfb=1$. What the blocks lower is not the product per column but the size of the joint list per block, $\frac43\,6^{\sfb}<8^{\sfb}$.

Other directions that leave the class are open: letter sets that depend on the data; rounds in which a row flip and a column flip are both informative; rounds made of two informative flips of the mirror pair $R_y$, $R_{\by}$; and rounds with known flips of the mirror row, or a second flip of the same row, inside the walk, as in the example above. We do not know whether any of them gives an exact design at a fixed block size.

\section{What remains}
\label{sec:remains}

We have determined the leading constant of the diameter of the Rubik's Square,
\[
\lim_{n\to\infty}\frac{D_\SQ(n)\ln n}{n^2}=\frac14\ln6
\]
(Theorem~\ref{thm:SQL}). The lower bound is the counting bound of~\cite{DDELW}; the upper bounds stated as theorems are finite inequalities with explicit constants. In a parallel sweep a row is flipped and flipped back, and the second flip carries no information. If each row is flipped once per strip, the clusters outside the strip receive a known factor, and the later strips can absorb it. What is then needed is a set of options, one per round, that a single conjugated row flip can realize and whose sequences are in bijection with the states of a cluster. For the Square we have such a set up to a factor $\frac43$ per block of columns, which costs nothing in the limit of large blocks.

Three questions remain open for the Square. The first is whether there is an exact design at a fixed block size, already at $\sfb=2$. The block design is not exact at any fixed block size, since it uses $\frac43\,6^{\sfb}$ joint letters for $6^{\sfb}$ joint states; an exact one would not change the limit, but it should improve the rate, for the reason given after Proposition~\ref{prop:OPT}.

The second is the true order of the relative correction $e(n)$, defined by $D_\SQ(n)=\frac14\ln6\cdot(n^2/\ln n)\,(1+e(n))$. Theorems~\ref{thm:RATEL} and~\ref{thm:RATEU} give $-0.366513/\ln n-7/n\le e(n)\le(2\ln\ln n+8.81)/\ln n$ for $\ln N\ge25$. The two sides have opposite signs and different orders, and they leave everything in between possible, including an order smaller than $1/\ln n$; we do not know the sign of $D_\SQ(n)-\frac14\ln6\cdot n^2/\ln n$ for large $n$. The coefficient $2$ of $\ln\ln n$ in the upper bound cannot be lowered by another choice of the parameters in the inequality~\eqref{eq:SQB} (Proposition~\ref{prop:OPT}); the same schedule, counted more finely, gives $(2\ln3+\ln2)/\ln6\approx1.61$ in its place, in the limsup only (Proposition~\ref{prop:GAMMA}). It would be interesting to know whether another design brings it lower.

The third is the behaviour of the diameter at small $n$, and its lower-order terms; Theorem~\ref{thm:FIN} is a statement at finite sizes, valid from $n=2502$ on.

Beyond the Square, the companion paper~\cite{cube} determines the leading constant for the $n\times n\times n$ cube, with labelled and with identical centres. The method also gives the leading constant of the diameter of the $n\times n\times2$ puzzle with labelled cubies; this will appear in a separate paper.

\acknowledgments
The results of this paper were developed with extensive assistance from AI tools (Claude, by Anthropic). They were used for exploration, for writing and checking proofs, and for computer experiments. Every result was read by separate AI-based referees and auditors, as described in Appendix~\ref{app:checked}. The author takes responsibility for the content. We thank Fedor Levkovich-Maslyuk for sparking our interest in problems of this kind.
A.G. is supported by a Royal Society University Research Fellowship, URF/R1/241371.

\appendix
\section{The tabulated inputs}
\label{app:inputs}

This appendix prints every finite table and every fixed word that the proofs use. We call them the tabulated inputs; they are the only ones. Each is a finite statement that can be checked by the tactic \texttt{decide} of the Lean proof assistant or by direct evaluation, and none lives only in a program. Permutations act on the right. Table~\ref{tab:RATE} is of another kind than the other tables: it holds a rule and upper bounds for real constants, each derived by hand in the proof of Theorem~\ref{thm:RATEU}.

\subsection{The designs with one column and with blocks}
\label{app:designs}

The four flips act on the cells of a cluster as $H_1=R_y=(a\,b)$, $H_2=R_{\by}=(c\,d)$, $V_1=C_x=(a\,c)$, $V_2=C_{\bx}=(b\,d)$. Tables~\ref{tab:six}--\ref{tab:edgewords} are used by the cleanup and by the reachability of all states; Tables~\ref{tab:conj}--\ref{tab:Lmap} by the two-round schedule; Tables~\ref{tab:TB1}--\ref{tab:Yb} by the block schedule, which also uses the conjugation table and the state table. The three letter lists and the block schedule are rules, stated in Sections~\ref{sec:SQtb}--\ref{sec:SQlimit}.

\begin{table}[H]
\centering\small
\begin{tabular}{cc}
\toprule
state $T$ & cells whose top is blue\\\midrule
$\{a,d\}$ & none (solved)\\
$\{b,d\}$ & $a,b$\\
$\{a,c\}$ & $c,d$\\
$\{c,d\}$ & $a,c$\\
$\{a,b\}$ & $b,d$\\
$\{b,c\}$ & $a,b,c,d$\\\bottomrule
\end{tabular}
\caption{The six states of an inner cluster (Lemma~\ref{lem:SQsix}(i)). Six rows.}
\label{tab:six}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccccc}
\toprule
$T$ & blue cells & $c_0$ & $c_1$ & $c_2$ & word & column cost\\\midrule
$\{a,d\}$ & none & $e$ & $e$ & $e$ & (empty) & $0$\\
$\{b,d\}$ & $a,b$ & $e$ & $V_1$ & $V_1$ & $H_1V_1H_1V_1$ & $2$\\
$\{c,d\}$ & $a,c$ & $V_1$ & $V_1$ & $e$ & $V_1H_1V_1H_1$ & $2$\\
$\{a,b\}$ & $b,d$ & $V_2$ & $V_2$ & $e$ & $V_2H_1V_2H_1$ & $2$\\
$\{b,c\}$ & $a,b,c,d$ & $e$ & $V_{12}$ & $V_{12}$ & $H_1V_{12}H_1V_{12}$ & $4$\\
$\{a,c\}$ & $c,d$ & $V_{12}$ & $V_1$ & $V_2$ & $V_{12}H_1V_1H_1V_2$ & $4$\\\bottomrule
\end{tabular}
\caption{The gadget table (Lemma~\ref{lem:SQgadget}): for each state $T$ the word $c_0\,H_1\,c_1\,H_1\,c_2$ carries $T$ to $\{a,d\}$. Six rows. It is used by the edge-cluster phase of the cleanup and in Lemma~\ref{lem:SQsweep}.}
\label{tab:gadget}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ll}
\toprule
word & cluster permutation\\\midrule
$R_0\,C_{\bx}\,R_0$ & $(a\,d)$ on the edge cluster $(x,0)$\\
$R_0\,C_x\,R_0$ & $(b\,c)$ on the edge cluster $(x,0)$\\
$R_0\,C_x\,C_{\bx}\,R_0$ & $(a\,d)(b\,c)$ on the edge cluster $(x,0)$\\
$R_y\,C_m\,R_y\,C_m$ & changes both top bits of the cross cluster $(m,y)$\\\bottomrule
\end{tabular}
\caption{The three edge words and the cross word of the cleanup (Section~\ref{sec:SQgadgets}). Four rows.}
\label{tab:edgewords}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccc}
\toprule
$\Gamma$ & $a\cdot\Gamma,\ b\cdot\Gamma,\ c\cdot\Gamma,\ d\cdot\Gamma$ & $(a\,b)^\Gamma$ & $(c\,d)^\Gamma$\\\midrule
$e$ & $a,\ b,\ c,\ d$ & $(a\,b)$ & $(c\,d)$\\
$(a\,c)$ & $c,\ b,\ a,\ d$ & $(c\,b)=(b\,c)$ & $(a\,d)$\\
$(b\,d)$ & $a,\ d,\ c,\ b$ & $(a\,d)$ & $(c\,b)=(b\,c)$\\
$(a\,c)(b\,d)$ & $c,\ d,\ a,\ b$ & $(c\,d)$ & $(a\,b)$\\\bottomrule
\end{tabular}
\caption{The conjugation table: $(p\,q)^\Gamma=(p\cdot\Gamma\ \ q\cdot\Gamma)$ for $\Gamma\in V$. Four rows. The column $(c\,d)^\Gamma$ is not used. For Section~\ref{sec:E} only: $(a\,c)^\rho$ for $\rho=e$, $(a\,b)$, $(c\,d)$, $(a\,b)(c\,d)$ is $(a\,c)$, $(b\,c)$, $(a\,d)$, $(b\,d)$.}
\label{tab:conj}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccccc}
\toprule
state $T$ & $\cdot(a\,b)$ & $\cdot(b\,c)$ & $\cdot(c\,d)$ & $\cdot(a\,d)$ & $T\cdot\Tr$\\\midrule
$ad$ & $bd$ & $ad$ & $ac$ & $ad$ & $\{ad,bd,ac\}$\\
$bc$ & $ac$ & $bc$ & $bd$ & $bc$ & $\{bc,ac,bd\}$\\
$ab$ & $ab$ & $ac$ & $ab$ & $bd$ & $\{ab,ac,bd\}$\\
$cd$ & $cd$ & $bd$ & $cd$ & $ac$ & $\{cd,ac,bd\}$\\
$ac$ & $bc$ & $ab$ & $ad$ & $cd$ & $\{ab,bc,cd,ad\}$\\
$bd$ & $ad$ & $cd$ & $bc$ & $ab$ & $\{ab,bc,cd,ad\}$\\\bottomrule
\end{tabular}
\caption{The state table (Lemma~\ref{lem:Y}, (Y1)): the image of each state under each letter of $\Tr$. Six rows of four entries.}
\label{tab:Y1}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccc}
\toprule
$u_2$ & $\cZ(u_2)$ & $\cZ\cdot(a\,b)$ & $\cZ\cdot(a\,d)$ & $\cW(u_2)$\\\midrule
even & $ad$ & $bd$ & $ad$ & $\{bd,ad\}$\\
odd & $bd$ & $ad$ & $ab$ & $\{ad,ab\}$\\\bottomrule
\end{tabular}
\caption{Parity sets, first table (Lemma~\ref{lem:Y}, (Y3)). Two rows.}
\label{tab:Y3a}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cp{4.6cm}ccp{2.6cm}}
\toprule
$(u_1,u_2)$ & $\cY(u_1,u_2)$ & shape & $\cY\cdot\Tr$ & size\\\midrule
(even, even) & $\{bd,ad\}$ & diagonal + edge & all six & $6$\\
(odd, even) & $\{ad,bd\}$ \ ($ad\cdot(a\,b)=bd$, $bd\cdot(a\,b)=ad$) & diagonal + edge & all six & $6$\\
(odd, odd) & $\{bd,ab\}$ \ ($ad\cdot(a\,b)=bd$, $ab\cdot(a\,b)=ab$) & diagonal + edge & all six & $6$\\
(even, odd) & $\{ad,ab\}$ & edge + edge & $\{ad,bd,ac,ab\}$ & $4$: $bc$ and $cd$ are missing\\\bottomrule
\end{tabular}
\caption{Parity sets, second table (Lemma~\ref{lem:Y}, (Y3)). Four rows.}
\label{tab:Y3b}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccc}
\toprule
$u_2$ & $S_2$ & $t_2$ & check\\\midrule
even & $bd$ & $(a\,b)$ & $bd\cdot(a\,b)=ad$\\
even & $ad$ & $(a\,d)$ & $ad\cdot(a\,d)=ad$\\
odd & $ad$ & $(a\,b)$ & $ad\cdot(a\,b)=bd$\\
odd & $ab$ & $(a\,d)$ & $ab\cdot(a\,d)=bd$\\\bottomrule
\end{tabular}
\caption{The second-round letter table (Lemma~\ref{lem:Y}, (Y4)). Four rows.}
\label{tab:Y4}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccp{4.3cm}cp{4.3cm}}
\toprule
state $S_1$ & $\cL_0$ & check, target $\{ad,bd\}$ & $\cL_1$ & check, target $\{bd,ab\}$\\\midrule
$ad$ & $(a\,b)$ & $bd$ & $(a\,b)$ & $bd$\\
$bc$ & $(c\,d)$ & $(a\,b)\to ac$, $(b\,c)\to bc$ fail; $(c\,d)\to bd$ & $(c\,d)$ & $(a\,b)\to ac$, $(b\,c)\to bc$ fail; $(c\,d)\to bd$\\
$ab$ & $(a\,d)$ & $(a\,b)\to ab$, $(b\,c)\to ac$, $(c\,d)\to ab$ fail; $(a\,d)\to bd$ & $(a\,b)$ & $ab$\\
$cd$ & $(b\,c)$ & $(a\,b)\to cd$ fails; $(b\,c)\to bd$ & $(b\,c)$ & $(a\,b)\to cd$ fails; $(b\,c)\to bd$\\
$ac$ & $(c\,d)$ & $(a\,b)\to bc$, $(b\,c)\to ab$ fail; $(c\,d)\to ad$ & $(b\,c)$ & $(a\,b)\to bc$ fails; $(b\,c)\to ab$\\
$bd$ & $(a\,b)$ & $ad$ & $(a\,d)$ & $(a\,b)\to ad$, $(b\,c)\to cd$, $(c\,d)\to bc$ fail; $(a\,d)\to ab$\\\bottomrule
\end{tabular}
\caption{The two first-round letter tables: $\cL_0$ is used when $u_2$ is even and $\cL_1$ when $u_1$ and $u_2$ are odd. The letter is the first one in the order $(a\,b),(b\,c),(c\,d),(a\,d)$ that carries $S_1$ into the target set. Six rows.}
\label{tab:L}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccl}
\toprule
letter & element of $V$ & column flips open when the row is flipped\\\midrule
$(a\,b)$ & $e$ & none\\
$(b\,c)$ & $(a\,c)$ & $C_x$\\
$(a\,d)$ & $(b\,d)$ & $C_{\bx}$\\
$(c\,d)$ & $(a\,c)(b\,d)$ & $C_x$ and $C_{\bx}$\\\bottomrule
\end{tabular}
\caption{From a letter to its pattern of column flips (the conjugation table read backwards). Four rows.}
\label{tab:Lmap}
\end{table}
\begin{table}[H]
\centering\small
\begin{tabular}{ccccccc}
\toprule
state & $ad$ & $bc$ & $bd$ & $ac$ & $cd$ & $ab$\\\midrule
(type, $\beta$) & $(1,1)$ & $(1,0)$ & $(2,1)$ & $(2,0)$ & $(3,1)$ & $(3,0)$\\\bottomrule
\end{tabular}
\caption{Type and bit of the six states (Lemma~\ref{lem:TB}(i)). Six entries.}
\label{tab:TB1}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cll}
\toprule
letter & on the type & on the bit $\beta$\\\midrule
$(a\,b)$ & $\mathsf h$: $1\leftrightarrow2$, fixes $3$ & unchanged\\
$(c\,d)$ & $\mathsf h$: $1\leftrightarrow2$, fixes $3$ & flipped if the type is $1$ or $2$; unchanged if $3$\\
$(b\,c)$ & $\mathsf k$: $2\leftrightarrow3$, fixes $1$ & unchanged\\
$(a\,d)$ & $\mathsf k$: $2\leftrightarrow3$, fixes $1$ & flipped if the type is $2$ or $3$; unchanged if $1$\\\bottomrule
\end{tabular}
\caption{Action of the four letters on type and bit (Lemma~\ref{lem:TB}(ii)). Four rows.}
\label{tab:TB2}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{cccc}
\toprule
$(z,z')$ & option & digit & common type $z\cdot s_1=z'\cdot s_2$\\\midrule
$(1,1)$ & $\mathsf h\mathsf h$ & $0$ & $2$\\
$(2,2)$ & $\mathsf h\mathsf h$ & $0$ & $1$\\
$(3,3)$ & $\mathsf h\mathsf h$ & $0$ & $3$\\
$(2,1)$ & $\mathsf h\mathsf k$ & $1$ & $1$\\
$(1,3)$ & $\mathsf h\mathsf k$ & $1$ & $2$\\
$(3,2)$ & $\mathsf h\mathsf k$ & $1$ & $3$\\
$(1,2)$ & $\mathsf k\mathsf h$ & $2$ & $1$\\
$(3,1)$ & $\mathsf k\mathsf h$ & $2$ & $2$\\
$(2,3)$ & $\mathsf k\mathsf h$ & $2$ & $3$\\\bottomrule
\end{tabular}
\caption{The equaliser (Lemma~\ref{lem:EQ}): for each pair of types the one option that gives a common type. Nine rows.}
\label{tab:EQ}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccc}
\toprule
state (type, $\beta$) & class I: letter & result & class II: letter & result\\\midrule
$ad$ $(1,1)$ & $(a\,b)$ & $bd$ & $(a\,b)$ & $bd$\\
$bc$ $(1,0)$ & $(c\,d)$ & $bd$ & $(c\,d)$ & $bd$\\
$bd$ $(2,1)$ & $(a\,b)$ & $ad$ & $(b\,c)$ & $cd$\\
$ac$ $(2,0)$ & $(c\,d)$ & $ad$ & $(a\,d)$ & $cd$\\
$cd$ $(3,1)$ & $(b\,c)$ & $bd$ & $(b\,c)$ & $bd$\\
$ab$ $(3,0)$ & $(a\,d)$ & $bd$ & $(a\,d)$ & $bd$\\\bottomrule
\end{tabular}
\caption{Round $\fX$ (Lemma~\ref{lem:X}): the letter that a column receives and the resulting state, for each state and each class of the block. Six rows.}
\label{tab:X}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{ccccccc}
\toprule
class & $u_1$ & after $\fX$ & after $(a\,b)^{u_1}$ & $\fY$: digit, letter & after $\fY$ & after $(a\,b)^{u_2}$\\\midrule
I ($u_2$ even) & even & all $bd$ & all $bd$ & $0$, $(a\,b)$ & all $ad$ & all $ad$\\
I & even & all $ad$ & all $ad$ & $1$, $(b\,c)$ & all $ad$ & all $ad$\\
I & odd & all $bd$ & all $ad$ & $1$, $(b\,c)$ & all $ad$ & all $ad$\\
I & odd & all $ad$ & all $bd$ & $0$, $(a\,b)$ & all $ad$ & all $ad$\\
II ($u_2$ odd, so $u_1$ odd) & odd & all $bd$ & all $ad$ & $0$, $(a\,b)$ & all $bd$ & all $ad$\\
II & odd & all $cd$ & all $cd$ & $1$, $(b\,c)$ & all $bd$ & all $ad$\\\bottomrule
\end{tabular}
\caption{Round $\fY$ (Lemma~\ref{lem:Yb}): what follows the result of round $\fX$, in the six cases that occur. Six rows.}
\label{tab:Yb}
\end{table}

\subsection{The rate of convergence}

Table~\ref{tab:RATE} is used only in Section~\ref{sec:SQrate}: it gives the rule that defines the parameters of Theorem~\ref{thm:RATEU} and the constants of its proof, each of which is derived by hand there. The other values of logarithms and exponentials that Section~\ref{sec:SQrate} uses are in no table; they are printed where they are used.

\begin{table}[H]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lll}
\toprule
object & rule or definition & value\\\midrule
$\mathsf B$ & the largest integer with $2^{\mathsf B}\Lambda^2\le N$, where $\Lambda=\ln N$ & $\lfloor(\Lambda-2\ln\Lambda)/\ln2\rfloor$\\
$\sfb$ & $\mathsf B-1$ & \\
$v_E$ & the largest integer with $3^{v_E}\Lambda^2\le N$ & $\lfloor(\Lambda-2\ln\Lambda)/\ln3\rfloor$\\
$v_X$ & one block per $\fX$-strip & $1$\\\midrule
$E_1$ & $(\ln^23+\ln^22)/\ln6$ & $\le0.941760$\\
$R_1(25)$ & Step~4 of the proof, at $\Lambda=25$ & $\le3.0950$\\
$E_2(25)$ & Step~4 of the proof, at $\Lambda=25$ & $\le1.0921$\\
$E_3(25)$ & Step~4 of the proof, at $\Lambda=25$ & $\le0.4702$\\
$E_4(25)$ & Step~4 of the proof, at $\Lambda=25$ & $\le1.7177$\\
$E_5(25)$ & Step~4 of the proof, at $\Lambda=25$ & $\le10^{-6}$\\
$E(25)$ & the sum of the six numbers above & $\le7.316761\le7.32$\\\midrule
$\theta$ & $\ln(n/N)$, for $\ln N\ge25$ & $<0.6932$\\
brace of Step~6 & at $\Lambda=25$, $\theta=0.6932$, with $7.32$ for $E(25)$ & $\le8.805954\le8.81$\\\bottomrule
\end{tabular}
\caption{The parameters of Theorem~\ref{thm:RATEU} and the constants of its proof. The first four rows are a rule: for each $n$ with $\ln N\ge25$ they define three integers and $v_X=1$; the two descriptions of $\mathsf B$ and of $v_E$ agree because $e^{\Lambda-2\ln\Lambda}=N/\Lambda^2$. The next seven rows are the hand constants of Step~5, and the next two those of Step~6; every one is an upper bound, derived in the proof with $0.693147\le\ln2\le0.693148$, $1.098612\le\ln3\le1.098613$, $1.791759\le\ln6\le1.791760$ and $\ln25\le3.218876$, and, for $E_5(25)$ and $\theta$, with $e^{25}>7.2\cdot10^{10}$. The table holds the rule for the parameters and the constants of Theorem~\ref{thm:RATEU} only; the other values of $\ln$ and $\exp$ that Section~\ref{sec:SQrate} uses are printed where they are used. Thirteen rows.}
\label{tab:RATE}
\end{table}

\subsection{The Rubik's Square at finite sizes}
\label{sec:finitetab}

The two tables of this subsection are the tabulated inputs of Theorem~\ref{thm:FIN} in Section~\ref{sec:finite}. A row with entries $a$, $b$, $\ell$, left and right, in the table for $\rho$, states
\[
F_\ell(a)+\frac\rho{a^2}\ \le\ \text{left}\ \le\ \text{right}\ \le\ \frac{\rho\ln6}{\ln(4b+6)}\,,
\]
where, as in Step~1 of the proof of Theorem~\ref{thm:FIN},
\[
F_\ell(N)\ =\ \frac3{2\ell}+\frac{31+3\cdot4^\ell/(2\ell)}N+\frac{3\cdot4^\ell+3071}{N^2}\,.
\]
The entry left is $F_\ell(a)+\rho/a^2$ rounded up to seven decimals, and the entry right is $\rho\ln6/\ln(4b+6)$ rounded down to seven decimals. By Step~2 of that proof the row gives~(C$_\rho$) for every integer $N$ with $a\le N\le b$. Each row can be checked with one logarithm, $\ln(4b+6)$, besides $\ln6$, which is the same for every row, and otherwise only arithmetic with fractions.

\begin{table}[H]
\centering\small
\begin{tabular}{rrrrcc}
\toprule
row & $a$ & $b$ & $\ell$ & left, rounded up & right, rounded down\\\midrule
$1$ & $7500$ & $8000$ & $5$ & $0.3452026$ & $0.3454434$\\
$2$ & $8001$ & $8700$ & $5$ & $0.3423658$ & $0.3426730$\\
$3$ & $8701$ & $9700$ & $5$ & $0.3389503$ & $0.3391450$\\
$4$ & $9701$ & $11000$ & $5$ & $0.3349277$ & $0.3351563$\\
$5$ & $11001$ & $12000$ & $5$ & $0.3307935$ & $0.3324512$\\
$6$ & $12001$ & $13000$ & $5$ & $0.3282237$ & $0.3300010$\\
$7$ & $13001$ & $14000$ & $5$ & $0.3260498$ & $0.3277644$\\
$8$ & $14001$ & $15000$ & $5$ & $0.3241868$ & $0.3257093$\\
$9$ & $15001$ & $17900$ & $6$ & $0.3203970$ & $0.3205599$\\
$10$ & $17901$ & $27000$ & $6$ & $0.3089832$ & $0.3091921$\\
$11$ & $27001$ & $60000$ & $6$ & $0.2890937$ & $0.2892636$\\
$12$ & $60001$ & $160000$ & $6$ & $0.2675874$ & $0.2680422$\\
$13$ & $160001$ & $950000$ & $7$ & $0.2364243$ & $0.2365278$\\\bottomrule
\end{tabular}
\caption{The rows for $\rho=2$ (Step~3 of the proof of Theorem~\ref{thm:FIN}, for~\mbox{(FS-1)}). They are consecutive and cover $7500\le N\le950\,000$. The left column is rounded up and the right column is rounded down, both to seven decimals.}
\label{tab:FIN1}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{rrrrcc}
\toprule
row & $a$ & $b$ & $\ell$ & left, rounded up & right, rounded down\\\midrule
$1$ & $1250$ & $1400$ & $4$ & $0.4790585$ & $0.4815892$\\
$2$ & $1401$ & $1800$ & $4$ & $0.4676066$ & $0.4679766$\\
$3$ & $1801$ & $2700$ & $4$ & $0.4467007$ & $0.4475609$\\
$4$ & $2701$ & $4600$ & $4$ & $0.4225462$ & $0.4232891$\\
$5$ & $4601$ & $16000$ & $5$ & $0.3737961$ & $0.3756196$\\\bottomrule
\end{tabular}
\caption{The rows for $\rho=2.32$ (Step~4 of the proof of Theorem~\ref{thm:FIN}, for~\mbox{(FS-2)}). They are consecutive and cover $1250\le N\le16\,000$. The left column is rounded up and the right column is rounded down, both to seven decimals.}
\label{tab:FIN2}
\end{table}

\section{How the results were checked}
\label{app:checked}

The proofs are analytic. Every result was first written as a hand proof. Each was then read by a separate referee, who wrote independent test code from the definitions, and by a separate auditor of hypotheses, ranges and arithmetic. For the block design the referee wrote and froze a derivation of its own before opening the proof.\footnote{This derivation was not fully blind: the opening words of five lemma statements, the length expression and the values of its constants had been seen.} For the rate (Theorems~\ref{thm:RATEU} and~\ref{thm:RATEL}, Propositions~\ref{prop:OPT} and~\ref{prop:GAMMA}) a further agent was given only the earlier sections and the questions, without the answers, and derived the leading terms, the order of the correction on both sides and the constants of the lower bound independently; it chose other parameters in the upper bound and had weaker constants there; it had not found Proposition~\ref{prop:GAMMA}, and checked it afterwards. For the bounds at finite sizes the referee derived bounds of its own by another route before reading the proof, and the auditor recomputed every row of Tables~\ref{tab:FIN1} and~\ref{tab:FIN2} with exact fractions and enclosures of the logarithms. The writers, the referees and the auditors were all AI agents.

In addition, an independent group of readers checked a first version of this text, which did not yet contain the rate and the finite sizes: as reported to us, they read Sections~\ref{sec:SQmodel} to~\ref{sec:SQlimit} statement by statement and found no gap and no error, recomputed the tables of Appendix~\ref{app:designs} with code of their own without a mismatch, and ran the algorithm on a model of the puzzle of their own for $n$ from $4$ to $40$ ($1000$ runs, every run ending in the solved position). For Theorem~\ref{thm:SQL} they read an earlier proof, with block size $\lfloor\sqrt{\ln N}\rfloor$; the proof printed here is later, and so are one clause of the proof of Lemma~\ref{lem:KAP}, the pointer to Lemma~\ref{lem:OD}(ii), and the wording of Remark~\ref{rem:slow2}. The four numbered statements of Section~\ref{sec:E}, which no theorem uses, they read but did not check by machine.

Three mendings were made after all these checks, and no referee or auditor has read them: the symbol $w'$ in Step~3 of the proof of Theorem~\ref{thm:RATEL}, the sentence of Section~\ref{sec:SQmodel} that says when a word is legal at $n$, and, in the same section, the reason why the distance is finite on every reachable position. They were found by a later reader of the text and worded by the lead session of the project; no statement changed.

The limit of Theorem~\ref{thm:SQL}, $\lim D_\SQ(n)\ln n/n^2=\frac14\ln6$, has a proof checked in the Lean proof assistant. The formalized statement is this limit, for the stickers, flips, positions, solved set, distance and diameter of Section~\ref{sec:SQmodel}. The Lean definitions of these notions were compared with that section sentence by sentence, by two AI agents, one of which did not write the formalization, and they agree with it; the one difference is a convention that is never used (where we write $d(p)=\infty$ the Lean infimum would be $0$, and $d$ is taken on reachable positions only, where it is finite). The formal proof was written by AI agents, with an earlier text of Sections~\ref{sec:stage1} and~\ref{sec:stage2} as a guide. It follows the printed proof in its design: the counting argument for the lower side and, for the upper side, a cleanup followed by the block schedule of Section~\ref{sec:stage2}, with its types and bits, its equaliser and its three letter lists. It takes a fixed block size and lets it grow after $n$, as in the first paragraph of Section~\ref{sec:SQlimit}, and it differs from the printed proof in details that touch only lower-order terms: each joint round is played in a simpler way, with more column flips; the strips of the last round are placed by a simpler rule; and the cleanup has a cruder bound. Only the limit is formalized; the explicit inequalities, the bounds on the rate and the bounds at finite sizes are not. The proof compiles with Lean~4 and mathlib, and it depends only on the three standard axioms of Lean (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The formalization is not public at the time of writing. As far as we know, no human has completed a check of all the proofs printed here.

Computer programs were used only to test written steps; no result depends on them. Two tests were registered in advance, with their predictions. The first used abstract data only, the permutations of the four cells acting on the six states of one cluster: it compared the sizes of the sets reachable in the four parity cases with the predicted $6$, $6$, $6$, $4$, found by exhaustive search no exact design with two rounds of $2$ and $3$ options, and found $8$ as the least product of the numbers of options that serves all six states with at most three rounds (compare Proposition~\ref{prop:E}). The second took block sizes $1$ to $4$: every joint state of one block was run through the rules that choose its letters, every case ending solved, and the full schedule was applied to scrambled positions for $n=8,\dots,31$ and several strip widths.\footnote{One part of this test is incomplete: for block size $4$ with three blocks per strip and $n\ge20$, $24$ configurations were skipped by a length rule fixed in advance.} The cleanup phases were not re-run in these tests.

Theorem~\ref{thm:RATEU}, and through it the upper side of the limit (Theorem~\ref{thm:SQL}), uses Theorem~\ref{thm:SQB} with a block size of order $\ln N$, far above the block sizes of the tests. Theorem~\ref{thm:SQB} holds for every block size $\sfb\ge1$ by its own proof. A line-by-line audit of the chain of statements on which it depends, itself read by a separate referee, finds that every step is a statement about one cluster or one column in which $\sfb$ does not occur, an induction, a counting identity or inequality valid for all integers in its range, or a finite table with no row indexed by $\sfb$ or a width. No step rests on evidence at small block sizes, so the runs of the schedule by program are corroboration only: every flip was played and counted for $\sfb\le12$ by two independent programs and for $\sfb=14,16,18,20$ by one. This is a refereed reading, not a machine check.

\end{document}